\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{array,booktabs,graphicx,adjustbox,fvextra,pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Riemann hypothesis for period polynomials of powers of the discriminant and other eta-product newforms},
 pdfauthor={Axiom Math},pdfkeywords={Period polynomials, modular discriminant, eta-products, newforms, angular distribution of zeros}}
\title[Period polynomials of powers of eta-product newforms]{The Riemann hypothesis for period polynomials of powers of the discriminant and other eta-product newforms}
\author{Axiom Math}
\newtheorem{headline}{Theorem}
\newtheorem{introcor}[headline]{Corollary}
\newtheorem{introprop}[headline]{Proposition}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{restatement}{Theorem~\ref{th:III}}

\setlist{nosep,leftmargin=*}
\allowdisplaybreaks
\newcommand{\ind}{\mathbf{1}}
\DefineVerbatimEnvironment{coefficients}{Verbatim}{fontsize=\scriptsize,samepage=false}
\newcommand{\zeropanel}[6]{%
\begin{tikzpicture}
\begin{axis}[width=#1,height=#1,axis equal image,axis lines=box,
 xmin=-#2,xmax=#2,ymin=-#2,ymax=#2,xtick={-#3,0,#3},ytick={-#3,0,#3},
 tick label style={font=\scriptsize},label style={font=\small},
 title={#4},xlabel={$\Re z$},ylabel={$\Im z$},grid=major,grid style={gray!20}]
\addplot[gray,thick,no marks,domain=0:360,samples=181]
 ({(#5)*cos(x)},{(#5)*sin(x)});
\addplot[only marks,mark=*,mark size=1.55pt,black] coordinates {#6};
\end{axis}
\end{tikzpicture}}
\begin{document}
\begin{abstract}
We prove that the full period polynomial of every positive integral
power $\Delta^m$ of the modular discriminant has only simple zeros on
the unit circle. Each open upper quadrant contains $5m-1$ zeros.
There is one zero at each of $1$ and $-1$, and the open arc of length
$\pi/3$ descending from each of these points contains $m-1$ zeros.
More generally, let $f$ be any of the $28$ integral-weight newforms
that are products of Dedekind eta-functions, and let $N$ be its level.
For every positive integral power of $f$ of weight at least two, all
zeros of the period polynomial are simple and lie on the circle of
radius $N^{-1/2}$. We characterize each zero by its angular rank and
give exact formulas for the semicircle counts.
For ten forms these counts have elementary expressions in the weight.
For the other eighteen we exclude real zeros below weight $2^{170}$
and bound the number of possible exceptional weights up to $K_{\max}$ by
$O(\log K_{\max})$. Under the period separation hypothesis stated by Goel,
the counts can be computed by a terminating procedure at every weight.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section*{Introduction}

For a cuspidal newform of trivial character and even weight at least
four, the functional equation pairs the critical values of its
$L$-function. In the full period polynomial this pairing gives a
symmetry of the zeros under reflection in the circle $|z|=N^{-1/2}$,
where $N$ is the level. The Riemann hypothesis for period polynomials
asserts that every zero is fixed by this reflection. Jin, Ma, Ono and
Soundararajan proved it for these newforms at every level
\cite[Theorem~1.1]{JMOS}.

What becomes of the zeros when one raises the form itself to a power?
Craig and Raji raised this question for eigenforms and reported
numerical evidence for small powers of the modular discriminant
\cite[\S\,5.4.2, arXiv version]{CR},
\[
 \Delta(\tau)\coloneqq q\prod_{j\ge1}(1-q^j)^{24},\qquad
 q\coloneqq e^{2\pi i\tau},\qquad \Im\tau>0.
\]
This is the normalized cusp form of weight twelve for
$\mathrm{SL}_2(\mathbb Z)$. Its $m$th power still satisfies the
transformation law under inversion, but for $m>1$ it is no longer a
Hecke eigenform. We prove that all the zeros still lie on the unit
circle. Their distribution on the circle is far from uniform. Of the
$12m-2$ zeros, $10m-2$ lie above the real axis and only $2m-2$ below it.
In fact we can locate them on four open arcs and at two endpoints.

\subsection*{Powers of the discriminant}\label{sec:heading12}
We use the full period polynomial of a cusp form $g$ of integral weight
$K\ge2$, with the orientation and sign convention
\begin{equation*}\tag{P}\label{eq:P}
 r_g(z)\coloneqq\int_0^{i\infty}g(\tau)(\tau-z)^d\,\mathrm d\tau,
 \qquad d\coloneqq K-2.
\end{equation*}
Replacing $\tau-z$ by $\tau+z$ would interchange the upper and lower
semicircles. We count zeros in the coordinate of \eqref{eq:P} before
making any rotation.

\begin{headline}\label{th:III}
For every integer $m\ge1$, the polynomial $r_{\Delta^m}$ has degree
$12m-2$ and all its zeros are simple and on the unit circle. It has one
zero at each of $1$ and $-1$. In the open right half-plane the zeros
are distributed as follows:
\[
\begin{array}{c|c}
 \text{arc}&\text{number of zeros}\\ \hline
 z=e^{i\alpha},\quad 0<\alpha<\pi/2 & 5m-1\\
 z=e^{-i\alpha},\quad 0<\alpha<\pi/3 & m-1.
\end{array}
\]
The remaining zeros are the reflections of these right-hand zeros
under $z\mapsto-\bar z$.
\end{headline}

The closed arc $\{e^{it}:4\pi/3\le t\le5\pi/3\}$ is free of zeros for
every $m$. The lower half
of the circle first acquires zeros at $m=2$, when the lower pair is
approximately $\pm0.937161-0.348897i$; see Figure~\ref{fig:delta}.
We give an analytic proof of Theorem~\ref{th:III} in Section~\ref{sec:D}
that requires no interval calculations.

\subsection*{Eta-products and the circle of symmetry}
The circle assertion extends to a family of newforms of several levels
and of both even and odd weights. Write
\[
 \eta(\tau)\coloneqq e^{\pi i\tau/12}\prod_{j\ge1}(1-q^j),
 \qquad \Delta=\eta^{24}.
\]
A \emph{strict eta-product} is a nonempty finite product of factors
$\eta(b\tau)$ with positive integral $b$, allowing repetitions but no
denominators. We consider normalized holomorphic cuspidal newforms $f$
of integral weight $k\ge1$ on $\Gamma_0(N)$ with Dirichlet character.
We always use the exact level $N$ of $f$ as the scale, including for
the pointwise power $g=f^m$ of weight $K=km$. Here and throughout,
$m$ is a positive integer. When $K=1$ the exponent in \eqref{eq:P}
is negative and there is no classical period polynomial of this form.

\begin{headline}\label{th:I}
There are exactly $28$ strict eta-products among these newforms, one
for each entry $(N,k)$ of Table~\ref{tab:88}. For each of them and
every $m$ with $km\ge2$, the polynomial $r_{f^m}$ has degree $km-2$
and all its zeros are simple and lie on
\[
 |z|=N^{-1/2}.
\]
The only possible zero on the imaginary axis is $i/\sqrt N$, which
occurs precisely when $km$ is odd.
\end{headline}

The classification here is Koike's \cite[pp.~85--86]{K}.
For the distribution of the zeros, the relevant parameter is the ratio
$n$ of the largest to the smallest eta argument multiplier. In each
of the twelve rows of Table~\ref{tab:88} we record this ratio and a
multiset $S$ with smallest member $1$ and largest member $n$. We call
$(n,S)$ a \emph{profile} and identify it by $n$. To recover the form
at $(N,k)$, dilate $S$ by $\sqrt{N/n}$ and repeat it $2k/|S|$ times
to obtain the multipliers. The normalized polynomial depends only on
the profile and $K$.

For this normalization put $X\coloneqq i\sqrt N z$. For a complex
Mellin parameter $s_{\rm M}$ define
\[
 \Lambda_N(g,s_{\rm M})\coloneqq
 \int_0^\infty g(iy/\sqrt N)y^{s_{\rm M}-1}\,\mathrm dy.
\]
In the half-plane of absolute convergence, termwise integration gives
the Fourier Dirichlet series multiplied by
$(\sqrt N/(2\pi))^{s_{\rm M}}\Gamma(s_{\rm M})$. Exponential decay at the two cusps,
related here by the inversion in Lemma~\ref{th:A1}, gives continuation
across all the critical integers. Substituting $\tau=iy/\sqrt N$ in
\eqref{eq:P} gives $\tau-z=(i/\sqrt N)(y+X)$. The binomial theorem
therefore gives, in odd as well as even weight,
\[
 r_g(z)=(i/\sqrt N)^{K-1}R(X),\qquad
 R(X)=\sum_{j=0}^d\binom dj\Lambda_N(g,K-1-j)X^j.
\]
For our forms $R$ is real and reciprocal. The identity
$R(X)=X^dR(1/X)$ reads
\[
 r_g(z)=(i\sqrt N z)^d r_g\bigl(-1/(Nz)\bigr)\qquad(z\ne0).
\]
In particular the exponent in the reciprocity law is $K-2$.

We use a slightly more general circle theorem. For every profile we
can take the positive real power $f(iy/\sqrt N)^{K/k}$ on $y>0$,
even when $k$ does not divide $K$. By Lemma~\ref{th:A1} this density is
independent of the chosen entry in the row.

\begin{headline}\label{th:normalized}
For each profile and every integer $K\ge2$, put
\[
 R(X)\coloneqq\int_0^\infty
 \left(\prod_{\nu\in S}\eta(i\nu y/\sqrt n)^{2K/|S|}\right)
 (y+X)^{K-2}\,\mathrm dy.
\]
This polynomial has degree $K-2$ and only simple zeros of modulus one.
It vanishes at $-1$ exactly for odd $K$.
\end{headline}

This is Theorem~\ref{th:A2} in the notation of \eqref{eq:A1} and
\eqref{eq:A3}. For an ordinary power of a specific base we take only
the weights divisible by $k$, as in \eqref{eq:A4}. The first profile
also explains two useful changes of scale.

\begin{introcor}\label{cor:dilations}
Suppose $n=1$ and $12\mid K$ for a power $f^m$. Then
\[
 r_{f^m}(z)=N^{-(K-1)/2}r_{\Delta^{K/12}}(\sqrt N z).
\]
In particular the arc counts of Theorem~\ref{th:III} hold on the circle
of radius $N^{-1/2}$ with $K/12$ in place of $m$.
\end{introcor}

Indeed $f(\tau)^m=\Delta(\sqrt N\tau)^{K/12}$, so the formula follows by
substitution, as detailed at the end of Section~\ref{sec:D}. For the
other weights in this profile we use the normalized integral directly.

\begin{introcor}\label{cor:half}
Let $m$ be positive and even. For $f=\eta(24\tau)$ take $K=m/2$, and
for $f=\eta(8\tau)^3$ take $K=3m/2$. Whenever $K\ge2$, the polynomial
$r_{f^m}$ has degree $K-2$ and simple zeros of modulus $1/24$ and
$1/8$, respectively.
\end{introcor}

At these dilations both densities are $\eta(iy)^{2K}$, as proved in
Corollary~\ref{th:A13}. The radii refer to the dilations alone.

\subsection*{Angular ranks and semicircle counts}
The change of variables $X=i\sqrt N z$ rotates the symmetry circle
through $\pi/2$ and scales it to the unit circle. Thus $X=e^{i\theta}$
with $0<\theta<\pi$ parametrizes the open right half of the circle in
$z$. The signed argument there is $\Theta\coloneqq\arg z=\theta-\pi/2$.
For $z=e^{\pm i\alpha}/\sqrt N$ with $0<\alpha<\pi/2$, the angular
distance from the positive real axis is $\alpha=|\Theta|$.
Set $h\coloneqq\lfloor d/2\rfloor$.

\begin{headline}\label{th:angles}
For every profile and every integer $K\ge2$, write the zeros of $R$
in the coordinate $z=X/(i\sqrt N)$ for any level $N$ in that profile.
The zeros other than the possible point $i/\sqrt N$ are the $h$ pairs
\[
 z_j^\pm=\frac{\pm\sin\theta_j-i\cos\theta_j}{\sqrt N},
 \qquad 0<\theta_1<\cdots<\theta_h<\pi.
\]
For $d\ge1$ put $E(X)\coloneqq(dR(X)-XR'(X))/(dR(0))$. The function
\[
 A(\theta)\coloneqq\frac12+\frac{d\theta}{2\pi}
              -\frac1\pi\arg E(e^{i\theta})
\]
with the argument continued from zero at $\theta=0$, increases strictly from
$1/2$ to $(d+1)/2$. The angle $\theta_j$ is the unique solution of
$A(\theta_j)=j$. Each angle can be enclosed in intervals of arbitrarily
small prescribed width. For $n=1,2,3$ every angle satisfies
$\theta_j>(n+1)\pi/12$.
\end{headline}

Lemma~\ref{th:B2} gives the continuous argument as a finite sum of
principal arctangents of quantities computed from the moments. The
signs in Section~\ref{sec:A.4} separate successive zeros, and
Section~\ref{sec:B.5} proves the localization assertion and the three
strict bounds. Thus for $n\le3$ a lower right zero
$e^{-i\alpha}/\sqrt N$ of rank $j$ satisfies
$0<\alpha=\pi/2-\theta_j<\pi/2-(n+1)\pi/12$. Reflection
gives the corresponding left-hand arc. The traces
\[
 T_j\coloneqq2\cos\theta_j=-2\sqrt N\Im z_j^\pm
\]
decrease strictly with $j$. A positive trace corresponds to a lower pair.

\begin{headline}\label{th:II}
In the coordinates of Theorem~\ref{th:angles}, let $\ell$ be the number
of lower pairs and $e$ the number of real
pairs. The numbers of upper, lower and real zeros, in that order, are
\[
 (d-2\ell-2e,\ 2\ell,\ 2e).
\]
For $d\ge1$ put $a_{\rm cut}\coloneqq A(\pi/2)$. Then
\[
 \ell=\lceil a_{\rm cut}\rceil-1,\qquad e=\ind_{a_{\rm cut}\in\mathbb Z}=\ind_{R(i)=0}.
\]
When $e=1$ the real zeros are $\pm1/\sqrt N$. The triples for $K=2,3$
are $(0,0,0)$ and $(1,0,0)$, respectively. The evaluations in
Table~\ref{tab:34} hold for every normalized integer weight $K\ge2$.
\end{headline}

\begin{table}[!htbp]\centering\small
\caption{Numbers of lower and real pairs. The last row has $e=0$ below
weight $2^{170}$.}\label{tab:34}
\begin{tabular}{@{}lll@{}}\toprule
Profile $n$ & Lower pairs $\ell$ & Real pairs $e$ \\ \midrule
$1$  & $\lfloor(K-1)/12\rfloor$ & $\ind_{12\mid K}$ \\
$4$  & $\lfloor(K-1)/20\rfloor$ & $\ind_{20\mid K}$ \\
$11,23$ & $0$ & $0$ \\
$2,3,5,6,7,8,14,15$ & Theorem~\ref{th:II} or \eqref{eq:B1}--\eqref{eq:B2}
 & $\ind_{R(i)=0}$ \\ \bottomrule
\end{tabular}
\end{table}

Here $\ind$ denotes the indicator. The first three rows of Table~\ref{tab:34} cover ten newforms. In
particular every zero for the bases of levels $11$, $44$ and $23$
lies strictly above the real axis. In contrast, the level-four
newform of weight five has a real pair exactly when $4\mid m$.
Lemma~\ref{th:B1} gives a single integral for the counts. For $K\ge64$
Lemma~\ref{th:B5} reduces the choice between two consecutive values of
$\ell$ to the sign of $e^{-id\pi/4}R(i)$.

\begin{introcor}\label{cor:density}
For every profile other than $11$ and $23$ there is a constant
$0<a_n<1/10$ such that the proportion of zeros in the lower half-plane
tends to $2a_n$ as $K\to\infty$. In profiles $1$ and $4$ the limits
are $1/6$ and $1/10$, respectively.
\end{introcor}

\begin{proof}
For the phase slope $a_n$ and offset $b_n$ defined in Section~\ref{sec:B.3},
Lemma~\ref{th:B5} gives $\ell=Ka_n+O(1)$. Divide $2\ell$ by $K-2$
and use Table~\ref{tab:34} for the two explicit limits.
\end{proof}

\subsection*{Real zeros and exact decisions}
For the remaining eighteen newforms the distinction between a zero at
a specified angle and a nearby zero is essential.
For example, at level $14$ and weight $130$ a right-hand zero lies
about $0.0000266251$ radians above the real axis
(Section~\ref{sec:F.3}). The following bounds are unconditional.

\begin{headline}\label{th:sparse}
Fix $n\in\{2,3,5,6,7,8,14,15\}$. There are no real zeros for any
integer weight $2\le K<2^{170}$. For every $K_{\rm lo}\ge2^{170}$ at most two
integers in $[K_{\rm lo},1.1K_{\rm lo}]$ satisfy the necessary condition \eqref{eq:C4}
for a real pair. In particular the number of weights up to $K_{\max}$ with a
real pair is $O(\log K_{\max})$.
\end{headline}

Lemmas~\ref{th:C4} and~\ref{th:C6} give the exclusion. The short-interval
bound follows from the curvature estimate in Lemma~\ref{th:C7} of
Section~\ref{sec:C.4}. Once we know
whether the pair is real, we can recover both integer parts of
$A(\pi/2)$ by refinement. For a general decision at the remaining
weights we separate the following representation from the additional
hypothesis needed to use it.

\begin{introprop}\label{prop:volumes}
For every profile and every integer $K\ge2$ one can construct two
semialgebraic sets $G_+,G_-\subset\mathbb R^K$ over $\mathbb Q$ of
finite volume such that
\[
 e^{-id\pi/4}R(i)=c_{n,K}\bigl(\operatorname{vol}G_+-\operatorname{vol}G_-\bigr),
 \qquad c_{n,K}>2^{-2K-4}.
\]
\end{introprop}

This is Lemma~\ref{th:C9}. For the next conclusion we assume the
effective lower bound for nonzero polynomial expressions in periods
stated by Goel~\cite[Theorem~1.3(1)]{G}, in the precise form given
before Lemma~\ref{th:C10}.

\begin{introcor}\label{cor:decision}
Under this separation hypothesis there is a terminating procedure to
compute the three counts of Theorem~\ref{th:II} for every profile and
every integer $K\ge2$.
\end{introcor}

Indeed the separation bound for the difference of the two volumes
gives a sufficient precision for deciding whether $R(i)=0$.
Lemma~\ref{th:C10} and Corollary~\ref{th:C11} give the test and the
stopping rules. This conclusion concerns termination, with no practical
complexity bound.

\subsection*{Finite examples and interlacing}
We give the coefficients and zero counts for the first ten powers of
$\Delta$ in Section~\ref{sec:E}. For the other $27$ strict products we
also compare zeros at different weights. We include the $15$ additional
cuspidal eta-quotients in Martin's list, which have at least one negative
exponent after equal arguments are combined, in a separate finite test.

\begin{introprop}\label{prop:finite}
For $1\le m\le10$ and $km\ge2$, the $15$ proper quotients give a total
of $1{,}740$ zeros, all simple and on their respective circles. In the
same range the $27$ strict products other than $\Delta$ give $3{,}375$
upper, $246$ lower and $26$ real zeros.

For these $27$ products take all weights $2\le K\le240$ attained in a
profile, as well as $256$ and $300$ when attained, and $320,384,512$
for $n=11,23$. Whenever both $K$ and $K+2$ occur in this range for
the same profile, the traces strictly interlace:
\[
 T_j(K+2)>T_j(K)>T_{j+1}(K+2)\qquad(1\le j\le\lfloor(K-2)/2\rfloor).
\]
\end{introprop}

The trace intervals of Section~\ref{sec:E.4} certify the first assertion
by Lemma~\ref{th:E4}; see Table~\ref{tab:2435}. Summing the entries in
Table~\ref{tab:3159} gives the counts for the strict products. Taking
the weight increment $\Delta K=2$ in Section~\ref{sec:F.3} gives the
interlacing inequalities.
We certify these counts and inequalities in Section~\ref{sec:F.4}.

\subsection*{Method of proof}
On the unit circle the reciprocal polynomial becomes real after removal
of the phase $e^{id\theta/2}$. To prove simplicity as well as the
circle assertion it suffices to exhibit enough alternating signs of this
real function. The special feature of ordinary powers of eta-products
is that the weight multiplies a single holomorphic logarithm $L$ in the
exponent. Inversion lets us take twice the real part of an integral
whose starting point varies on a semicircle. We can therefore choose a
contour through a stationary point of $L(y)+\log(y+e^{i\theta})$.

The stationary point is degenerate at the initial angle. A fractional
power of the angular displacement gives a continuous branch, and the
first required negative sign occurs far enough along it for a uniform
positivity estimate. After rotation by the phase of the quadratic
approximation, the integral has positive real part. Thus we know the sign exactly whenever the corrected phase reaches
one of the required integer multiples of $\pi$. We need continuity of this phase, not monotonicity. We verify
the uniform bounds by interval estimates and use direct sign tests
for the weights below $64$.

For $\Delta$ we can instead exploit translation by one. On the upper
arc the integrated Fourier series has a zero of order $m$ at $q=0$.
We use the winding of its values as the arc passes once around the
origin in the $q$-plane. On the lower arc a translation gives two
branches of a contour of constant phase. Their relative positions bound
the argument of the integral in a sector. The two resulting lower
bounds for the numbers of zeros, together with the two real endpoints,
sum to the degree.

For exact ranks we use a different phase. The case $d=0$ gives a
nonzero constant. For $d\ge1$, simplicity on the circle implies that
$E(X)=(dR(X)-XR'(X))/(dR(0))$ has no zeros in the closed disk.
Although $E$ has degree $d-1$, reciprocity of $R$ gives
\[
 \frac{R(X)}{R(0)}=E(X)+X^d E(1/X).
\]
The quotient $X^dE(1/X)/E(X)$ has strictly increasing argument on the
circle. Even when $d=1$ it contributes a full turn, since then $E=1$
and the quotient is $X$. Each interior integer level of $A$ therefore
specifies one angle.

For the remaining eight profiles, we estimate the rotated period at the
real axis. Direct estimates exclude a real pair for $K<4096$. For
$K\ge4096$ we expand the integral about a stationary point. A real pair
can occur only if an explicit function of the weight lies close to an
integer. Congruences and a sharper phase estimate exclude all candidates
below $2^{170}$. At higher weights the first nonlinear term gives enough
curvature to exclude three candidates in one short interval.

To test for equality at an individual weight, we parametrize the
imaginary axis by a ratio of complete elliptic integrals. In this
parameter the rotated period is a positive multiple of a difference
of two volumes. Under the separation hypothesis, we can distinguish
equality of these volumes from an arbitrarily small nonzero difference.

\subsection*{Relation to previous work}\label{sec:heading45}
The first circle theorem in this sequence concerned the odd part of
the level-one period polynomial. Conrey, Farmer and \.{I}mamo\u{g}lu
\cite[Theorem~1.1]{CFI} proved that for a Hecke eigencuspform this part
has simple zeros at $0,\pm2,\pm1/2$, double zeros at $\pm1$ and all
other zeros on the unit circle. El-Guindy and Raji
\cite[Theorem~3.4]{ER} proved the circle theorem for the full polynomial
at level one. In addition to the all-level theorem cited at the outset,
Jin, Ma, Ono and Soundararajan obtained angular asymptotics in their
PNAS paper \cite[(1.2)--(1.3), Theorems~1.1--1.2]{JMOS}. We return to
their two newform examples in Section~\ref{sec:E.1}.

For nontrivial character, Liu, Park and Song
\cite[Theorem~1.1 and \S\S\,3--5]{LPS} proved the circle assertion for
all but possibly finitely many newforms of integral weight at least
three, including all those of weights three and four. At derivative
order zero, Jin's result \cite[Theorem~1.3 and Corollary~5.7]{Jin}
gives the assertion with simplicity for newforms of arbitrary character
and weight at least four. The derivative polynomials studied in
\cite{Jin,Jin2} use derivatives of the completed $L$-function.
Other related problems concern the separate parity parts
\cite[Theorems~1.1--1.2 and Remark~1.3]{KMRX} and the period
polynomials of symmetric-power $L$-functions \cite[\S\,1]{DX}.
Ono, Rolen and Sprung \cite[(1.7), Theorems~1.1, 1.3, 2.2 and \S\,4.1]{ORS}
use a unit-circle normalization, including a rotated example for
$\Delta$. Their generating series gives a different zeta-polynomial
whose symmetry locus is a vertical line.

Ordinary powers differ from eigenforms already at the first Fourier
coefficient. For each of our bases $f^m=q^m+O(q^{m+1})$, so for $m>1$
no scalar multiple is a normalized newform. At level one we can see
the failure of the eigenform property directly. For $g=\Delta^m$ the
usual Hecke operator is
\[
 \mathsf{T}_m g(\tau)=m^{K-1}\sum_{uv=m}v^{-K}\sum_{j=0}^{v-1}
             g\bigl((u\tau+j)/v\bigr).
\]
The sum over $j$ vanishes for each index not divisible by $v$. Only $u=1$,
$v=m$ and index $m$ contribute to $[q]\mathsf{T}_m g$, giving $1$, whereas
$[q]g=0$ for $m>1$. Craig and Raji \cite[Theorem~1.4]{CR} also proved
a circle theorem for nonzero nonnegative combinations of normalized
level-one eigenforms at even weights at least $120$. The sum of the
eigenbasis coordinates of $\Delta^m$ equals $[q]\Delta^m$, so for
$m>1$ such a combination is impossible even up to a common phase.
In their discussion of ordinary powers \cite[\S\,5.4.2, arXiv version]{CR},
Craig and Raji leave the range of their computations unspecified and
pose the problem as a question rather than a numbered conjecture for
all powers.

The study of multiplicative eta-products includes the work of Dummit,
Kisilevsky and McKay \cite{DKM}; see also Koike \cite[pp.~86, 89]{K},
Biagioli \cite[pp.~307--308]{B} and Voskresenskaya \cite[p.~253]{V}.
Koike's primitive integral-weight criterion gives the strict products
in Lemma~\ref{th:A1}. Martin allowed signed exponents
\cite[Th\'eor\`eme~1 and Corollaire~1, pp.~308--310]{M1}, \cite{M2}.
Of the $74$ cases in which both the form and its Fricke transform are
Hecke eigenforms, $31$ are noncuspidal. The $43$ cuspidal newforms
consist of the $28$ products and the $15$ proper quotients. For further
discussion of the list see \cite[\S\,9.4.2]{Z} and \cite[\S\,1.1]{OS}.
Martin and Ono \cite[Theorem~1]{MO} give the weight-two list with
trivial character at levels
\[
 11,14,15,20,24,27,32,36,48,64,80,144.
\]
The last four are proper quotients. For the second level-$48$ entry
of \cite{M1} the last exponent at argument $24$ is $-1$, as in
\cite{MO} and Section~\ref{sec:E.3}.

\subsection*{Conventions and organization}\label{sec:heading57}
Decimals in proof inequalities denote exact rational numbers. We take
principal arguments unless we specify a continuation. For a truncated
Fourier series we write $J_{\rm last}$ for the last retained index and
$J_{\rm omit}=J_{\rm last}+1$ for the first omitted index in the same
indexing. Section~\ref{sec:A}
contains the classification and the uniform circle proof. We establish
the angular formulas in Section~\ref{sec:B} and study the real pair in
Section~\ref{sec:C}. Section~\ref{sec:D} is an independent proof for
the discriminant. Sections~\ref{sec:E} and~\ref{sec:F} give examples,
plots and certified finite counts. The computational details are in
Section~\ref{sec:G}.
A Lean~4 formalization of the main results is available at
\url{https://github.com/AxiomMath/EtaPeriodPolynomials}.

\section{The circle theorem for all twelve profiles}\label{sec:A}

We prove the circle theorem by counting sign changes on a semicircle.
After scaling the variable, we obtain twelve families of real reciprocal
polynomials from the $28$ newforms. For large weights we determine signs
by deforming the integral through a stationary point. The stationary point
is degenerate at the initial angle, to an order that depends on the
family. The first negative sign occurs far enough from this angle that
we can use a single positivity estimate for all the signs we need.

\subsection{Normalized eta-products and the full integral}\label{sec:A.1}
We reduce Theorem~\ref{th:I} to a statement about normalized logarithms.
For a newform of weight $k$ and level $N$, we normalize by evaluating it at
$iy/\sqrt N$ and dividing its logarithm by $k$. For example,
$\eta(\tau)^{24}$ at level one and $\eta(2\tau)^{12}$ at level four
both give $2\log\eta(iy)$. After this normalization the power $m$ enters
only through the total weight $K=km$.

We call the pair $(n,S)$ in each row of Table~\ref{tab:88} a profile.
On $\mathcal H\coloneqq\{y\in\mathbb C:\Re y>0\}$ its normalized logarithm is
\begin{equation*}\tag{A1}\label{eq:A1}
L(y)\coloneqq\frac{2}{|S|}\sum_{\nu\in S}\log\eta(i\nu y/\sqrt n),\qquad y\in\mathcal H.
\end{equation*}
Here $S$ is a multiset, with repetitions counted both in the sum and in
$|S|$. We choose the logarithm of each eta factor to be real for $y>0$.
The logarithmic series from the product expansion converges absolutely
and locally uniformly on $\mathcal H$ and defines this holomorphic branch.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Profiles and exact base levels}\label{tab:88}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lll@{}}\toprule
$n$ & $S$ & $(N,k)$ \\\midrule
1 & 1,1 & $(1,12),(4,6),(9,4),(16,3),(36,2),(144,1)$ \\
2 & 1,2 & $(2,8),(8,4),(32,2),(128,1)$ \\
3 & 1,3 & $(3,6),(12,3),(27,2),(108,1)$ \\
4 & 1,1,2,4,4 & $(4,5)$ \\
5 & 1,5 & $(5,4),(20,2),(80,1)$ \\
6 & 1,2,3,6 & $(6,4),(24,2)$ \\
7 & 1,7 & $(7,3),(63,1)$ \\
8 & 1,1,2,4,8,8 & $(8,3)$ \\
11 & 1,11 & $(11,2),(44,1)$ \\
14 & 1,2,7,14 & $(14,2)$ \\
15 & 1,3,5,15 & $(15,2)$ \\
23 & 1,23 & $(23,1)$ \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

\begin{lemma}\label{th:A1}
The entries $(N,k)$ of Table~\ref{tab:88} are in bijection with the
newforms of Theorem~\ref{th:I}. Let $f$ correspond to one such entry and
$L$ to its row. For every integer $m\ge1$, with $K=km$, we have
\begin{equation*}\tag{A2}\label{eq:A2}
f(iy/\sqrt N)^m=e^{KL(y)},\qquad
 L(1/y)=L(y)+\log y,\qquad L(\bar y)=\overline{L(y)}
\end{equation*}
for $y\in\mathcal H$, where $\log y$ is real on the positive axis.
\end{lemma}

\begin{proof}
We use Koike's classification of primitive cuspidal eta-products of
integral weight \cite[theorem and Table~1, pp.~85--86]{K}. These are the
normalized cuspidal newforms with character under consideration.
For integers $\delta_1\ge\cdots\ge \delta_\mu\ge1$, Koike's criterion for
$\prod_{j=1}^{\mu}\eta(\delta_j\tau)$ is that $\mu$ be even and that
\[
 \sum_{j=1}^\mu \delta_j=24,\qquad \delta_j\mid \delta_1,\qquad
 \delta_j\delta_{\mu+1-j}=\delta_1\delta_\mu\quad(1\le j\le\mu).
\]
The weight is $\mu/2$ and the exact level is $\delta_1\delta_\mu$.

For $(N,k)$ in row $(n,S)$, multiply the entries of $S$ by $\sqrt{N/n}$
and repeat the resulting multiset $2k/|S|$ times. Both the dilation and
the repetition count are positive integers, as one sees from the table.
The smallest and largest elements of $S$ are $1$ and $n$, and
$\nu\mapsto n/\nu$ permutes $S$ with multiplicities. Thus all $2k$ arguments
divide the largest. In decreasing order, opposite arguments have product
$N$, and the sum of the arguments is
\[
\frac{2k}{|S|}\sqrt{\frac Nn}\sum_{\nu\in S}\nu=24.
\]
These are precisely the $28$ entries of Koike's table. On substituting
$\tau=iy/\sqrt N$, the factor indexed by $\nu$ becomes
$\eta(i\nu y/\sqrt n)$. Its repetition count gives the first identity
of \eqref{eq:A2} after raising the product to the power $m$.

For the second identity we use
$\eta(i/y)=y^{1/2}\eta(iy)$ on $\mathcal H$, with the square root
positive for $y>0$ \cite[\S~23.18, (23.18.5)--(23.18.7)]{DLMF}.
Equivalently, one can take positive twenty-fourth roots in
$\Delta(i/y)=y^{12}\Delta(iy)$ for $y>0$ and continue analytically.
Replacing $y$ by $y\sqrt n/\nu$ gives, for positive real $y$,
\[
\log\eta\left(\frac{i\nu}{y\sqrt n}\right)
 =\log\eta\left(\frac{i(n/\nu)y}{\sqrt n}\right)
   +\tfrac12\log y+\tfrac12\log(\sqrt n/\nu).
\]
The last terms for $\nu$ and $n/\nu$ cancel. Summing with the factor
$2/|S|$ proves the inversion formula on the positive axis, hence on
$\mathcal H$ by holomorphy. Conjugation in \eqref{eq:A2} follows from
the real coefficients in the logarithmic series.
\end{proof}

The same pairing determines the character and the Fricke eigenvalue.
Write $r_\delta$ for the multiplicity of the argument $\delta$ in the
base product. Every such $\delta$ divides $N$, and
$r_\delta=r_{N/\delta}$. Consequently
\[
 \sum_{\delta\mid N}\delta r_\delta
 =\sum_{\delta\mid N}(N/\delta)r_\delta=24,\qquad
 \prod_{\delta\mid N}\delta^{r_\delta}=N^k.
\]
The weight and exponents are integral, and both sums are divisible by
$24$. By the eta transformation criterion \cite[Proposition~2.5]{BS},
the character on units modulo $N$ is the Kronecker symbol
$\bigl(\frac{(-1)^kN^k}{\cdot}\bigr)$. For even $k$ it is trivial.
For odd $k$ the odd levels in the table are $3\pmod 4$, and the even
levels are divisible by four. Removing square factors from $-N$ thus
gives on units the character of the fundamental discriminant of
$\mathbb Q(\sqrt{-N})$, extended by zero on nonunits. We use Koike's
criterion for newness, since the transformation criterion alone does
not establish it.

In the convention
\[
(f|_k W_N)(\tau)=N^{k/2}(N\tau)^{-k}f(-1/(N\tau))
\]
the inversion formula on $\tau=iy/\sqrt N$ gives
$f|_k W_N=(-i)^k f$: the factor $(iy)^{-k}$ from the operator
multiplies $y^k$ from inversion. The identity extends to the upper
half-plane by holomorphy. For instance, the entry $(4,5)$ in row $n=4$
uses two copies of $(1,1,2,4,4)$. The product
$\eta(2\tau)^4\eta(4\tau)^4$ belongs to row $n=2$ and has level $8$,
although the least common multiple of its arguments is $4$. We always
scale by the exact base level $N$, even when the character conductor or
the level of the power is smaller.

We now allow every integer $K\ge2$ in each profile, whether or not any
weight in that row divides $K$. As in \eqref{eq:P}, put $d\coloneqq K-2$ and $h\coloneqq\lfloor d/2\rfloor$. Define
\begin{equation*}\tag{A3}\label{eq:A3}
R(X)\coloneqq\int_0^\infty e^{KL(y)}(y+X)^{d}\,\mathrm dy,\qquad
 P(\theta)\coloneqq e^{-id\theta/2}R(e^{i\theta}).
\end{equation*}
Whenever the first identity of \eqref{eq:A2} holds, substitution of
$\tau=iy/\sqrt N$ in \eqref{eq:P} gives
\begin{equation*}\tag{A4}\label{eq:A4}
r_{f^m}(z)=i^{K-1}N^{-(K-1)/2}R(i\sqrt N z).
\end{equation*}
Thus $|z|=1/\sqrt N$ corresponds to $|X|=1$. We shall prove the circle
assertion for the whole family \eqref{eq:A3}.

\begin{theorem}\label{th:A2}
For every row of Table~\ref{tab:88} and every integer $K\ge2$, the
polynomial $R$ has degree $K-2$ and all its zeros are simple and of
modulus one. It vanishes at $-1$ exactly when $K$ is odd.
\end{theorem}

\subsubsection*{Inversion and the choice of contour}\label{sec:heading181}
Inversion pairs the two parts of the integral on either side of $1$.
On the unit circle we can therefore recover $P$ from the real part of
one integral. The freedom to move its initial point will allow us to
choose a contour through a stationary point.

\begin{lemma}\label{th:A3}
The coefficients of $R$ are positive and reciprocal. Let $X=e^{i\theta}$
and let $\gamma$ be any piecewise smooth path in $\mathcal H$ that starts on the
open semicircle $\{|w|=1,\ \Re w>0\}$ and ends in a horizontal ray to the
right. Then
\begin{equation*}\tag{A5}\label{eq:A5}
P(\theta)=2\Re\int_\gamma e^{-id\theta/2}e^{KL(w)}(w+X)^{d}\,\mathrm dw.
\end{equation*}
To prove Theorem~\ref{th:A2} it suffices to find $h$ distinct
zeros of $P$ in $(0,\pi)$.
\end{lemma}

\begin{proof}
The eta product decays exponentially as $\Re y\to\infty$, uniformly in
$\Im y$, and so does $e^{KL(y)}$. Near $0$ on the positive axis we have
$e^{KL(y)}=y^{-K}e^{KL(1/y)}$, which gives convergence there as well.
Expanding the kernel in \eqref{eq:A3} and substituting $y\mapsto1/y$ on
$(0,1)$, we find
\begin{equation*}\tag{A6}\label{eq:A6}
[X^j]R=\binom{d}{j}\int_1^\infty e^{KL(y)}(y^j+y^{d-j})\,\mathrm dy>0
 \qquad(0\le j\le d).
\end{equation*}
Indeed, the Jacobian and the factor from inversion change the exponent
$d-j$ to $K-2-(d-j)=j$. In particular, $R$ has degree $d$ and its
coefficients are symmetric under $j\mapsto d-j$.

For $|X|=1$ the transformed kernel on the first part of the integral is
$(1+yX)^{d}$. Since $1+yX=X\overline{(y+X)}$ for real $y$, the two
integrals become complex conjugates upon multiplication by
$e^{-id\theta/2}$. This proves \eqref{eq:A5} on the ray from $1$ to
$\infty$ and shows that $P$ is real.

To move the initial point, let $\Omega$ denote the differential in
\eqref{eq:A5} and set $\iota(w)\coloneqq1/\bar w$. By \eqref{eq:A2},
\[
e^{KL(\iota(w))}=\bar w^K\overline{e^{KL(w)}},\qquad
 \iota(w)+X=\frac{X}{\bar w}\overline{(w+X)}.
\]
Combining these identities with $\mathrm d(1/\bar w)=-\mathrm d\bar w/\bar w^2$
and $K=d+2$ gives $\iota^*\Omega=-\overline\Omega$. On the unit
semicircle, which $\iota$ fixes pointwise, $\Omega$ is therefore purely
imaginary on tangent vectors. Integrating from $1$ along the arc to the
initial point of $\gamma$ leaves the real part unchanged. We can now
deform the path by holomorphy in the simply connected half-plane
$\mathcal H$. The vertical segments joining the two horizontal rays at
large real part have bounded length, so their integrals tend to zero by
exponential decay. This proves \eqref{eq:A5} for $\gamma$.

At the first endpoint $P(0)>0$ by \eqref{eq:A6}. At the other endpoint,
if $d=2h$ then
\[
(-1)^hP(\pi)=R(-1)=\int_0^\infty e^{KL(y)}(y-1)^{2h}\,\mathrm dy>0.
\]
If $d=2h+1$, reciprocity gives $R(-1)=0$. This zero is simple because
\[
R'(-1)=d\int_0^\infty e^{KL(y)}(y-1)^{d-1}\,\mathrm dy>0.
\]
Each zero of $P$ in $(0,\pi)$ gives a zero of $R$ on the open upper
semicircle and, by reality of the coefficients, its conjugate on the
lower semicircle. Thus $h$ distinct angles account for $2h$ distinct
zeros. Together with $-1$ in odd degree, they exhaust the degree, so
all are simple. For $K=2$ we have a nonzero constant by \eqref{eq:A6}.
\end{proof}

\subsection{A continuous branch of stationary points}\label{sec:A.2}
We follow a stationary point of the exponential factor in \eqref{eq:A5}
as $X$ moves along an upper unit arc ending at $-1$. At the initial angle
the stationary point lies on the unit circle. We resolve its degeneracy
by taking a fractional power of the angular displacement as parameter.
This choice will also give a bound for the phase near the initial angle.

For a fixed profile put
\[
b\coloneqq\frac{2\pi}{\sqrt n},\qquad
 a\coloneqq\frac{b}{12|S|}\sum_{\nu\in S}\nu,\qquad
 \sigma_1(j)\coloneqq\sum_{j_1\mid j}j_1.
\]
Expanding the logarithms in \eqref{eq:A1} gives
\begin{equation*}\tag{A7}\label{eq:A7}
L(y)=-ay+\sum_{j\ge1}\mathfrak a_j e^{-bjy},\qquad
 \mathfrak a_j\coloneqq-\frac{2}{|S|}\sum_{\substack{\nu\in S\\\nu\mid j}}
 \frac{\sigma_1(j/\nu)}{j/\nu},\qquad |\mathfrak a_j|\le2j.
\end{equation*}
For each $\nu\in S$ the coefficient at $j$ comes from factorizations
$j=\nu j_1j_2$ with $j_1,j_2\ge1$. The logarithm of the factor indexed by
$j_1$ contributes $-1/j_2$ before normalization. Summing over $j_2$ and
using $\sum_{j_2\mid\ell}1/j_2=\sigma_1(\ell)/\ell\le\ell$ gives both
the formula and the bound. The series and its termwise derivatives
converge exponentially on compact subsets of $\mathcal H$.

For $y\in\mathcal H$ with $y+X\ne0$ define
\begin{equation*}\tag{A8}\label{eq:A8}
\begin{aligned}
 H(y,X)&\coloneqq L(y)+\log(y+X),\\
 H_y(y,X)&=L'(y)+1/(y+X),\\
 \mathfrak{H}(y,X)&\coloneqq-H_{yy}(y,X)=1/(y+X)^2-L''(y).
 \end{aligned}
\end{equation*}
We take the principal logarithm at the stationary point and continue it
along each piece of the contour. Before the rotation in \eqref{eq:A5}
the integrand is
\[
e^{KL(y)}(y+X)^{K-2}=\frac{e^{KH(y,X)}}{(y+X)^2}.
\]
Thus the stationary equation is $H_y(y,X)=0$, with $H_{yy}=-\mathfrak{H}$.

\subsubsection*{The initial point}\label{sec:heading293}
The order of the first nonconstant term of $H$ at the initial point
depends on the profile. We first prove a lower bound for this order,
namely
\[
r\coloneqq\begin{cases}
 4& n=2,\\
 6& n=3,\\
 3& \text{otherwise}.
 \end{cases}
\]
We shall use the interval calculations of Section~\ref{sec:A.5} to
locate the initial point and to continue the branch. We enclose complex
values in rectangles with closed coordinate intervals and require strict
separation of bounds for each strict inequality. The following estimate
controls the series truncations in these calculations.

\begin{lemma}\label{th:A4}
Let $\Re y>0.25$ and let $0\le \ell\le3$ be an integer. Truncate
\eqref{eq:A7} at the last retained Fourier index $J_{\rm last}$.
If $bJ_{\rm last}>440$, the $\ell$th derivative of this truncation
differs from $L^{(\ell)}(y)$ by less than $10^{-34}$ in modulus.
\end{lemma}

\begin{proof}
In every row $b>1$. Each omitted term after $\ell$ differentiations has
modulus at most $2j(bj)^\ell e^{-bj/4}\le2(bj)^4e^{-bj/4}$. On
$x\ge440$ the logarithmic derivative of $x^4e^{-x/4}$ is at most
$4/440-1/4$. The first majorant is therefore at most
$2\cdot440^4e^{-110}$, and consecutive majorants have ratio at most
$e^{-(1/4-4/440)b}<0.79$. Their sum is less than
$2\cdot440^4e^{-110}/(1-0.79)<10^{-34}$.
\end{proof}

\begin{lemma}\label{th:A5}
For each row there exist points $Y$ and $X_0=e^{i\theta_0}$ on the unit
circle satisfying
\begin{equation*}\tag{A9}\label{eq:A9}
\Re Y>0.49,\quad -\pi/2<\arg Y<0,\quad 0<\theta_0<2,\quad
 \Re(Y+X_0)>0.54,
\end{equation*}
such that
\begin{equation*}\tag{A10}\label{eq:A10}
\partial_y^j H(Y,X_0)=0\quad(1\le j<r),\qquad
 \Im H(Y,X_0)=\theta_0/2.
\end{equation*}
\end{lemma}

\begin{proof}
For $n\le3$ we use a symmetry fixing the initial point. Take
$\theta_0=\arcsin(\sqrt n/2)$ and $Y=\bar X_0$, which satisfy
\eqref{eq:A9}. The identities $X_0-Y=i\sqrt n$ and $YX_0=1$ imply that
$\mathcal T(y)\coloneqq1/y-i\sqrt n$ fixes $Y$ and that
\[
\mathcal T(y)+X_0=\frac{Y(y+X_0)}{y}.
\]
For $n=1,2,3$ let $k_0=12,8,6$, respectively. In each case
$k_0a\sqrt n=b\sqrt n=2\pi$, so $e^{k_0L}$ has period $i\sqrt n$ by
\eqref{eq:A7}. Applying inversion in \eqref{eq:A2} and using $Y^{k_0}=1$
now gives
\[
e^{k_0 H(\mathcal T(y),X_0)}
 =y^{k_0}e^{k_0 L(y)}\left(\frac{Y(y+X_0)}{y}\right)^{k_0}
 =e^{k_0 H(y,X_0)}.
\]
The derivative $\mathcal T'(Y)=-1/Y^2$ has order $3,4,6$, respectively.
If the first nonconstant Taylor term of $e^{k_0H(\cdot,X_0)}$ at $Y$
has degree $j$, then composition with $\mathcal T$ multiplies its
coefficient by $\mathcal T'(Y)^j$. The identity just proved forces
this multiplier to be $1$, so $r\mid j$. Exponentiation preserves the
degree of the first nonconstant term, if present, since the derivative
of the exponential is nonzero. This proves the vanishing in \eqref{eq:A10}.

For $n>3$ we solve the stationary equation for $X$ as $w=e^{-i\vartheta}$
ranges over $0<\vartheta<\pi/2$. The desired degeneracy occurs at a
critical point of this map. Differentiating the inversion formula and
multiplying by $w$ gives
\[
-w^{-1}L'(1/w)=wL'(w)+1.
\]
The left side is $-\overline{wL'(w)}$ on the arc. It follows that
$\Re(wL'(w))=-1/2$, in particular $L'(w)\ne0$. The unique solution of
$H_y(w,X)=0$ is
\[
Z(w)\coloneqq-1/L'(w)-w.
\]
It lies on the unit circle since $|1+wL'(w)|=|wL'(w)|=|L'(w)|$.
The derivative of a local argument of $Z(e^{-i\vartheta})$ with respect
to $\vartheta$ is $\Im(-iwZ'(w)/Z(w))$, or equivalently
\begin{equation*}\tag{A11}\label{eq:A11}
\Re\left(-\frac{w}{Z(w)}\left(\frac{L''(w)}{L'(w)^2}-1\right)\right).
\end{equation*}

We bisect the interval $[(\upsilon_n-2)/1000,(\upsilon_n+2)/1000]$ in
$\vartheta$ using the following centers scaled by $1000$:
\[
\begin{array}{c|rrrrrrrrr}
 n&4&5&6&7&8&11&14&15&23\\\hline
 \upsilon_n&717&735&690&704&722&657&697&682&574.
 \end{array}
\]
In every row the derivative is positive at the left endpoint and
negative at the right. In Section~\ref{sec:A.5.1} we verify both signs
and the strict signs at $76$ successive midpoints using Lemma~\ref{th:A4}.
At each bisection we keep the half with opposite endpoint signs. By
continuity the final interval contains a zero of \eqref{eq:A11}.
For any such zero put $Y=w$, $X_0=Z(w)$ and $\theta_0=\arg X_0$.
The bounds \eqref{eq:A9} hold throughout the final interval.

At a zero of the argument derivative, the derivative of $Z(e^{-i\vartheta})$
vanishes because its modulus is constant. Thus $-iYZ'(Y)=0$, or
$L''(Y)=L'(Y)^2$. Since $1/(Y+X_0)=-L'(Y)$, we obtain
$H_y(Y,X_0)=\mathfrak{H}(Y,X_0)=0$, precisely the required vanishing for $r=3$.

The phase identity follows from inversion in all twelve rows. We have
$1/Y=\bar Y$, so $\overline{L(Y)}=L(Y)+i\arg Y$ and hence
$\Im L(Y)=-\arg(Y)/2$. Factoring $\exp(i(\arg Y+\theta_0)/2)$ out of
$Y+X_0$ leaves a real factor. The mean angle lies in $(-\pi/2,\pi/2)$,
and $\Re(Y+X_0)>0$ by \eqref{eq:A9}, so this factor is positive. Adding
$\arg(Y+X_0)=(\arg Y+\theta_0)/2$ to $\Im L(Y)$ gives
$\Im H(Y,X_0)=\theta_0/2$.
\end{proof}

\subsubsection*{Removing the degeneracy}\label{sec:heading412}
We rescale the stationary equation to balance its two leading variations.
Fix $Y,X_0$ as in Lemma~\ref{th:A5}. The function $H_y(Y+t,X_0)$ vanishes
to order at least $r-1$ in $t$, whereas at fixed $y$ the change in
$H_y(y,X)$ is of first order in $X-X_0$. We therefore write $t=pc$ and
choose the angular displacement to be $p^{r-1}$:
\begin{equation*}\tag{A12}\label{eq:A12}
p_*\coloneqq(\pi-\theta_0)^{1/(r-1)},\qquad
 0\le p\le p_*,\qquad \theta\coloneqq\theta_0+p^{r-1},\qquad X\coloneqq e^{i\theta}.
\end{equation*}
For $p>0$ and a complex variable $c$ put
\begin{equation*}\tag{A13}\label{eq:A13}
U_p(c)\coloneqq p^{1-r}H_y(Y+pc,X),\qquad
 G_p(c)\coloneqq p^{2-r}\mathfrak{H}(Y+pc,X),\qquad \partial_cU_p=-G_p.
\end{equation*}

We can remove the apparent singularities at $p=0$ explicitly. By
\eqref{eq:A10} we may write
\begin{equation*}\tag{A14}\label{eq:A14}
\mathfrak{H}(Y+t,X_0)=t^{r-2}P_0(t),\qquad H_y(Y+t,X_0)=t^{r-1}J_0(t)
\end{equation*}
with $P_0,J_0$ holomorphic near zero. For $w=Y+pc$ set
$\mathcal D\coloneqq w+X$, $\mathcal D_0\coloneqq w+X_0$ and
\[
\delta\coloneqq\frac{X-X_0}{p^{r-1}}
 =iX_0\int_0^1\exp(iu p^{r-1})\,\mathrm du,
\]
where the integral defines $\delta$ at zero. By convexity, a rectangle
containing the exponential for $0\le u\le1$ also contains its average.
This gives an enclosure for $\delta$ even on an interval containing zero.
Subtracting the rational terms at $X$ and $X_0$ in \eqref{eq:A8} gives
\begin{equation*}\tag{A15}\label{eq:A15}
\begin{aligned}
 U_p(c)&=c^{r-1}J_0(pc)-\frac{\delta}{\mathcal D\mathcal D_0},\\
 G_p(c)&=c^{r-2}P_0(pc)-p\delta\frac{\mathcal D+\mathcal D_0}{(\mathcal D\mathcal D_0)^2}.
 \end{aligned}
\end{equation*}
These expressions are regular at $p=0$, where the identity
$\partial_cU_p=-G_p$ continues to hold. To use them near zero we bound
separately the errors in the Taylor coefficients and the remainders of
the Taylor series.

\begin{lemma}\label{th:A6}
Choose $J_{\rm last}$ with $bJ_{\rm last}>440$ and truncate \eqref{eq:A7} there to compute the coefficients of
$\mathfrak{H}(Y+t,X_0)$ through degree $40$. At degree $j$ the error has modulus at
most $10^{-9}/0.39^j$. After including these errors, omit the known zero
coefficients below degree $r-2$ and shift the indices down by $r-2$.
The resulting intervals enclose the coefficients of $P_0$ through degree
$42-r$. At shifted index $j$, the coefficient of $J_0$ is $-1/(j+r-1)$
times that of $P_0$. For $|t|<0.39$ the remainder after degree $42-r$
in either series has modulus at most
\begin{equation*}\tag{A16}\label{eq:A16}
\mathcal E(t)\coloneqq 10^6\frac{|t|^{43-r}}{0.39^{41}(1-|t|/0.39)}.
\end{equation*}
\end{lemma}

\begin{proof}
On $|t|\le0.39$, the bounds in \eqref{eq:A9} give $\Re(Y+t)>0.10$ and
$|Y+t+X_0|>0.15$. Each omitted term of $L''(Y+t)$ has modulus at most
$2(bj)^3e^{-0.1bj}$. Applying the logarithmic derivative estimate of
Lemma~\ref{th:A4} to $x^3e^{-0.1x}$ and using $b>1$ bounds the sum by
\[
\frac{2\cdot440^3e^{-44}}{1-e^{-(0.1-3/440)}}<10^{-9}.
\]
Cauchy's estimates on $|t|=0.39$ now give the errors in the individual
coefficients of $\mathfrak{H}$.

For the remainder we need a bound on $\mathfrak{H}$ itself. Split $e^{-0.1bj}$
into two equal factors and use the maximum of $x^3e^{-0.05x}$ at $x=60$.
On the same disk we obtain
\[
|\mathfrak{H}(Y+t,X_0)|\le\frac{1}{0.15^2}
   +2(60^3e^{-3})\sum_{j\ge1}e^{-0.05j}<10^6.
\]
By Cauchy's estimates each term of degree $j\ge41$ is bounded by
$10^6(|t|/0.39)^j$. Summing the geometric series and dividing by
$|t|^{r-2}$ gives \eqref{eq:A16} for $P_0$, including $t=0$ by continuity.
For $J_0$ we use $H_y(Y,X_0)=0$ and $H_{yy}=-\mathfrak{H}$ to write
\[
t^{r-1}J_0(t)=-\int_0^t u^{r-2}P_0(u)\,\mathrm du.
\]
Termwise integration proves the coefficient rule. Since
$1/(j+r-1)\le1$, the same majorant applies to the remainder for $J_0$.
\end{proof}

\subsubsection*{Continuation and variation of the phase}\label{sec:heading496}
We choose a continuous branch of zeros of $U_p$ on the entire parameter
interval. Two features of the branch will be important. The distance of
the stationary point from the unit circle determines the rate of change
of the phase. The arguments of $y+X$ and of the scaled second derivative
determine the correction needed to take a positive real part.

\begin{lemma}\label{th:A7}
There exists a continuous function $c(p)$ on $[0,p_*]$, smooth for $p>0$,
such that $U_p(c(p))=0$. The stationary point $y\coloneqq Y+pc(p)$ is real
at $p=p_*$. Put
\begin{equation*}\tag{A17}\label{eq:A17}
\begin{gathered}
 D\coloneqq y+X,\qquad G\coloneqq G_p(c(p)),\\
 \beta\coloneqq\tfrac12\arg G+2\arg D,\qquad
 \phi\coloneqq\Im H(y,X)-\theta/2.
 \end{gathered}
\end{equation*}
With principal arguments and with removable values taken at $p=0$, we have
\begin{equation*}\tag{A18}\label{eq:A18}
\begin{gathered}
 \Re y>0.48,\qquad \Re D>0.5,\qquad |D|<2.1,\qquad |\Im D|<1,\\
 \Re G>0,\qquad \theta-\beta>0.6,\qquad
 0<\frac{|y|^2-1}{p|D|^2}<M_r,\\
 M_3\coloneqq3.7,\qquad M_4=M_6\coloneqq2.6.
 \end{gathered}
\end{equation*}
The endpoint values and the phase bound are
\begin{equation*}\tag{A19}\label{eq:A19}
\phi(0)=0,\qquad \phi(p_*)=-\pi/2,\qquad \beta(p_*)=0,\qquad
 -\phi(p)\le\frac{(r-1)M_r}{2r}p^r.
\end{equation*}
\end{lemma}

\begin{proof}
We prove existence by contraction on short parameter intervals. On each
interval we prove uniqueness in a larger rectangle than the one needed
for existence. This extra room allows us to identify the solutions at
common endpoints and to prove reality at $p_*$.

For each row we cover $[0,p_*]$ by successive closed cells
$[j/m_0,(j+1)/m_0]$, taking $m_0=1800$ for $n=3$ and $m_0=600$
otherwise. In Section~\ref{sec:A.5.1} we perform the tests on enclosures
of whole cells, including any part of the last cell beyond $p_*$. When
we evaluate a function on a complex rectangle, the enclosure includes
its values for all arguments in that rectangle and all parameters in
the cell.

Near $p=0$ we use \eqref{eq:A15} and Lemma~\ref{th:A6} to evaluate
$U_p$ when $|pc|<0.11$ and $G_p$ when $|pc|<0.205$. Otherwise we use
\eqref{eq:A13} and Lemma~\ref{th:A4}. For $r=6$ and $p<0.6$ we sharpen
the direct estimate for $\mathfrak{H}(w,X)$ by expanding about the midpoint $w_c$
of the rectangle for $w$. To $\mathfrak{H}(w_c,X)$ we add $w-w_c$ times an
enclosure of
\[
\mathfrak{H}_y(w,X)=-2/(w+X)^3-L'''(w)
\]
on the entire rectangle. Indeed, the segment from $w_c$ to $w$ lies in
the rectangle, so the enclosure contains the average of the derivative
along that segment.

Let $p_{\rm mid}$ denote the midpoint of the parameter enclosure. We obtain a
trial center $c_\circ$ by four Newton steps for $U_{p_{\rm mid}}(c)=0$. In the
first cell we start from $Y$ if $r=3$ and from $0.6-0.12i$ otherwise.
In each later cell we start from the preceding center. The proof depends
only on the inclusion tests below, independently of the accuracy of the
trial center.

For $p_{\rm mid}<0.07$ we enclose $U_p(c_\circ)$ directly. For $p_{\rm mid}\ge0.07$ we
first estimate the variation of its unscaled numerator
$H_y(Y+pc_\circ,X)$ about $p_{\rm mid}$. Since $H_{yy}=-\mathfrak{H}$ and
$\mathrm d X/\mathrm d p=(r-1)ip^{r-2}X$, the derivative of the numerator
with respect to $p$ is
\begin{equation*}\tag{A20}\label{eq:A20}
p^{r-2}\left(-G_p(c_\circ)c_\circ-\frac{(r-1)iX}{(Y+pc_\circ+X)^2}\right).
\end{equation*}
Integrating along the segment from $p_{\rm mid}$ to $p$ shows that the numerator
lies in its value at $p_{\rm mid}$ plus $p-p_{\rm mid}$ times an enclosure of this
derivative over the cell. We divide the resulting enclosure by $p^{r-1}$.

Take $M_{\rm inv}$ to be the reciprocal of the midpoint of the enclosure of
$G_p(c_\circ)$. For concentric closed rectangles $C,C'$ centered at
$c_\circ$, our tests are
\begin{equation*}\tag{A21}\label{eq:A21}
\begin{aligned}
 c_\circ+M_{\rm inv} U_p(c_\circ)+(1-M_{\rm inv}G_p(C))(C-c_\circ)&\subset\operatorname{int} C,\\
 C\subset\operatorname{int} C',\qquad |1-M_{\rm inv}G_p(C')|&<1.
 \end{aligned}
\end{equation*}
We start with a square $C$ of half-width $1.35$ times an upper bound for
$|M_{\rm inv} U_p(c_\circ)|$, plus $0.00001$. We multiply the half-width by $1.5$
if necessary, making at most five tests. For $C'$ we use the larger of
twice the accepted half-width and a fixed minimum. This minimum is
$0.005$ if $r=6$ and $p_{\rm mid}<0.6$, and $0.023$ otherwise. We verify these
inclusions in Section~\ref{sec:A.5.1}.

To justify the tests, fix $p$ in the cell and consider the map
$c\mapsto c+M_{\rm inv} U_p(c)$. Its derivative is $1-M_{\rm inv}G_p(c)$. Integration from
$c_\circ$ to $c\in C$ places the image of $c$ in the first enclosure
of \eqref{eq:A21}, hence in $C$. Integration between any two points of
$C'$ gives a Lipschitz constant strictly below one, uniform over the
cell. The contraction theorem on $C$ gives a fixed point, and the
Lipschitz bound on $C'$ excludes any other fixed point there. Since
$M_{\rm inv}\ne0$, these fixed points are precisely the zeros of $U_p$.

The iterates from $c_\circ$ converge uniformly in $p$ on the cell, so
the fixed point depends continuously on $p$. By \eqref{eq:A21} we have
$G_p\ne0$ there, and the implicit function theorem gives smoothness for
$p>0$. For each consecutive pair of cells we check that the second
existence rectangle lies inside the first uniqueness rectangle. Both
solutions at the common endpoint then lie in the first uniqueness
rectangle and must agree. This gives the required continuous branch on
$[0,p_*]$. Local implicit uniqueness gives smoothness across every
positive cell endpoint as well.

On every cell meeting $p_*$ we also check that
$(\bar y-Y)/p\in\operatorname{int}C'$. At $p=p_*$ we have $X=-1$, so
conjugation preserves the stationary equation by \eqref{eq:A2}. Both
$(\bar y-Y)/p$ and $c(p)$ are then zeros of $U_p$ in $C'$. Uniqueness
implies $\bar y=y$.

We verify \eqref{eq:A18} by interval evaluation on each cell. To include
the initial cell, we use $|Y|=1$ to remove the singularity in the quotient:
\[
\frac{|y|^2-1}{p|D|^2}
 =\frac{2\Re(\bar Y c(p))+p|c(p)|^2}{|D|^2}.
\]
The right side is continuous at $p=0$.

The positive real parts of $D$ and $G$ ensure continuity of both phases
in \eqref{eq:A17}. We have $\phi(0)=0$ by Lemma~\ref{th:A5}. At $p_*$
the point $y$ is real and positive. Here $D=y-1$ and $G$ are real,
hence positive by \eqref{eq:A18}. It follows that $H(y,-1)$ is real,
so $\phi(p_*)=-\pi/2$ and $\beta(p_*)=0$.

For $p>0$ we differentiate $\phi$ with respect to $\theta$. The term in
$\mathrm d y/\mathrm d\theta$ vanishes by stationarity, leaving
\begin{equation*}\tag{A22}\label{eq:A22}
\frac{\mathrm d\phi}{\mathrm d\theta}
 =\Re\frac{X}{D}-\frac12=\frac{1-|y|^2}{2|D|^2}.
\end{equation*}
For the last equality, expand $2\Re(X\bar D)-|D|^2$ and use $|X|=1$.
By \eqref{eq:A18} we have $0<-\mathrm d\phi/\mathrm d\theta<M_r p/2$.
Integrating from the initial angle with
$\mathrm d\theta=(r-1)p^{r-2}\,\mathrm d p$ and using continuity at zero gives
\[
-\phi(p)\le\frac{(r-1)M_r}{2}\int_0^p u^{r-1}\,\mathrm du
 =\frac{(r-1)M_r}{2r}p^r,
\]
as asserted in \eqref{eq:A19}.

We can now identify the exact order of vanishing in Lemma~\ref{th:A5}.
By \eqref{eq:A15}, $G_0(c(0))=c(0)^{r-2}P_0(0)$ has positive real part.
Thus $P_0(0)\ne0$. By \eqref{eq:A14} and $\mathfrak{H}=-H_{yy}$, the first
nonconstant term of $H(Y+t,X_0)$ has degree $r$.
\end{proof}

\subsection{Positivity after the phase correction}\label{sec:A.3}
We prove that a rotation determined at the stationary point makes the
real part of the contour integral positive. The two terms in $\beta$
come from the amplitude and the quadratic term of the exponent. At
$w=y$ the amplitude $(w+X)^{-2}$ has argument $-2\arg D$. The quadratic
term in $H(w,X)-H(y,X)$ is $-p^{r-2}G(w-y)^2/2$, which is negative
real in the direction $-\tfrac12\arg G$ modulo $\pi$. We compensate for
both angles, although the contour itself need not follow this direction.

\begin{proposition}\label{th:A8}
In the notation of Lemma~\ref{th:A7}, suppose that $0<p\le p_*$,
$K\ge64$ and $Kp^r\ge3$. There is a contour $\gamma$ as in
Lemma~\ref{th:A3} for which
\begin{equation*}\tag{A23}\label{eq:A23}
\Re\int_\gamma e^{i\beta}\frac{|D|^2}{(w+X)^2}
    \exp\bigl(K[H(w,X)-H(y,X)]\bigr)\,\mathrm dw>0.
\end{equation*}
\end{proposition}

\subsubsection*{The two pieces of the contour}\label{sec:heading668}
We use a straight segment from a point $w_\circ$ on the right unit
semicircle to $y$, followed by the horizontal ray from $y$ to the right.
We call these the left and right pieces, respectively. Throughout the
proof of Proposition~\ref{th:A8} and its supporting lemmas we assume
$0<p\le p_*$, $K\ge64$ and $Kp^r\ge3$.

We choose $w_\circ$ separately on each parameter cell of
Lemma~\ref{th:A7}. If we certify $\theta_0+p_{\rm mid}^{r-1}<1.97$ at the
midpoint $p_{\rm mid}$ of the cell enclosure, we take
\[
w_\circ\coloneqq Y\exp(-ip\nu),\qquad
 \nu\coloneqq\frac{\kappa}{1+1.7p},\qquad
 \kappa\coloneqq\begin{cases}0.25&n=3,\\0.65&n\ne3.\end{cases}
\]
Otherwise we take $w_\circ\coloneqq-X\exp(0.19i)$. Either choice from
adjacent cells is valid at their common endpoint.

Both choices give $|w_\circ|=1$. We verify $\Re w_\circ>0.25$ in
Section~\ref{sec:A.5.1}. Since $|y|>1$ for $p>0$ by \eqref{eq:A18},
the scaled displacement $\mathfrak{d}_p\coloneqq(y-w_\circ)/p$ is nonzero. For the
first choice of $w_\circ$ we avoid division by a small $p$ by writing
\begin{equation*}\tag{A24}\label{eq:A24}
\mathfrak{d}_p=c(p)+Yi\nu\exp(-ip\nu/2)\operatorname{sinc}(p\nu/2),\qquad
 \operatorname{sinc}(x)\coloneqq\begin{cases}\sin(x)/x&x\ne0,\\1&x=0.\end{cases}
\end{equation*}
The entire contour lies in $\mathcal H$, since $\Re y>0.48$. On the
ray $\Re(w+X)\ge\Re D>0$; on the segment we check $w+X\ne0$ in the
interval estimates below.

On each piece let $v$ be the distance from $y$ divided by $p$. We
write the displacement from $y$ using a sign $\varsigma$ and a unit
vector $V_{\rm dir}$:
\[
w=y+\varsigma pvV_{\rm dir},\qquad
 (\varsigma,V_{\rm dir})=
 \begin{cases}
  (-1,\mathfrak{d}_p/|\mathfrak{d}_p|)&\text{on the left},\quad 0\le v\le |\mathfrak{d}_p|,\\
  (1,1)&\text{on the right},\quad 0\le v<\infty.
 \end{cases}
\]
The segment runs from $v=|\mathfrak{d}_p|$ to $v=0$. Reversing these limits cancels
the minus sign in its differential, so both integrals have the factor
$pV_{\rm dir}\,\mathrm dv$. We scale $v$ by the size of the quadratic term and
put
\begin{equation*}\tag{A25}\label{eq:A25}
\mathfrak{b}\coloneqq\sqrt{|G|\max(3,64p^r)},\qquad
 s\coloneqq v\sqrt{Kp^r|G|},\qquad s_0\coloneqq v\mathfrak{b}\le s.
\end{equation*}
Indeed, $Kp^r\ge\max(3,64p^r)$ by the hypotheses of
Proposition~\ref{th:A8}. For fixed $v$ the lower bound $s_0$ is
independent of the weight.

On each piece define
\begin{equation*}\tag{A26}\label{eq:A26}
\mathfrak{h}(v)\coloneqq\frac{H(y,X)-H(w,X)}{|G|p^r},\qquad
 Q(v)\coloneqq\frac{\mathfrak{h}(v)}{v^2}.
\end{equation*}
We have $\mathfrak{h}(0)=\mathfrak{h}'(0)=0$ by stationarity, so $Q$ extends continuously to
$Q(0)=\mathfrak{h}''(0)/2$. The change of variables gives
\[
s^2Q=K[H(y,X)-H(w,X)],\qquad
 \sqrt{Kp^{r-2}|G|}\,p\,\mathrm dv=\,\mathrm d s.
\]
After multiplication by the positive factor $\sqrt{Kp^{r-2}|G|}$, the
contribution of either piece to the real part in \eqref{eq:A23} is
therefore the integral with respect to $s$ of
\begin{equation*}\tag{A27}\label{eq:A27}
\begin{aligned}
 \mathcal I(s)&\coloneqq W_{\rm amp}\exp(-s^2\Re Q)\cos(\gamma_{\rm dir}-s^2\Im Q),\\
 W_{\rm amp}&\coloneqq\left|\frac{D}{w+X}\right|^2,\qquad
 \gamma_{\rm dir}\coloneqq\beta+\arg V_{\rm dir}-2\arg(w+X).
 \end{aligned}
\end{equation*}
The cosine depends on $\gamma_{\rm dir}$ only modulo $2\pi$. To evaluate $\Im Q$
we need the chosen continuation of the logarithm in $H$. We recover it
by integrating $\mathfrak{h}''$ twice from the stationary point.

\subsubsection*{Bounds on the finite pieces}\label{sec:heading742}
We estimate the central contributions on the fixed interval $0\le s\le4$.
Only a finite part of the ray is needed for this estimate. In the $v$
coordinate we take the cutoffs
\[
T_{\rm seg}\coloneqq\begin{cases}|\mathfrak{d}_p|&\text{on the left},\\4/\mathfrak{b}&\text{on the right},\end{cases}
 \qquad s_{\rm end}\coloneqq T_{\rm seg}\sqrt{Kp^r|G|}.
\]
On the right $s_{\rm end}\ge T_{\rm seg}\mathfrak{b}=4$. On the left the segment may end before
$s=4$, so we extend $\mathcal I$ by zero for $s>s_{\rm end}$.

\begin{lemma}\label{th:A9}
On both finite pieces, for $0\le v\le T_{\rm seg}$ we have
\begin{equation*}\tag{A28}\label{eq:A28}
\Re Q>0.1,\qquad
 W_{\rm amp}\exp\bigl((0.1-\Re Q)\max(4,s_0)^2\bigr)<1.5.
\end{equation*}
The central contributions satisfy
\begin{equation*}\tag{A29}\label{eq:A29}
\int_0^4\mathcal I(s)\,\mathrm d s>
 \begin{cases}0.44&\text{on the right},\\0.30&\text{on the left}.\end{cases}
\end{equation*}
At the end of the finite piece on the right we have
\begin{equation*}\tag{A30}\label{eq:A30}
\Re \mathfrak{h}(T_{\rm seg})>0.15T_{\rm seg}^2,\qquad \Re \mathfrak{h}'(T_{\rm seg})>0.25T_{\rm seg}.
\end{equation*}
\end{lemma}

\begin{proof}
We use different subdivisions for $v$ and $s$. In the $v$ coordinate
we can estimate the change of $H$ from its second derivative without
subtracting nearly equal values. In the $s$ coordinate we can integrate
over a fixed interval for every $K$. The only relation between these
subdivisions that we need is $s\ge v\mathfrak{b}$, so the estimates are uniform
in the admissible weights. We give the interval calculations in
Section~\ref{sec:A.5.1}.

Differentiating \eqref{eq:A26} twice and using \eqref{eq:A13} gives
\begin{equation*}\tag{A31}\label{eq:A31}
\mathfrak{h}''(v)=\mathcal C(v)\coloneqq V_{\rm dir}^2G_p(c(p)+\varsigma vV_{\rm dir})/|G|.
\end{equation*}
Indeed, $(\mathrm d w/\mathrm d v)^2=p^2V_{\rm dir}^2$, and the factor $p^{r-2}$
in $\mathfrak{H}$ cancels the remaining power of $p$ in the denominator of $\mathfrak{h}$.
For a mesh of $J_{\rm mesh}$ equal intervals on $[0,T_{\rm seg}]$, put
$\lambda\coloneqq T_{\rm seg}/J_{\rm mesh}$ and $x\coloneqq v/\lambda$.
For $0\le j<J_{\rm mesh}$ take a rectangle
$\mathcal C_j$ enclosing $\mathcal C(\lambda x)$ for $j\le x\le j+1$.
On each interval we also verify $\Re w>0.25$ and $|w+X|>0$. On the left
we have $w=y-(x/J_{\rm mesh})p\mathfrak{d}_p$. For the second choice of $w_\circ$ we use the
equivalent affine expressions
\[
w=(1-x/J_{\rm mesh})y-(x/J_{\rm mesh})X e^{0.19i},\qquad
 w+X=(1-x/J_{\rm mesh})D+(x/J_{\rm mesh})X(1-e^{0.19i}).
\]

To integrate the curvature, define
\[
U_j^*\coloneqq\int_0^j\mathcal C(\lambda x)\,\mathrm dx,\qquad
 M_j^*\coloneqq\int_0^j(j-x)\mathcal C(\lambda x)\,\mathrm dx.
\]
Both integrals vanish at $j=0$. In passing from $M_j^*$ to $M_{j+1}^*$
the weight on $[0,j]$ increases by one, contributing $U_j^*$. On the
new interval $[j,j+1]$ the weight is nonnegative with integral $1/2$,
so the contribution belongs to $\mathcal C_j/2$. We obtain the enclosures
\begin{equation*}\tag{A32}\label{eq:A32}
M_{j+1}^*\in M_j^*+U_j^*+\mathcal C_j/2,\qquad
 U_{j+1}^*\in U_j^*+\mathcal C_j.
\end{equation*}
Since $\mathfrak{h}(0)=\mathfrak{h}'(0)=0$, the substitution $v=\lambda x$ gives
\[
 \mathfrak{h}(T_{\rm seg})=\lambda^2 M_{J_{\rm mesh}}^*,\qquad
 \mathfrak{h}'(T_{\rm seg})=\lambda U_{J_{\rm mesh}}^*.
\]
As $T_{\rm seg}=\lambda J_{\rm mesh}$, we check \eqref{eq:A30} by comparing
$\Re M_{J_{\rm mesh}}^*/J_{\rm mesh}^2$ with $0.15$ and
$\Re U_{J_{\rm mesh}}^*/J_{\rm mesh}$ with $0.25$.

For a point $x=j+t$ within the interval, $0\le t\le1$, Taylor's formula
with integral remainder gives
\[
\mathfrak{h}(\lambda x)/\lambda^2\in M_j^*+tU_j^*+t^2\mathcal C_j/2.
\]
When $j=0$ we can cancel $t^2$ before dividing to obtain
$Q\in\mathcal C_0/2$, also at the origin by continuity. For $j\ge1$
put $q_j\coloneqq M_j^*/j^2$. Dividing by $(j+t)^2$ and subtracting
$q_j$ inside the fraction gives
\begin{equation*}\tag{A33}\label{eq:A33}
Q\in q_j+\frac{t}{(j+t)^2}
 \left[U_j^*-2jq_j+t(\mathcal C_j/2-q_j)\right].
\end{equation*}
The derivative of $t/(j+t)^2$ is $(j-t)/(j+t)^3\ge0$ on $[0,1]$.
The prefactor thus lies in $[0,1]/(j+1)^2$. These enclosures avoid
division by a small displacement from $y$.

On a left interval with $s_0>4$ throughout, only $\Re Q$ is needed,
since no point contributes to the central integral. If also $pv>0.3$
throughout and the curvature estimate does not give $\Re Q>0.2$, we
compute the real part directly from
\[
\Re Q=\frac{\Re(L(y)-L(w))+\log|D/(w+X)|}{gp^rv^2}.
\]
We retain the complex enclosures of \eqref{eq:A32} for the subsequent
intervals. In this way we check both inequalities of \eqref{eq:A28} on
every interval.

For \eqref{eq:A29} we partition $[0,4]$ into $16$ intervals of length
$1/4$. For each $[u,u+1/4]$ we must include every $v$ that can correspond
to a point of this interval at any admissible weight. Starting at $v=0$,
we accumulate the coordinatewise interval hulls of the enclosures for
$Q$, $\gamma_{\rm dir}$ and $W_{\rm amp}$. We omit only subintervals on which $s_0>4$
has been proved. We use the accumulated hulls as soon as $u+1/4$ is
strictly smaller than $\mathfrak{b}$ times the right endpoint of the current
$v$ interval, or upon reaching $T_{\rm seg}$. In the former case all later $v$
satisfy $s\ge v\mathfrak{b}>u+1/4$; in the latter we have covered the whole piece.

Let $c_{\rm low}$ be the resulting lower bound for the cosine in \eqref{eq:A27}
on $[u,u+1/4]$. When $c_{\rm low}>0$ we multiply by a lower bound for
$W_{\rm amp}\exp(-s^2\Re Q)$, using the lower bound for $W_{\rm amp}$ and the upper
bounds for $s^2$ and $\Re Q$. When $c_{\rm low}\le0$ we instead need an upper
bound for this positive factor, so we use the upper bound for $W_{\rm amp}$
and the lower bounds for $s^2$ and $\Re Q$. On the left we take the
minimum of the resulting lower bound and zero unless we have certified
$u+1/4<T_{\rm seg}\mathfrak{b}\le s_{\rm end}$. This includes the possible zero extension beyond
the segment. Summing the $16$ lower bounds with weight $1/4$ gives a
lower bound for the integral in \eqref{eq:A29}.

On each side we try $J_{\rm mesh}=16,32,64,128,256$ in this order. We accept a
subdivision only when it covers all $16$ intervals in $s$ and proves
all the required inequalities. In Section~\ref{sec:A.5.1} we obtain
such a subdivision on each side in every parameter cell.
\end{proof}

\subsubsection*{Convexity on the ray}\label{sec:heading869}
We bound the remainder of the ray integral using the tangent to $\Re \mathfrak{h}$
at $T_{\rm seg}$. By \eqref{eq:A31}, convexity beyond $T_{\rm seg}$ follows from positivity
of $\Re \mathfrak{H}$ at horizontal distances $u=pv\ge4p/\mathfrak{b}$ from $y$.

\begin{lemma}\label{th:A10}
For $u\ge4p/\mathfrak{b}$ one has $\Re \mathfrak{H}(y+u,X)>0$.
\end{lemma}

\begin{proof}
We handle $u\le4$ by interval bisection. Near $Y$, both $p$ and $u$
contribute to the displacement $y+u-Y=pc(p)+u$. We therefore divide
$\mathfrak{H}$ by $(p+u)^{r-2}$ rather than by $p^{r-2}$. Put
\[
\varrho\coloneqq\frac{p}{p+u},\qquad \omega\coloneqq1+\varrho(c(p)-1),\qquad
 t_0\coloneqq y+u-Y=(p+u)\omega.
\]
From $u\ge4p/\mathfrak{b}$ we have $0\le\varrho\le \mathfrak{b}/(\mathfrak{b}+4)$. If the enclosure of
$p+u$ contains zero, we start with $[0,1]$ for $\varrho$ and impose this
upper bound without dividing by $p+u$.

Set $\mathcal D\coloneqq y+u+X$ and $\mathcal D_0\coloneqq y+u+X_0$.
As in \eqref{eq:A15}, we have
\[
 \mathcal D^{-2}-\mathcal D_0^{-2}
 =-p^{r-1}\delta\frac{\mathcal D+\mathcal D_0}{(\mathcal D\mathcal D_0)^2}.
\]
Using \eqref{eq:A14} for the term at $X_0$ gives
\begin{equation*}\tag{A34}\label{eq:A34}
\frac{\mathfrak{H}(y+u,X)}{(p+u)^{r-2}}
 =\omega^{r-2}P_0(t_0)-p\varrho^{r-2}\delta\frac{\mathcal D+\mathcal D_0}{(\mathcal D\mathcal D_0)^2}.
\end{equation*}
If we can certify $|t_0|<0.18$, we evaluate \eqref{eq:A34} using
Lemma~\ref{th:A6}. Otherwise we evaluate $\mathfrak{H}$ directly. Beginning with
$[0,4]$, we discard only intervals wholly below $4p/\mathfrak{b}$ and bisect any
remaining interval on which positivity is still undecided. In
Section~\ref{sec:A.5.1} we obtain strict positivity on the required
portion of each cell at depth at most $15$.

For $u\ge4$ we compare the terms of $\mathfrak{H}$ analytically. By \eqref{eq:A18},
$\Re(y+u)>u+0.48$. For each $j\ge1$ the function $b^2e^{-bj(u+0.48)}$
has logarithmic derivative $2/b-j(u+0.48)<0$ for $b\ge1.3$. Every row
has $b\ge 2\pi/\sqrt{23}>1.3$. Using $|\mathfrak a_j|\le2j$ in
\eqref{eq:A7}, we obtain
\[
\begin{aligned}
 |L''(y+u)|&\le2(1.3)^2\sum_{j\ge1}j^3 e^{-1.3j(u+0.48)}\\
 &\le\frac{2(1.3)^2e^{-1.3(u+0.48)}}{1-8e^{-1.3(u+0.48)}}
 <\frac{0.9}{(u+2.1)^2}.
\end{aligned}
\]
The ratio of successive summands is at most $8e^{-1.3(u+0.48)}$ since
$(1+1/j)^3\le8$. For the last inequality, at $u=4$ we use
$e^{-5.824}<0.003$. After multiplication of the fraction by $(u+2.1)^2$,
its numerator decreases because $2/(u+2.1)<1.3$, whereas its denominator
increases. The inequality therefore holds for every $u\ge4$.

For the rational term, \eqref{eq:A18} gives $u+0.5<|D+u|<u+2.1$ and
$|\Im D|<1$. Hence $2(\Im D)^2/|D+u|^2<2/(4.5)^2<0.1$ and
\[
\Re (D+u)^{-2}=|D+u|^{-2}\left(1-\frac{2(\Im D)^2}{|D+u|^2}\right)
 >\frac{0.9}{(u+2.1)^2}.
\]
Subtracting $\Re L''(y+u)$ leaves a strictly positive real part.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{th:A8}]
We compare the central contributions in \eqref{eq:A29} with the three
remaining integrals. On the left, for $s\ge4$ up to the end of the
segment, we have $s\ge\max(4,s_0)$. Since $0.1-\Re Q<0$, \eqref{eq:A28}
gives
\[
|\mathcal I(s)|\le e^{-0.1s^2}W_{\rm amp}\exp\bigl((0.1-\Re Q)s^2\bigr)
 \le 1.5e^{-0.1s^2}
\]
and beyond the segment $\mathcal I$ is zero. On the entire ray we have
$|D+pv|\ge|D|$ because $\Re D>0$, so $W_{\rm amp}\le1$. Thus on the finite
part of the ray with $4\le s\le s_{\rm end}$ we have
$|\mathcal I(s)|\le e^{-0.1s^2}$.

For $v\ge T_{\rm seg}$ on the ray, $\Re \mathfrak{h}$ is convex by Lemma~\ref{th:A10} and
\eqref{eq:A31}. It lies above its tangent at $T_{\rm seg}$, so \eqref{eq:A30}
gives
\[
\begin{aligned}
 s^2\Re Q=Kp^r|G|\Re \mathfrak{h}(v)
 &\ge Kp^r|G|\bigl(0.15T_{\rm seg}^2+0.25T_{\rm seg}(v-T_{\rm seg})\bigr)\\
 &=0.15s_{\rm end}^2+0.25s_{\rm end}(s-s_{\rm end}).
\end{aligned}
\]
Integrating the corresponding exponential from $s_{\rm end}$ to infinity bounds
the remaining absolute integral by
$e^{-0.15s_{\rm end}^2}/(0.25s_{\rm end})\le e^{-2.4}$, since $s_{\rm end}\ge4$.

Subtracting all three bounds from the two central contributions, we
find that the left side of \eqref{eq:A23} multiplied by
$\sqrt{Kp^{r-2}|G|}$ is greater than
\[
\begin{aligned}
 0.44+0.30-2.5\int_4^\infty e^{-0.1s^2}\,\mathrm d s-e^{-2.4}
 &\ge 0.74-\frac{2.5e^{-1.6}}{0.8}-e^{-2.4}>0.
\end{aligned}
\]
Here $s^2\ge16+8(s-4)$ bounds the Gaussian integral by $e^{-1.6}/0.8$,
and $e^{-1.6}<0.202$, $e^{-2.4}<0.091$. The scaling factor is positive,
so \eqref{eq:A23} follows.
\end{proof}

\subsection{Counting zeros}\label{sec:A.4}
We locate $h=\lfloor(K-2)/2\rfloor$ distinct zeros of $P$ in $(0,\pi)$
by finding $h+1$ successive angles at which its signs alternate. For
$K\ge64$ we prescribe the phase at the stationary point, including the
correction from the contour integral. For the remaining weights we
compute signs directly from the coefficients of $R$.

\begin{lemma}\label{th:A11}
For each row and every integer $K\ge64$, $P$ has at least $h$ distinct
zeros in $(0,\pi)$.
\end{lemma}

\begin{proof}
The rotation in Proposition~\ref{th:A8} determines the sign of $P$ whenever
the following continuous real phase is an integral multiple of $\pi$ and
the proposition applies:
\begin{equation*}\tag{A35}\label{eq:A35}
\Psi(p)\coloneqq K\phi(p)+\theta-\beta(p).
\end{equation*}
Indeed, by $d=K-2$ and $\phi=\Im H(y,X)-\theta/2$ we have
\[
K\Im H(y,X)-d\theta/2-\beta=\Psi(p).
\]
The differential in \eqref{eq:A5} is therefore the differential in
\eqref{eq:A23} multiplied by
\[
\frac{\exp(K\Re H(y,X))}{|D|^2}\exp(i\Psi(p)).
\]
At $\Psi(p)=-j\pi$ this multiplier is real of sign $(-1)^j$.

By \eqref{eq:A18} and \eqref{eq:A19} the endpoint values satisfy
$\Psi(0)>0$ and $\Psi(p_*)=-K\pi/2+\pi=-d\pi/2$. We can choose
strictly increasing parameters $p_j\in(0,p_*)$ such that
\[
\Psi(p_j)=-j\pi,\qquad
 \begin{cases}
  1\le j\le h-1&\text{if }d=2h,\\
  1\le j\le h&\text{if }d=2h+1.
 \end{cases}
\]
In fact, each prescribed value lies strictly between the preceding one
and $\Psi(p_*)$, starting with $\Psi(0)$. Applying the intermediate
value theorem on the remaining interval at each choice requires no
monotonicity of $\Psi$.

All these parameters lie in the range of the positivity estimate. At
$p=p_j$ we have
\[
\pi+0.6<-K\phi(p)=j\pi+\theta-\beta(p)
 \le\frac{(r-1)M_r}{2r}Kp^r.
\]
For all three possible $r$ we have
$3(r-1)M_r/(2r)\le3.7<\pi+0.6$. Thus $Kp_j^r>3$ even at the first
prescribed phase. Proposition~\ref{th:A8} and \eqref{eq:A5} imply
that $P(\theta_0+p_j^{r-1})$ has strict sign $(-1)^j$.

The angles increase strictly with $j$. Prepend $0$, where $P$ is
positive, and in even degree append $\pi$, where $P$ has sign $(-1)^h$
by Lemma~\ref{th:A3}. In either parity we obtain $h+1$ angles with
alternating signs. Each of the $h$ disjoint open intervals between
consecutive angles contains a zero.
\end{proof}

\begin{lemma}\label{th:A12}
For each row and every integer $2\le K\le63$, $P$ has at least $h$ distinct
zeros in $(0,\pi)$.
\end{lemma}

\begin{proof}
We evaluate the moments of \eqref{eq:A6} on $[1,\infty)$, where the
exponential series converges rapidly. With $\mathfrak q$ a formal
variable, write
\[
e^{KL(y)}=e^{-Kay}\sum_{j\ge0}c_j e^{-bjy},\qquad
 \sum_{j\ge0}c_j \mathfrak q^j=\exp\left(K\sum_{j\ge1}\mathfrak a_j \mathfrak q^j\right).
\]
We first bound the coefficients on the circle of radius
$\rho_0\coloneqq e^{-b/2}$. In the product for the generating function,
the factor indexed by $\nu\in S$ and $\ell\ge1$ is
$(1-\mathfrak q^{\nu\ell})^{2K/|S|}$, with the logarithm of its base chosen
to vanish at $\mathfrak q=0$. For $|\mathfrak q|=\rho_0$ we have
$|1-\mathfrak q^{\nu\ell}|\le\exp(\rho_0^{\nu\ell})$. Thus
\[
\left|\sum_{j\ge0}c_j \mathfrak q^j\right|
 \le\exp\left(\frac{2K}{|S|}\sum_{\nu\in S}\sum_{\ell\ge1}\rho_0^{\nu\ell}\right)
 \le\exp\left(\frac{2K\rho_0}{1-\rho_0}\right)<e^{3K},
\]
where the strict inequality uses $b>1.3$. By Cauchy's estimate we get
$|c_j|\le e^{3K+bj/2}$.

All required moment orders satisfy $0\le\ell\le K-2\le61$. For $y\ge1$
we have $y^\ell\le e^{61(y-1)}$. Dropping the factor $e^{-Kay}\le1$
therefore bounds the absolute integral of the term of index $j$ for
$bj>61$ by
\[
e^{3K+bj/2}\int_1^\infty e^{61(y-1)-bjy}\,\mathrm dy
 =\frac{e^{3K-bj/2}}{bj-61}.
\]
Retain the constant term and the terms of indices $1$ through
$J_{\rm last}$, where $bJ_{\rm last}>1040$. The absolute tail is at most
\begin{equation*}\tag{A36}\label{eq:A36}
\sum_{j>J_{\rm last}}\frac{e^{3K-bj/2}}{bj-61}
 \le\frac{e^{3K-b(J_{\rm last}+1)/2}}{(1-e^{-b/2})(b(J_{\rm last}+1)-61)}<10^{-130}.
\end{equation*}
For the first inequality we replace each denominator by the first and
sum the resulting geometric series. The last bound uses $K\le63$ and
$b>1.3$. The same summable majorant justifies termwise integration.

We compute $c_0,\ldots,c_{J_{\rm last}}$ by formal series exponentiation.
For $x>0$ we use the exponential moments and their recurrence, obtained
by integration by parts,
\begin{equation*}\tag{A37}\label{eq:A37}
\begin{gathered}
 I_\ell(x)\coloneqq\int_1^\infty y^\ell e^{-xy}\,\mathrm dy,\\
 I_0(x)=\frac{e^{-x}}x,\qquad
 I_\ell(x)=\frac{e^{-x}+\ell I_{\ell-1}(x)}x\quad(\ell\ge1).
 \end{gathered}
\end{equation*}
For $x=Ka+bj$ we evaluate these moments through order $d$. We enlarge
each enclosure of $\sum_{j=0}^{J_{\rm last}}c_j I_\ell(Ka+bj)$
by $10^{-130}$ in both directions. Only
then do we combine the moments and multiply by the binomial coefficients
in \eqref{eq:A6}.

By reciprocity the imaginary parts of the terms of $P$ cancel in pairs,
leaving
\begin{equation*}\tag{A38}\label{eq:A38}
P(\theta)=\sum_{j=0}^{d}([X^j]R)\cos((2j-d)\theta/2).
\end{equation*}
In Section~\ref{sec:A.5.2} we evaluate \eqref{eq:A38} at
$\theta=t\pi/256$ for integers $0\le t\le256$. We discard every
enclosure containing zero and retain the strict signs in increasing
angular order. In each of the $12\cdot62=744$ cases this sequence has
exactly $h$ sign changes. In odd degree $P(\pi)=0$, so the endpoint
$\pi$ cannot contribute a strict sign. Each change places a zero strictly
between the corresponding angles, and these open intervals are disjoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:A2}]
Lemmas~\ref{th:A11} and~\ref{th:A12} give the $h$ interior zeros required
by Lemma~\ref{th:A3} for every integer $K\ge2$. They account for $2h$
distinct zeros of $R$ in conjugate pairs on the unit circle. In odd
degree there is also the zero at $-1$. In either parity the distinct
zeros exhaust the degree $K-2$, so all are simple.
\end{proof}

By \eqref{eq:A4}, all zeros of the full period polynomial are simple and
have modulus $N^{-1/2}$. This proves the circle assertion of
Theorem~\ref{th:I}, in particular for $f=\Delta$ at $(N,k)=(1,12)$.
The first profile also gives the circle theorem for the two historical
half-integral weight examples at their respective dilations.

\begin{corollary}\label{th:A13}
Let $m$ be a positive even integer. For $f(\tau)=\eta(24\tau)$ put
$K=m/2$, and for $f(\tau)=\eta(8\tau)^3$ put $K=3m/2$. If $K\ge2$,
the full period polynomial of $f^m$ has degree $K-2$. Its zeros are
simple and lie on the circle of radius $1/24$ in the first case and
$1/8$ in the second. These radii refer to the indicated dilations,
without any assertion of newness or minimal level.
\end{corollary}

\begin{proof}
Take $N=24^2$ for $\eta(24\tau)$ and $N=8^2$ for $\eta(8\tau)^3$.
Since $2K=m$ in the first case and $2K=3m$ in the second, both give
\[
f(iy/\sqrt N)^m=\eta(iy)^{2K}=e^{KL(y)}
\]
for the row $n=1$. Applying \eqref{eq:A4} and Theorem~\ref{th:A2} at
these two scales gives the degree and simplicity assertions, with radii
$1/24$ and $1/8$, respectively.
\end{proof}

\subsection{Interval calculations}\label{sec:A.5}
We use interval arithmetic both to prove estimates uniform in $K$ and
to count sign changes for individual weights. In the first calculation
we cover the full parameter interval by closed cells and verify the
estimates at every point of each cell. In the second we enclose the
moments for each $2\le K\le63$ and determine strict signs on a fixed
grid. Section~\ref{sec:A.6} relates the two tests to the interval bounds
in Section~\ref{sec:G}.

We represent each real interval by a midpoint and a nonnegative radius,
and each complex rectangle by its two coordinate intervals
\cite[\S~1]{Johansson}. Given a bound for the modulus of a complex error,
we enlarge each coordinate interval at both ends by that bound. We use downward rounding for
lower bounds and upward rounding for upper bounds. All arithmetic
operations, elementary functions, polynomial evaluations and formal
series exponentiations give exterior enclosures. For a union of
rectangles we take the interval hull in each coordinate.

We certify strict inequalities only by strict separation of the
enclosures. In particular, we use midpoints to select trial points but
perform the inclusion tests on the full rectangles. Likewise, after
choosing a trial truncation order from a numerical approximation, we
check the truncation inequality by interval arithmetic.

\subsubsection{The continuous parameter calculation}\label{sec:A.5.1}
We use $150$ bits of precision for the continuous parameter calculation.
For each row of Table~\ref{tab:88} we check $1<b<7$ and choose $J_{\rm last}$ with
$bJ_{\rm last}>440$. At each argument $w$ where we evaluate $L$ and its first three
derivatives we check $\Re w>0.25$ and allow an error of $10^{-34}$ in
each coordinate by Lemma~\ref{th:A4}.

For $n>3$ the signs in \eqref{eq:A11} are strict at the two initial
endpoints and at each of the $76$ bisection points. We use the whole
final angular interval to enclose $Y$ and hence $X_0$. For $n\le3$ we
use the explicit points of Lemma~\ref{th:A5}. In every row we verify
\eqref{eq:A9} and $|\Im H(Y,X_0)-\theta_0/2|<1$. The exact identity for
the phase follows from inversion as proved in that lemma.

We compute the coefficients of $\mathfrak{H}$ before removing the factor $t^{r-2}$
in \eqref{eq:A14}. By \eqref{eq:A7} and \eqref{eq:A8},
\[
[t^\ell]\mathfrak{H}(Y+t,X_0)=
 \frac{(-1)^\ell(\ell+1)}{(Y+X_0)^{\ell+2}}
 -\sum_{j\ge1}\mathfrak a_j(-bj)^2 e^{-bjY}\frac{(-bj)^\ell}{\ell!}.
\]
For $1\le j\le J_{\rm last}$ the summand at $\ell=0$ is
$\mathfrak a_j(-bj)^2e^{-bjY}$. Multiplication by $-bj/(\ell+1)$ gives
the next order. For $r-2\le\ell\le40$ we enlarge the truncated
coefficient by $10^{-9}/0.39^\ell$ in each coordinate and assign it to
degree $\ell-r+2$ of $P_0$. Since $H_{yy}=-\mathfrak{H}$, multiplying the coefficient
of degree $j$ in $P_0$ by $-1/(j+r-1)$ gives the coefficient of the same
degree in $J_0$. Every evaluation of either series includes the remainder
\eqref{eq:A16}.

For continuation we use the cells $[j/m_0,(j+1)/m_0]$ starting at $j=0$.
We stop only when the next left endpoint strictly exceeds the upper
bound for $p_*$, so we test the last cell in full. On each cell we check
both inclusions and the contraction bound in \eqref{eq:A21}, then the
bounds in \eqref{eq:A18}. At a common endpoint we check that $C$ for the
new cell lies in the interior of $C'$ for the preceding cell. On every
cell meeting the enclosure of $p_*$ we also verify
$(\bar y-Y)/p\in\operatorname{int}C'$.

For the contour estimates we verify $\Re w_\circ>0.25$ and the convexity
bound of Lemma~\ref{th:A10} on the part of $[0,4]$ with $u\ge4p/\mathfrak{b}$.
On both finite pieces we enclose the curvature by \eqref{eq:A31}. In
\eqref{eq:A32} we enclose $M_{j+1}^*$ before updating $U_j^*$ to
$U_{j+1}^*$, since the former uses $U_j^*$. We verify \eqref{eq:A28}
on every subinterval, \eqref{eq:A29} by summing lower bounds on the
sixteen intervals of length $1/4$, and \eqref{eq:A30} at the right
cutoff. All the tests hold on every cell of Table~\ref{tab:mesh}.

\begin{table}[!htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Mesh denominators and counts for the $11\,008$ continuation cells}
\label{tab:mesh}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
$n$&1&2&3&4&5&6&7&8&11&14&15&23\\\midrule
$m_0$&600&600&1800&600&600&600&600&600&600&600&600&600\\
Cells&971&799&2087&866&821&868&788&812&745&776&796&679\\\bottomrule
\end{tabular}
\end{table}

\subsubsection{The finite weight calculation}\label{sec:A.5.2}
We use $850$ bits of precision for each row of Table~\ref{tab:88} and
each integer $2\le K\le63$. We verify $b>1.3$ and $bJ_{\rm last}>1040$, then
exponentiate the formal series in the proof of Lemma~\ref{th:A12}
through degree $J_{\rm last}$ to obtain $c_0,\ldots,c_{J_{\rm last}}$.

We incorporate $c_j$ directly into the recurrence for the moments. For
$0\le j\le J_{\rm last}$ set $\lambda_{\rm F,j}\coloneqq Ka+bj$ and
$I_{j,\ell}^*\coloneqq c_j I_\ell(\lambda_{\rm F,j})$. By \eqref{eq:A37},
\[
I_{j,0}^*=\frac{c_j e^{-\lambda_{\rm F,j}}}{\lambda_{\rm F,j}},\qquad
 I_{j,\ell}^*=\frac{c_j e^{-\lambda_{\rm F,j}}+\ell I_{j,\ell-1}^*}{\lambda_{\rm F,j}}
 \quad(1\le\ell\le d).
\]
For each $\ell$ we initialize the sum to $[-10^{-130},10^{-130}]$ to
include the tail in \eqref{eq:A36}, then add the enclosures of
$I_{j,\ell}^*$ in increasing order of $j$. We combine the moments of
orders $\ell$ and $d-\ell$ as in \eqref{eq:A6}.

At $\theta=t\pi/256$ the multiplier of $[X^\ell]R$ in \eqref{eq:A38}
is $\cos(|d-2\ell|t\pi/512)$. For $t$ increasing from $0$ to $256$
we retain the sign of the sum only if its enclosure excludes zero.
In each of the $12\cdot62=744$ cases the resulting sequence has exactly
$h=\lfloor d/2\rfloor$ sign changes.

\subsection{Coverage of the two tests}\label{sec:A.6}
The two calculations use the parameters of Section~\ref{cert:1229}.
For the continuous calculation in Section~\ref{cert:1276}, the mesh
covers the entire parameter interval, including the degenerate endpoint.
The individual weight calculation in Section~\ref{cert:1465} uses the
moments alone and requires no choice of stationary point.

\section{Exact angular ranks and semicircle counts}\label{sec:B}

We determine the angular rank of each zero from the moments of the positive
density on the imaginary axis. In the coordinate $X=i\sqrt N z$, the upper
unit semicircle corresponds to the right half of the circle in the
$z$-plane. As $X=e^{i\theta}$ moves from $1$ to $-1$, the corresponding
point $z$ moves from the downward vertical to the upward vertical, crossing
the real axis at $\theta=\pi/2$. Thus a count at this single angle suffices
to distinguish the lower, real and upper pairs.

\subsection{An integral for the semicircle counts}\label{sec:B.1}

We first give an integral formula for the three counts that requires no
list of polynomial coefficients. Fix a profile $(n,S)$ in
Table~\ref{tab:88} and a normalized integer weight $K\ge2$. Throughout
this section we write
\[
 d\coloneqq K-2,\qquad h\coloneqq\lfloor d/2\rfloor,\qquad
 \varepsilon\coloneqq d-2h.
\]
Recall the logarithm and density
\[
 L(y)\coloneqq\frac{2}{|S|}\sum_{b\in S}\log\eta(iby/\sqrt n),
 \qquad F(y)\coloneqq e^{KL(y)},
\]
where the logarithms are holomorphic on $\Re y>0$ and real on the positive
axis. We use the moments
\[
 \mathcal M_j\coloneqq\int_1^\infty F(y)y^j\,\mathrm dy,\qquad
 C_j\coloneqq\binom dj\int_1^\infty F(y)(y^j+y^{d-j})\,\mathrm dy
 \qquad(0\le j\le d).
\]

Set $W\coloneqq0$ for $d=0$. For $d\ge1$ put
\begin{equation*}\tag{B1}\label{eq:B1}
 W\coloneqq\frac d2-\frac{2d}{\pi}\int_0^1
 \Re\left(\frac{\displaystyle\int_0^\infty F(y)(y+it)^{d-1}\,\mathrm dy}
 {\displaystyle\int_0^\infty F(y)(y+it)^d\,\mathrm dy}\right)\mathrm dt.
\end{equation*}
We evaluate the quotient only for $0\le t<1$. Its real part extends
continuously to $t=1$, so the integral converges absolutely. We shall see
that $W$ is a nonnegative integer. With $e\coloneqq W-2\lfloor W/2\rfloor$,
the numbers of zeros in the open upper half-plane, in the open lower
half-plane and on the real axis, in that order, are
\begin{equation*}\tag{B2}\label{eq:B2}
 (d-W-e,\quad W-e,\quad 2e).
\end{equation*}
All zeros are simple. The two real points $\pm1/\sqrt N$ are zeros
precisely when $W$ is odd. The only possible zero on the imaginary axis is
$i/\sqrt N$, which occurs precisely when $K$ is odd. The other zeros occur
in pairs related by reflection across the imaginary axis. In particular,
the counts for $K=2$ and $K=3$ are $(0,0,0)$ and $(1,0,0)$, respectively.

Write $\ell$ for the number of pairs strictly below the real axis. Then
$W=2\ell+e$, so the triple in \eqref{eq:B2} is also
$(d-2\ell-2e,2\ell,2e)$. For the two profiles $n=1,4$ define the
divisibility moduli $D_1\coloneqq12$ and $D_4\coloneqq20$. At every weight we have
\[
 \ell=\left\lfloor\frac{K-1}{D_n}\right\rfloor,\qquad e=\ind_{D_n\mid K}.
\]
In particular, for $(N,k)=(4,5)$ the real pair occurs exactly when
$4\mid m$. For $n=11,23$ we have $\ell=e=0$ at every weight, so all the
zeros lie strictly above the real axis. In the other eight profiles and
for $2\le K\le63$, we have $e=0$, and $\ell$ is the number of entries at
most $K$ in the corresponding row of Table~\ref{tab:1529}.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Weights at which $\ell$ increases by one in the eight remaining profiles through weight $63$}\label{tab:1529}
\begin{tabular}{@{}ll@{}}\toprule
$n$ & Weights \\\midrule
2 & 14, 28, 42, 55 \\
3 & 18, 36, 53 \\
5 & 34 \\
6 & 21, 42, 63 \\
8 & 41 \\
7, 14, 15 & None \\
\bottomrule\end{tabular}
\end{table}

\subsection{Two exact counts without root finding}\label{sec:B.2}

We use the change of argument along the radius from $0$ to $i$ to prove
the integral formula. For counts at arbitrary angles we instead construct
a strictly increasing argument on the semicircle.

\begin{lemma}\label{th:B1}
For every profile and every integer $K\ge2$, the quantity $W$ in
\eqref{eq:B1}, with the degree-zero convention of Section~\ref{sec:B.1},
is well defined and equals $2\ell+e$, where $e$ is the number of real
pairs. The endpoint convention, the counts \eqref{eq:B2} and the
assertions about the two axes in Section~\ref{sec:B.1} hold.
\end{lemma}

\begin{proof}
By Section~\ref{sec:A}, we have
$L(1/y)=L(y)+\log y$ and $L(\bar y)=\overline{L(y)}$. In particular,
$F$ decays exponentially at infinity and, up to a power of $y$, exponentially
in $1/y$ at zero. In the coefficient of $X^j$ below, inversion on $(0,1)$
changes $F(y)y^{d-j}\,\mathrm dy$ to $-F(u)u^j\,\mathrm du$ for $u=1/y$,
since $K=d+2$. Hence
\[
 R(X)=\int_0^\infty F(y)(y+X)^d\,\mathrm dy=\sum_{j=0}^d C_jX^j,
 \qquad C_j=C_{d-j}>0.
\]
For a power of weight $K=km$ the original polynomial is
$r_{f^m}(z)=(i/\sqrt N)^{d+1}R(i\sqrt N z)$. By Theorem~\ref{th:A2},
all $d$ zeros of $R$ are simple and lie on the unit circle.

The real points of this circle correspond to the imaginary axis in $z$.
Positivity of the coefficients gives $R(1)>0$. For even $d$ the integrand
at $X=-1$ is positive except possibly at $y=1$, so $R(-1)>0$. For odd
$d$, reciprocity gives $R(-1)=0$, and
\[
 R'(-1)=d\int_0^\infty F(y)(y-1)^{d-1}\,\mathrm dy>0.
\]
Thus $i/\sqrt N$ is the only possible imaginary-axis zero. Grouping the
nonreal roots of $R$ into conjugate pairs, we obtain
\[
 R(X)=C_0(1+X)^\varepsilon\prod_{j=1}^h(1-T_jX+X^2),\qquad
 T_j=2\cos\theta_j,\quad 0<\theta_1<\cdots<\theta_h<\pi.
\]
The traces $T_j$ are distinct and belong to $(-2,2)$. In the original
variable the two roots of the $j$th quadratic are
\begin{equation*}\tag{B3}\label{eq:B3}
 z=\frac{\pm\sqrt{4-T_j^2}-iT_j}{2\sqrt N}.
\end{equation*}
Thus the pair lies below the real axis for $T_j>0$, on it for $T_j=0$,
and above it for $T_j<0$. This also proves the reflection assertion and
settles degrees zero and one.

Suppose $d\ge1$. Since $R(it)\ne0$ for $0\le t<1$, we may choose its
continuous argument to start at zero. Its derivative is
$\Re(R'(it)/R(it))$, which is $d$ times the real part in \eqref{eq:B1}.
Each quadratic has value $1-t^2-iT_jt$ with positive real part, so its
argument tends to $-(\pi/2)\operatorname{sgn}T_j$. The derivative of
this argument is
\[
 -\frac{T_j(1+t^2)}{(1-t^2)^2+T_j^2t^2}.
\]
For $T_j\ne0$ this expression is continuous up to $t=1$. For $T_j=0$
both the argument and its derivative vanish identically on $[0,1)$,
even though the quadratic vanishes at the endpoint. The linear factor
contributes $\varepsilon\arctan t$, with limit $\varepsilon\pi/4$. This proves
the claimed continuous extension and absolute convergence. Substitution
of the limiting argument into \eqref{eq:B1} gives
\[
 W=h+\sum_{j=1}^h\operatorname{sgn}T_j
   =2\#\{j:T_j>0\}+\#\{j:T_j=0\}.
\]
At most one trace is zero, so the last count is the parity of $W$.
This proves \eqref{eq:B2} without requiring the traces as inputs.
\end{proof}

To count at a general angle, we express $R$ as a sum of a polynomial
without zeros in the closed disk and its reversal. We compute the
argument of the first summand as a sum of principal arguments, each
strictly between $-\pi/2$ and $\pi/2$.

\begin{lemma}\label{th:B2}
Let $d\ge1$. In the formal variable $x$, define the real polynomials
$E_j$ by the descending recursion
\[
 \begin{aligned}
 E_{d-1}(x)&\coloneqq\sum_{j=0}^{d-1}\frac{(d-j)C_j}{dC_0}x^j,\\
 \kappa_j&\coloneqq[x^j]E_j(x),\qquad
 E_{j-1}(x)\coloneqq\frac{E_j(x)-\kappa_jx^jE_j(1/x)}{1-\kappa_j^2}
 \quad(j=d-1,\ldots,1).
 \end{aligned}
\]
For $0\le\theta\le\pi$ put
\begin{equation*}\tag{B4}\label{eq:B4}
 A(\theta)\coloneqq\frac12+\frac{d\theta}{2\pi}-\frac1\pi\sum_{j=1}^{d-1}
 \arctan\frac{\Im\bigl(E_j(e^{i\theta})\overline{E_{j-1}(e^{i\theta})}\bigr)}
 {\Re\bigl(E_j(e^{i\theta})\overline{E_{j-1}(e^{i\theta})}\bigr)}.
\end{equation*}
All arctangents are principal and have strictly positive denominators.
The function $A$ increases strictly from $1/2$ to $(d+1)/2$.

In order of increasing angle from the downward vertical, the $j$th zero
in the open right half-plane is $N^{-1/2}e^{i(\theta_j-\pi/2)}$, where
$A(\theta_j)=j$ for $1\le j\le h$. For every $0<\theta<\pi$ we have
\[
 \#\{j:\theta_j<\theta\}=\lceil A(\theta)\rceil-1,\qquad
 \#\{j:\theta_j\le\theta\}=\lfloor A(\theta)\rfloor.
\]
In particular, for $a_{\rm cut}\coloneqq A(\pi/2)$ the three counts are
\begin{equation*}\tag{B5}\label{eq:B5}
 (\#\mathrm{upper},\#\mathrm{lower},\#\mathrm{real})=
 \bigl(d-2\lfloor a_{\rm cut}\rfloor,\ 2\lceil a_{\rm cut}\rceil-2,\
 2(1+\lfloor a_{\rm cut}\rfloor-\lceil a_{\rm cut}\rceil)\bigr).
\end{equation*}
Thus the counts on either side of a prescribed angle, including the case
of equality, are functions of the moments involving only real arithmetic,
elementary functions and integer parts.
\end{lemma}

\begin{proof}
First we show that $E\coloneqq E_{d-1}=(dR-xR')/(dC_0)$ has no zero
in the closed unit disk. Away from the roots $\zeta$ of $R$ we have
\[
 \frac{dR(x)-xR'(x)}{R(x)}=\sum_{R(\zeta)=0}\frac{1}{1-x/\zeta}.
\]
Each summand has real part greater than $1/2$ inside the disk and equal
to $1/2$ on the circle wherever defined. At $x=\zeta$ the numerator is
$-\zeta R'(\zeta)\ne0$ by simplicity.

We next show that each step of the recursion preserves nonvanishing on
the closed disk and the constant coefficient $1$. Suppose $E_j$ has these
properties and degree at most $j$. If its degree is $j$, the product of
the moduli of its roots is $1/|\kappa_j|>1$; otherwise $\kappa_j=0$. In either case
$|\kappa_j|<1$. Write $E_j(x)$ as a product of $j$ factors
$1-\bar{\mathfrak u}x$ with $|\mathfrak u|<1$, taking $\mathfrak u=0$ for
each missing degree. Since $E_j$ is real, the multiset of parameters
is invariant under conjugation. The reversal $x^jE_j(1/x)$ is therefore
the product of the corresponding factors $x-\mathfrak u$. The identity
\[
 |1-\bar{\mathfrak u} x|^2-|x-\mathfrak u|^2=(1-|x|^2)(1-|\mathfrak u|^2)
\]
gives $|x^jE_j(1/x)|\le|E_j(x)|$ on the closed disk, with equality on
the circle. Thus the numerator defining $E_{j-1}$ never vanishes there.
Its constant coefficient is $1-\kappa_j^2$ and its coefficient of $x^j$ is
zero, proving the induction. In particular $E_0=1$.

Reversing the recursion and eliminating $x^jE_j(1/x)$ gives
\[
 E_j(x)=E_{j-1}(x)+\kappa_jx^jE_{j-1}(1/x).
\]
On $|x|=1$ the ratio $E_j(x)/E_{j-1}(x)$ therefore lies at distance
$|\kappa_j|<1$ from $1$. Its principal argument is the $j$th arctangent in
\eqref{eq:B4}, since multiplication by $|E_{j-1}(x)|^2$ preserves the
argument. Each ratio is positive real at $x=1$ and $x=-1$. Multiplying
the ratios, we see that the sum of these arctangents is a continuous
argument of $E$ equal to zero at both endpoints.

Differentiating the reciprocity identity for $R$ gives
\[
 x^dE(1/x)=\frac{xR'(x)}{dC_0},\qquad
 \frac{R(x)}{C_0}=E(x)+x^dE(1/x).
\]
For $x=e^{i\theta}$ the quotient $x^dE(1/x)/E(x)$ has modulus one and
continuous argument $2\pi(A(\theta)-1/2)$. Factoring $E$ as before, now
with $d$ parameters including zeros, we obtain
\[
 \frac{x^dE(1/x)}{E(x)}=\prod_{\mathfrak u}\frac{x-\mathfrak u}{1-\bar{\mathfrak u} x}.
\]
By differentiation, the argument of each factor has derivative
$(1-|\mathfrak u|^2)/|e^{i\theta}-\mathfrak u|^2>0$ with respect to $\theta$.
Consequently $A$ is strictly increasing, with the stated endpoint values
by \eqref{eq:B4}. The sum representing $R/C_0$ vanishes precisely when
the quotient is $-1$, or equivalently when $A(\theta)$ is an integer.
The interior integer levels are $1,\ldots,h$. For odd $d$ the additional
integer at $\pi$ corresponds to the singleton $i/\sqrt N$.

Counting positive integers strictly below $A(\theta)$ and those at most
$A(\theta)$ gives the two rank formulas. At $\theta=\pi/2$ these counts
are $\ell$ and $\ell+e$, respectively, by \eqref{eq:B3}. Substituting
them into $(d-2\ell-2e,2\ell,2e)$ proves \eqref{eq:B5}.
\end{proof}

For numerical localization we need convergent expressions for the
moments with explicit bounds on the remainders.

\begin{lemma}\label{th:B3}
For a profile in Table~\ref{tab:88}, let $a,b$ and $\mathfrak a_j$ be as
in \eqref{eq:A7}. Thus
\[
 b=\frac{2\pi}{\sqrt n},\qquad
 a=\frac{b}{12|S|}\sum_{\nu\in S}\nu,\qquad
 \sigma_1(j)=\sum_{j_1\mid j}j_1.
\]
Set $c_0\coloneqq1$ and, for $j\ge1$, use
\[
 \mathfrak a_j=-\frac{2}{|S|j}\sum_{\substack{\nu\in S\\ \nu\mid j}}\nu\,\sigma_1(j/\nu),
 \qquad c_j\coloneqq\frac Kj\sum_{v=1}^j v\mathfrak a_v c_{j-v}.
\]
Put $\lambda_{\rm F,v}\coloneqq Ka+bv$. For the exponential moments of \eqref{eq:A37},
given by $I_0(x)=e^{-x}/x$ and $I_j(x)=(e^{-x}+jI_{j-1}(x))/x$ for
$j\ge1$, we have
\begin{equation*}\tag{B6}\label{eq:B6}
 \mathcal M_j=\sum_{v\ge0}c_v I_j(\lambda_{\rm F,v}),\qquad C_j=\binom dj(\mathcal M_j+\mathcal M_{d-j}).
\end{equation*}
For every integer $J_{\rm last}\ge0$ with $b(J_{\rm last}+1)>d$ and every $0\le j\le d$,
\[
 \sum_{v>J_{\rm last}}|c_v| I_j(\lambda_{\rm F,v})\le
 \frac{e^{3K-b(J_{\rm last}+1)/2}}{(1-e^{-b/2})(b(J_{\rm last}+1)-d)}.
\]
\end{lemma}

\begin{proof}
Expanding the logarithms as in \eqref{eq:A7} gives
\[
 L(y)=-ay+\sum_{j\ge1}\mathfrak a_j e^{-bjy}.
\]
For each $\nu\in S$, the coefficient of $\mathfrak q^j$ in the logarithm
of $\prod_{\ell\ge1}(1-\mathfrak q^{\nu\ell})$, with $\mathfrak q=e^{-by}$,
is zero unless $\nu\mid j$, in which case it is $-\nu\sigma_1(j/\nu)/j$.
Formal differentiation of
\[
 \sum_{v\ge0}c_v\mathfrak q^v=\exp\left(K\sum_{j\ge1}\mathfrak a_j\mathfrak q^j\right)
\]
gives the recurrence for $c_j$. On $|\mathfrak q|=\rho_0=e^{-b/2}$ we have
$|1-\mathfrak q^{\nu\ell}|\le e^{\rho_0^{\nu\ell}}$. Multiplying these estimates
over the eta factors bounds the modulus of the generating function by
$\exp(2K\rho_0/(1-\rho_0))<e^{3K}$, since $b>1.3$. Cauchy's coefficient bound
therefore gives $|c_v|\le e^{3K+bv/2}$.

Integration by parts gives $I_j(x)=\int_1^\infty y^je^{-xy}\,\mathrm dy$
for $x>0$. For $v>J_{\rm last}$ we use $y^j\le e^{d(y-1)}$ on $y\ge1$ to obtain
\[
 |c_v|I_j(\lambda_{\rm F,v})\le e^{3K+bv/2}\frac{e^{-\lambda_{\rm F,v}}}{\lambda_{\rm F,v}-d}
 \le\frac{e^{3K-bv/2}}{b(J_{\rm last}+1)-d}.
\]
Summation of this geometric bound proves the tail estimate and justifies
termwise integration of the expansion of $F$ in \eqref{eq:B6}.
\end{proof}

\subsection{Determining the counts from the sign at the real axis}\label{sec:B.3}

We now evaluate the counts at the cut $\theta=\pi/2$. The alternating
signs from the circle theorem determine the number of lower pairs up to
one. To resolve the remaining choice we use the sign of the real function
\[
 P(\theta)\coloneqq e^{-id\theta/2}R(e^{i\theta})
\]
at the cut. Reality follows from reciprocity. By Lemma~\ref{th:A3}, for
any piecewise smooth path $\gamma$ in the right half-plane that starts on
the open right unit semicircle and ends in a horizontal ray to infinity,
\begin{equation*}\tag{B7}\label{eq:B7}
 P(\theta)=2\Re\int_\gamma e^{-id\theta/2}e^{KL(y)}(y+e^{i\theta})^d\,\mathrm dy.
\end{equation*}
For two profiles we can move the initial point to $-i$, where the
horizontal ray has constant phase.

\begin{lemma}\label{th:B4}
Let $n=1$ or $4$, with $D_1=12$ and $D_4=20$. For every $K\ge2$ we have
\begin{equation*}\tag{B8}\label{eq:B8}
 P(\pi/2)=2\sin(\pi K/D_n)\int_0^\infty e^{K\Re L(t-i)}t^d\,\mathrm dt,
\end{equation*}
where the integral is finite and strictly positive.
\end{lemma}

\begin{proof}
In either profile each ratio $\nu/\sqrt n$ with $\nu\in S$ belongs to
$\{1/2,1,2\}$. On the ray $y=t-i$ with $t>0$, the quantities
$e^{-b\nu\ell y}$ in the logarithmic product are therefore real and of
modulus less than one. The correction to $-ay$ is real on this ray, so
$\Im L(t-i)=a$ as an equality of real numbers, not just modulo $2\pi$.

To justify the limit at the cusp, write $y=w-i$ and put
$\xi_\nu\coloneqq\nu/\sqrt n$. For integral $\xi_\nu$ the factor
$\eta(i\xi_\nu y)$ equals $\eta(i\xi_\nu w)$ up to a constant of modulus
one. For $\xi_\nu=1/2$ it equals, up to such a constant,
\[
 \frac{\eta(iw)^3}{\eta(iw/2)\eta(2iw)}.
\]
Indeed, on putting $q=e^{-\pi w}$ and separating even and odd factors,
we obtain
\[
 \prod_{j\ge1}\bigl(1-(-q)^j\bigr)
 =\prod_{j\ge1}\frac{(1-q^{2j})^3}{(1-q^j)(1-q^{4j})}.
\]
The leading exponentials on the two sides of the eta identity also agree
in modulus. By eta inversion in Section~\ref{sec:A.1},
$\eta(i\xi_\nu w)=(\xi_\nu w)^{-1/2}\eta(i/(\xi_\nu w))$. The convergent product
at infinity thus gives, uniformly as $w\to0$ with $|\Im w|\le\Re w$,
\[
 |\eta(i\xi_\nu w)|\sim |\xi_\nu w|^{-1/2}
 \exp\left(-\frac{\pi}{12\xi_\nu}\Re\frac1w\right).
\]
The quotient for $\xi_\nu=1/2$ still decays exponentially up to a power of
$|w|$, since $3-2-1/2>0$.

In \eqref{eq:B7} start at $\delta-i\sqrt{1-\delta^2}$, go vertically to
$\delta-i$ and then horizontally to infinity. On the vertical segment
$\Re w=\delta$ and $0\le\Im w\le1-\sqrt{1-\delta^2}\le\delta$ for
$0<\delta<1$. The preceding bound makes the integral on this segment
tend to zero as $\delta\downarrow0$ and proves convergence at the lower
end of the ray. At infinity convergence follows from $a>0$.
The remaining integrand has positive modulus for every $t>0$. Its phase
is $Ka-d\pi/4=\pi/2-\pi K/D_n$, since $a=\pi/6,\pi/5$ in
the two profiles. Taking the real part gives \eqref{eq:B8}.
\end{proof}

For the general count we use the continuous branch of stationary points
from Section~\ref{sec:A.2}. We recall the normalization to specify the
constants in the count independently of $K$. Take $r=4$ for $n=2$,
$r=6$ for $n=3$ and $r=3$ otherwise. With the initial data $Y,\theta_0$
of that section, write
\[
 \theta=\theta_0+p^{r-1},\qquad 0\le p\le p_*\coloneqq
 (\pi-\theta_0)^{1/(r-1)},\qquad X=e^{i\theta}.
\]
The successive contraction rectangles of Section~\ref{sec:A.2} specify
a unique branch $y=Y+pc(p)$ satisfying
\[
 L'(y)+\frac1{y+X}=0,\qquad D=y+X,\qquad
 G=\frac{D^{-2}-L''(y)}{p^{r-2}},
\]
with the removable value of $G$ at $p=0$. By Lemma~\ref{th:A7},
$\Re y>0.48$, $\Re D>0.5$ and $\Re G>0$ on every profile. We use
principal arguments in
\[
 \phi=\Im(L(y)+\log D)-\theta/2,\qquad
 \beta=\tfrac12\arg G+2\arg D,\qquad
 \Psi=K\phi+\theta-\beta.
\]

For the ten profiles other than $11,23$ we have $\theta_0<\pi/2$.
Define
\[
 p_c\coloneqq(\pi/2-\theta_0)^{1/(r-1)},\qquad
 a_n\coloneqq-\frac{\phi(p_c)}{\pi},\qquad
 b_n\coloneqq\frac12-\frac{\beta(p_c)}{\pi}.
\]
Then $0<a_n<1/10$ and $0<b_n<1$. In the other two profiles
$\theta_0>\pi/2$. We verify these strict comparisons in Certificate~I
as described in Section~\ref{sec:B.5}.

\begin{lemma}\label{th:B5}
Let $K\ge64$. Define
\[
 \sigma_{\rm cut}\coloneqq\operatorname{sgn}\left(\sum_{v=0}^d C_v
          \cos\frac{(2v-d)\pi}{4}\right),\qquad \operatorname{sgn}0=0,
\]
and define the lower bound for the number of lower pairs by
\[
 J_{\rm rank}\coloneqq
 \begin{cases}
  0 & n=11,23,\\
  \max(0,\lfloor K a_n-b_n\rfloor) & \text{otherwise}.
 \end{cases}
\]
Then
\begin{equation*}\tag{B9}\label{eq:B9}
 \ell=J_{\rm rank}+\frac{\sigma_{\rm cut}^2-(-1)^{J_{\rm rank}} \sigma_{\rm cut}}{2},\qquad e=1-\sigma_{\rm cut}^2.
\end{equation*}
In particular, for $n\ne11,23$ we have the uniform bounds
\[
 \max(0,\lfloor K a_n-b_n\rfloor)\le\ell\le
 \max(0,\lfloor K a_n-b_n\rfloor)+1.
\]
\end{lemma}

\begin{proof}
We first recall why we know the sign of $P$ at every interior point
where $\Psi=-j\pi$ for a positive integer $j$. By Lemma~\ref{th:A7},
$\Psi(0)>0$, $\Psi(p_*)=-d\pi/2$ and
\[
 \theta-\beta>0.6,\qquad -\phi\le\frac{(r-1)M_r}{2r}p^r,
 \qquad M_3=3.7,\quad M_4=M_6=2.6.
\]
At such a point,
\[
 \pi+0.6<j\pi+\theta-\beta=-K\phi\le\frac{(r-1)M_r}{2r}Kp^r.
\]
Since $3(r-1)M_r/(2r)\le3.7<\pi+0.6$, we have $Kp^r>3$.
We may therefore apply Proposition~\ref{th:A8}. As in
Section~\ref{sec:A.4}, multiplication of the integral with positive
real part by $e^{i\Psi}=(-1)^j$ and a positive real factor gives
$\operatorname{sgn}P(\theta)=(-1)^j$. We use this estimate only at the
specified levels, not at an arbitrary cut.

Start with $P(0)>0$. By continuity and the endpoint values of $\Psi$,
we can choose points in increasing order at the successive levels
$-j\pi$ for $1\le j\le h-1$ in even degree and $1\le j\le h$ in odd
degree. In even degree we append the angle $\pi$, where
$P(\pi)=(-1)^hR(-1)$ has sign $(-1)^h$. In either case the signs
alternate at $h+1$ points. Each of the $h$ intervening open intervals
contains a zero, and each contains exactly one because there are only
$h$ zeros in $(0,\pi)$ by Lemma~\ref{th:B1}.

We choose these points so that precisely $J_{\rm rank}$ of the intervals end at or
before the cut. If $\theta_0>\pi/2$, all the negative levels occur after
the cut and $J_{\rm rank}=0$. Otherwise,
\[
 -\Psi(p_c)/\pi=K a_n-b_n<K/10<h-1,
\]
where the last inequality uses $K\ge64$. On $[0,p_c]$ choose in order
the levels $-j\pi$ for $1\le j\le J_{\rm rank}$, taking the last at $p_c$ if
$K a_n-b_n$ is a positive integer. All remaining levels can be chosen
strictly after $p_c$, since $K a_n-b_n<J_{\rm rank}+1$. This includes the case
$J_{\rm rank}=0$, when we choose every level after the cut. Only the intermediate
value theorem on the two subintervals is needed, not monotonicity of
$\Psi$.

On the next interval $P$ has sign $(-1)^{J_{\rm rank}}$ at the left endpoint and
changes sign exactly once, at its unique simple zero. Expanding $P(\pi/2)$
in the coefficients $C_v$ gives the cosine sum in the definition of
$\sigma_{\rm cut}$, so $\sigma_{\rm cut}=\operatorname{sgn}P(\pi/2)$.
The zero lies strictly before the cut precisely when
$\sigma_{\rm cut}=-(-1)^{J_{\rm rank}}$, and at the cut precisely when
$\sigma_{\rm cut}=0$. If the cut coincides with the left endpoint, then
$\sigma_{\rm cut}=(-1)^{J_{\rm rank}}$ and neither event occurs. The indicators of
the two events are respectively
$(\sigma_{\rm cut}^2-(-1)^{J_{\rm rank}}\sigma_{\rm cut})/2$ and $1-\sigma_{\rm cut}^2$.
This proves \eqref{eq:B9}.
\end{proof}

\begin{lemma}\label{th:B6}
For $n=1,4$ let $D_1=12$ and $D_4=20$. The constants of
Lemma~\ref{th:B5} are $a_n=1/D_n$ and $b_n=1/2$. For $K\ge64$ the
elementary formulas for these two profiles in Section~\ref{sec:B.1} hold.
\end{lemma}

\begin{proof}
The Fourier series of $L'$ has period $2i$ in both profiles. At $X=i$,
conjugation followed by translation by $-2i$ therefore takes a solution
$y$ of the stationary equation to another solution $\bar y-2i$, since
$(\bar y-2i)+i=\overline{y+i}$. Certificate~I places
$(\bar y-2i-Y)/p_c$ in the same outer uniqueness rectangle as $c(p_c)$.
Thus $y=\bar y-2i$, so $y=t-i$ for some $t>0$ and $D=t$. The Fourier
series of $L''$ is real there. Hence $G$ is real and, by
Lemma~\ref{th:A7}, positive. We obtain
\[
 \beta(p_c)=0,\qquad \phi(p_c)=a-\pi/4=-\pi/D_n,
\]
which gives the asserted constants.

Write $w\coloneqq K/D_n$. For $K\ge64$ we have $J_{\rm rank}=\lfloor w-1/2\rfloor$,
and by \eqref{eq:B8},
\[
 (-1)^{J_{\rm rank}} \sigma_{\rm cut}=\operatorname{sgn}\sin(\pi(w-J_{\rm rank})).
\]
Since $1/2\le w-J_{\rm rank}<3/2$, this sign is positive, zero or negative according
as $w-J_{\rm rank}$ is less than, equal to or greater than $1$. Substitution in
\eqref{eq:B9} gives $e=\ind_{D_n\mid K}$ and
$\ell=\lceil w\rceil-1=\lfloor(K-1)/D_n\rfloor$.
\end{proof}

\subsection{Two profiles with no lower zeros}\label{sec:B.4}

For $n=11,23$ the cut precedes the initial angle of the stationary
branch. In Lemma~\ref{th:B5} we thus have $J_{\rm rank}=0$, so by \eqref{eq:B9}
there are no lower or real zeros if $\sigma_{\rm cut}=1$. We prove positivity at the
cut by integrating along a ray whose
initial point is stationary and whose initial contribution is positive
real.

\begin{lemma}\label{th:B7}
For $n=11,23$ and $K\ge64$ we have $P(\pi/2)>0$. Consequently
$\ell=e=0$ by \eqref{eq:B9}.
\end{lemma}

\begin{proof}
Write $z_0\coloneqq e^{-iv}$ for a point in the $y$-plane and
$D_0\coloneqq z_0+i$. Choose $0<v<-\arg Y$ so that
\[
 \Im\left(z_0\left(L'(z_0)+\frac1{D_0}\right)\right)=0.
\]
The bisection in Certificate~II establishes existence and gives
$\Re z_0>0.85$ and $1<|D_0|^2<2$. Since $1/z_0=\bar z_0$, inversion
and conjugation give $\overline{L(z_0)}=L(z_0)-iv$, whence
$\Im L(z_0)=v/2$. Differentiating $L(1/y)=L(y)+\log y$ and evaluating
at $z_0$ yields
\[
 -\overline{z_0L'(z_0)}=z_0L'(z_0)+1,
 \qquad \Re(z_0L'(z_0))=-1/2.
\]
As $D_0$ is the sum of two unit vectors with arguments $-v$ and $\pi/2$,
we have $\arg D_0=\pi/4-v/2$ and $\Re(z_0/D_0)=1/2$. Thus the function
\[
 H_{\rm rad}(t)\coloneqq H((1+t)z_0,i)=L((1+t)z_0)+\log(D_0+tz_0),\qquad t\ge0,
\]
satisfies $H_{\rm rad}'(0)=0$ and $\Im H_{\rm rad}(0)=\pi/4$.

We may use the radial ray $y=(1+t)z_0$ in \eqref{eq:B7}. Indeed, truncate
it at $(1+t)z_0$, join this point vertically to the positive real axis
and continue horizontally. The vertical segment has length $O(1+t)$,
and by the Fourier series the integrand is uniformly bounded there by a
polynomial in $1+t$ times $e^{-Ka(1+t)\Re z_0}$. Both the connector
and the remaining horizontal integral therefore tend to zero. Substitution
on the ray gives
\[
 P(\pi/2)=\frac{2e^{K\Re H_{\rm rad}(0)}}{|D_0|^2}
 \Re\int_0^\infty e^{K(H_{\rm rad}(t)-H_{\rm rad}(0))}
       \left(\frac{D_0}{D_0+tz_0}\right)^2\,\mathrm dt.
\]
Here $K-d=2$ and $\Im H_{\rm rad}(0)=\pi/4$ give the phase factor $i$, and
$iz_0/D_0^2=1/|D_0|^2$ by the formula for $\arg D_0$.

Define the divided difference of the radial phase by
\[
 Q_{\rm rad}(t)\coloneqq\frac{H_{\rm rad}(0)-H_{\rm rad}(t)}{t^2}
 \quad(t>0),\qquad Q_{\rm rad}(0)\coloneqq-H_{\rm rad}''(0)/2.
\]
In Certificate~II we verify
\begin{equation*}\tag{B10}\label{eq:B10}
 \begin{aligned}
 0.15<\Re Q_{\rm rad}(t)<0.95,\qquad |\Im Q_{\rm rad}(t)|&<0.16 &&(0\le t\le1),\\
 \Re(H_{\rm rad}(t)-H_{\rm rad}(0))&<-0.14 &&(1\le t\le3).
 \end{aligned}
\end{equation*}
To extend the second bound to infinity, note that $1.3<b<2$,
$a>0.9$ and $|\mathfrak a_j|\le2j$ by $\sigma_1(j)\le j^2$. For $t\ge3$
we have $|e^{-b(1+t)z_0}|\le \rho_{\rm rad}\coloneqq e^{-1.3\cdot0.85\cdot4}<0.013$.
Using $|D_0+tz_0|^2=|D_0|^2(1+t)+t^2$ and differentiating the Fourier
series gives
\[
 \Re H_{\rm rad}'(t)\le -0.85\cdot0.9+4\sum_{j\ge1}j^2\rho_{\rm rad}^j+\frac1t
 =-0.85\cdot0.9+\frac{4\rho_{\rm rad}(1+\rho_{\rm rad})}{(1-\rho_{\rm rad})^3}+\frac1t<0.
\]
Thus $\Re(H_{\rm rad}(t)-H_{\rm rad}(0))<-0.14$ for every $t\ge1$. After multiplication
of the integral by $\sqrt K$, the contribution from $t\ge1$ has modulus
at most
\[
 2\sqrt K\,e^{-0.14K}\int_1^\infty t^{-2}\,\mathrm dt<0.003,
\]
since the bound decreases for $K\ge64$.

On $0\le t\le1$ put $\xi\coloneqq\sqrt K\,t$. Then
$\sqrt K\,\mathrm dt=\mathrm d\xi$ and
\[
 K\bigl(H_{\rm rad}(t)-H_{\rm rad}(0)\bigr)=-\xi^2Q_{\rm rad}(t).
\]
The rational factor has modulus $(1+t+t^2/|D_0|^2)^{-1}$. Its continuous
argument starting at zero has absolute value at most $2t$, since the
logarithmic derivative has modulus $2/|D_0+tz_0|<2$. For $0\le\xi\le8$
we have $t=\xi/\sqrt K\le\xi/8\le1$. By \eqref{eq:B10} the absolute value
of the phase of $e^{-\xi^2Q_{\rm rad}(t)}$ is at most $0.16\xi^2$.
The combined phase thus has absolute value at most $0.16\xi^2+\xi/4$,
so its cosine is bounded below by
\[
 \cos\bigl(\min(\pi,0.16\xi^2+\xi/4)\bigr).
\]
For the modulus we use the full range $[0.15,0.95]$ of bounds for
$\Re Q_{\rm rad}$ and the interval
\[
 \left[\frac1{1+\xi/8+(\xi/8)^2},1\right]
\]
for the rational factor. Multiplying intervals preserves a lower bound
also where the cosine bound is negative. The final sum in Certificate~II
gives a lower bound of $0.42$ for the scaled real integral on this segment.
On $8\le\xi\le\sqrt K$ the absolute contribution is at most
\[
 \int_8^\infty e^{-0.15\xi^2}\,\mathrm d\xi
 \le\frac{e^{-9.6}}{2.4}<0.001,
\]
using the tangent to $0.15\xi^2$ at $8$. Since $0.42-0.001-0.003>0$,
the integral has strictly positive real part.
\end{proof}

\subsection{Verification and short arcs}\label{sec:B.5}

We specify the interval bounds used at the cut and on the radial rays,
then treat the individual weights and the short arcs. Certificates~I
and~II appear in Sections~\ref{cert:1661} and~\ref{cert:1684}, respectively,
and Certificate~III in Section~\ref{cert:1722}. All interval operations
use outward enclosures.

In Certificate~I we continue the branch of Section~\ref{sec:A.2} from
its initial cell to the cell containing $p_c$, using the same mesh,
initial seed and test for joining successive cells. This identifies the
stationary point at the cut with the one used for the alternating signs.
At $p_c$ the quantity $D^{-2}-L''(y)=p_c^{r-2}G$ has the same argument
as $G$ because $p_c>0$. For the reflection test we enclose
$y=Y+p_c c(p_c)$ using the inner rectangle of the cell containing $p_c$.
We test the reflected point in the $c$ coordinate against the outer
rectangle of uniqueness for this same cell. The cell indices are
\[
 \begin{array}{c|rrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&14&15\\ \hline
 \text{index}&613&553&1581&428&327&431&232&305&190&259
 \end{array}
\]
For $n=11,23$ the initial angles already exceed $\pi/2$.

In Certificate~II we bisect the interval from $0$ to $-\arg Y$ using
opposite strict signs at the endpoints of each bracket. Continuity gives
a solution in the final bracket, which lies in $(0,\pi/2)$, and no
uniqueness assertion is needed. For the curvature bounds we use
$\mathcal C_{\rm rad}(t)\coloneqq-H_{\rm rad}''(t)$ and divide $[0,1]$ into
$m_{\rm rad}\coloneqq1024$ equal intervals. At index
$j$ let $\mathcal U_j$ and $\mathcal V_j$ enclose, respectively,
\[
 \int_0^j\mathcal C_{\rm rad}(u/m_{\rm rad})\,\mathrm du,\qquad
 \int_0^j(j-u)\mathcal C_{\rm rad}(u/m_{\rm rad})\,\mathrm du.
\]
Let $\mathcal Y_j$ enclose $\mathcal C_{\rm rad}((j+[0,1])/m_{\rm rad})$. Splitting
the second integral at $j$ gives, for $0\le\delta\le1$,
\[
 \int_0^{j+\delta}(j+\delta-u)\mathcal C_{\rm rad}(u/m_{\rm rad})\,\mathrm du
\ \in\ \mathcal V_j+\delta\mathcal U_j+\tfrac12\delta^2\mathcal Y_j.
\]
Starting with $\mathcal U_0=\mathcal V_0=\{0\}$, we therefore take
\[
 \mathcal V_{j+1}\coloneqq\mathcal V_j+\mathcal U_j+\tfrac12\mathcal Y_j,
 \qquad \mathcal U_{j+1}\coloneqq\mathcal U_j+\mathcal Y_j.
\]
Since $H_{\rm rad}'(0)=0$, division of the integral enclosure by
$(j+\delta)^2$ encloses $Q_{\rm rad}((j+\delta)/m_{\rm rad})$ whenever $j+\delta>0$.
On the first $64$ cells we instead use half the enclosing coordinate
rectangle of all preceding and current curvature intervals. Indeed,
$Q_{\rm rad}(t)=\int_0^1(1-u)\mathcal C_{\rm rad}(tu)\,\mathrm du$ and the weight has integral
$1/2$. For the integral in $\xi=\sqrt K\,t$ we divide $[0,8]$ into $128$
cells of length $1/16$. On each cell we multiply the lower endpoint of
the interval product in Lemma~\ref{th:B7} by the cell length. The sum
exceeds $0.42$.

\begin{lemma}\label{th:B8}
For $2\le K\le63$ the values of $\ell,e$ are those in
Section~\ref{sec:B.1}. In this range of weights, for $n=1,2,3$ every
zero of $P$ in $(0,\pi)$ satisfies $\theta>(n+1)\pi/12$.
\end{lemma}

\begin{proof}
Certificate~III is independent of the two preceding calculations. We
retain the mesh indices of the strict signs in the finite calculation of
Section~\ref{sec:A.5.2}. In Lemma~\ref{th:B3} take $bJ_{\rm last}>1040$.
Since $K\le63$ and $d\le61$, the numerator of the tail bound is at most
$e^{189-520}$ and its denominator exceeds $400$. We thus add an absolute
error of $10^{-130}$ to each $\mathcal M_j$ before multiplying by the binomial
coefficients in \eqref{eq:B6}.

For consecutive retained signs at indices $u,v$ with opposite signs,
there is a zero in the open interval $(u\pi/256,v\pi/256)$. In each
case we obtain $h$ disjoint intervals, so each contains exactly one zero
and there are no others in $(0,\pi)$. A right endpoint $v\le128$ places
the zero strictly before the cut, and a left endpoint $u\ge128$ places it
strictly after the cut. We check that an interval straddles the cut only
for $n=1,4$ at a multiple of the corresponding $D_n$. In these cases
\eqref{eq:B8} forces a zero at the cut, which must be the unique zero of
the straddling interval. In the divisibility test we use modulus $D_n$
in these two rows and $1000$ elsewhere, since no weight tested is a
multiple of $1000$. For $n\le3$ the inequality $12u\ge256(n+1)$ at every left
endpoint proves the strict angular bound because the intervals are open.

The count $\ell$ increases by zero or one at each successive weight.
The increases for the eight profiles in Table~\ref{tab:1529} occur at
exactly the listed weights. For $n=1$ they occur at $13,25,37,49,61$,
and for $n=4$ at $21,41,61$. There are none for $n=11,23$. Together
with the cut test these are the evaluations of Section~\ref{sec:B.1}.
\end{proof}

The same sign test gives the counts at $K=64$ for all profiles and at
$65\le K\le94$ for $n=14$. We use $1250$ bits, with frequencies
$0\le j\le93$ in $\cos(jt\pi/512)$ for $0\le t\le256$. We choose
$bJ_{\rm last}>1600$ and allow an error of $10^{-200}$ in each moment.
Indeed, $3\cdot94-1600/2=-518$, $d\le92$, and the denominator in
Lemma~\ref{th:B3} exceeds $700$. Counting brackets directly gives $e=0$
throughout this additional range. At $K=64$ we obtain
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&11&14&15&23\\\hline
 \ell&5&4&3&3&1&3&0&1&0&0&0&0
\end{array}
\]
Thus the lists of increases in Section~\ref{sec:B.1} are unchanged
through $K=64$. For $n=14$ we still have $\ell=e=0$ through $K=94$.
In particular, the count for profile $14$ in this range does not require
a phase projection estimate at an unrestricted cut. For a given base of
weight $k$, only normalized weights divisible by $k$ correspond to its
ordinary powers.

\begin{lemma}\label{th:B9}
For $n\le3$ and $K\ge64$ we have $\theta_j>(n+1)\pi/12$ at every rank
in Theorem~\ref{th:angles}.
\end{lemma}

\begin{proof}
By Section~\ref{sec:A.2} we have
$\theta_0=\arcsin(\sqrt n/2)=(n+1)\pi/12$. Set $X_0=e^{i\theta_0}$
and take the horizontal ray $y=\bar X_0+t$, $t\ge0$, in \eqref{eq:B7}.
Along it $y+X_0=2\cos\theta_0+t$ is positive real. Since
$b\sin\theta_0=\pi$, every exponential $e^{-bjy}$ in the
series of Lemma~\ref{th:B3} is real. Thus
\[
 \Im L(y)=a\sin\theta_0=\frac{(n+1)\pi}{24}=\frac{\theta_0}{2}.
\]
After the rotation by $e^{-id\theta_0/2}$ the integrand has constant
argument $(K-d)\theta_0/2=\theta_0$. Since $\theta_0<\pi/2$, we obtain
$P(\theta_0)>0$.

In the sign argument of Section~\ref{sec:A.4} we can now replace the
initial positive value at zero by $P(\theta_0)$. All selected negative
phase levels occur strictly later, so we still have $h$ disjoint open
intervals, each containing a zero. These exhaust the interior zeros and
exclude the endpoint $\theta_0$ as well. By \eqref{eq:B3} the lower
right zeros therefore have $0<\alpha=\pi/2-\theta_j<\pi/2-(n+1)\pi/12$.
\end{proof}

We can localize any fixed rank $1\le j\le h$ to arbitrary precision
without testing equality at a prescribed angle. For a given target width,
enumerate pairs of interior rational multiples of $\pi$ less than that
width apart. Refine the interval evaluations of $A$ at the pairs already
enumerated while continuing to introduce new pairs. Stop as soon as the
two values strictly bracket $j$. By continuity and strict increase there
is such a pair with one endpoint on each side of $\theta_j$. By Lemmas~\ref{th:B2}
and~\ref{th:B3} the enclosures at its endpoints eventually certify the
strict inequalities. This proves termination for localization. Deciding
on which side of a fixed cut a zero lies also requires accounting for
possible equality at the cut.

\begin{proof}[Proof of Theorems~\ref{th:I} and~\ref{th:angles}]
Lemma~\ref{th:A1} gives the classification and the scaling
$X=i\sqrt N z$. By Theorem~\ref{th:A2} and Lemma~\ref{th:B1}, the zeros
are simple and on the stated circle. Dividing $X=e^{\pm i\theta_j}$ by
$i\sqrt N$ gives the pair
\[
 z_j^\pm=\frac{\pm\sin\theta_j-i\cos\theta_j}{\sqrt N}.
\]
The only additional point comes from $X=-1$ and occurs precisely in odd
degree. By Lemma~\ref{th:B2} the interior angles are the successive
integer levels of the strictly increasing function in \eqref{eq:B4}.
In degree zero there is no level to locate. Lemmas~\ref{th:B8}
and~\ref{th:B9} give the strict lower bounds for $\theta_j$ in the first
three profiles. The right-hand point has argument $\theta_j-\pi/2$,
so these bounds give the claimed open arcs, with the left-hand arcs
obtained by reflection across the imaginary axis.
\end{proof}

\section{The real pair of the full period polynomial}\label{sec:C}

We study the possible vanishing of $R(i)$, which corresponds to a pair of real zeros.
For four profiles we obtain elementary rules in every weight. For the other
eight we exclude all weights below $2^{170}$ and bound the number of
possible exceptions above this threshold. Only the decision procedure for
the remaining weights depends on the separation statement in
Section~\ref{sec:C.5}.

\subsection{The real zeros and their normalized coordinates}\label{sec:C.1}

The two points where the circle of symmetry meets the real axis correspond
to $X=\pm i$ under $X=i\sqrt N z$. In particular, the relevant points in
the normalized variable are distinct from $X=\pm1$. We write $e=1$ if
the real zero set is $\{-1/\sqrt N,1/\sqrt N\}$ with both zeros simple,
and $e=0$ if it is empty. We work with every integer $K\ge2$, whether or
not $K$ is divisible by a base weight in the profile. For an ordinary power
we take $K=km$ with $m$ a positive integer. In the seven cases of base
weight one there is no classical period polynomial for $m=1$.

\begin{lemma}\label{th:C1}
Let $S$ be the multiset in the row of Table~\ref{tab:88} indexed by $n$.
Thus $S=(1,n)$ except for the five rows
\[
\begin{array}{c|ccccc}
 n&4&6&8&14&15\\ \hline
 S&(1,1,2,4,4)&(1,2,3,6)&(1,1,2,4,8,8)&(1,2,7,14)&(1,3,5,15).
\end{array}
\]
Put $d\coloneqq K-2$ and define
\[
 L(y)\coloneqq\frac2{|S|}\sum_{v\in S}\log\eta(ivy/\sqrt n),\qquad
 R(X)\coloneqq\int_0^\infty e^{KL(y)}(y+X)^d\,\mathrm dy,
\]
where the logarithms on $\Re y>0$ are real on the positive axis.
The two alternatives $e=0$ and $e=1$ exhaust the possibilities, and
$e=1$ if and only if $R(i)=0$.
\end{lemma}

\begin{proof}
By the change of variables in Section~\ref{sec:A.1} and the circle
theorem proved in Section~\ref{sec:A.4}, a real zero must correspond to a
simple zero of $R$ on both the unit circle and the imaginary axis. The
coefficients of $R$ are real, so $i$ and $-i$ occur together, as in
Section~\ref{sec:B.2}. In the two smallest weights $K=2,3$, the polynomial
is respectively a positive constant and a positive multiple of $1+X$.
For $K=4$ the constant and quadratic terms cancel at $i$ by reciprocity,
whereas the linear term is nonzero.
\end{proof}

Table~\ref{tab:1787} gives the condition for $e=1$ in each profile.
We put $K_{\rm cut}\coloneqq 2^{170}$ and denote by $T_{\rm real}(n,K)$ the integer test of
Section~\ref{sec:C.5}. For the entries involving $T_{\rm real}$ we assume the
separation bound of Goel~\cite{G}, in the form specified in
Lemma~\ref{th:C10}.

\begin{table}[!htbp]
\centering\small\setlength{\tabcolsep}{5pt}
\caption{Real zeros in the original variable. In each row the real pair
occurs exactly under the condition in the last column.}\label{tab:1787}
\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{@{}l l l@{}}\toprule
Profile $n$ & Level and base weight $(N,k)$ & Condition for $e=1$ \\\midrule
1 & $(1,12),(4,6),(9,4),(16,3),(36,2),(144,1)$ & $12\mid K$ \\
4 & $(4,5)$ & $20\mid K$ \\
11 & $(11,2),(44,1)$ & Never \\
23 & $(23,1)$ & Never \\\midrule
2 & $(2,8),(8,4),(32,2),(128,1)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
3 & $(3,6),(12,3),(27,2),(108,1)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
5 & $(5,4),(20,2),(80,1)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
6 & $(6,4),(24,2)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
7 & $(7,3),(63,1)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
8 & $(8,3)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
14 & $(14,2)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
15 & $(15,2)$ & $K\ge K_{\rm cut}$ and $T_{\rm real}(n,K)=1$ \\
\bottomrule\end{tabular}
\end{adjustbox}
\end{table}

For each of the last eight profiles, the real zero set is empty throughout
the range
\[
 \lceil 2/k\rceil\le m\le\lfloor(K_{\rm cut}-1)/k\rfloor.
\]
Above this range at most two weights $K$ in any interval $[K_{\rm lo},1.1K_{\rm lo}]$ with
$K_{\rm lo}\ge K_{\rm cut}$ can give a real pair in a fixed profile. Both assertions, like the
elementary rules for the first four profiles, are unconditional. The test
$T_{\rm real}$ decides each remaining case without requiring an equality decision at
the boundary of the preliminary estimate~\eqref{eq:C4}. Its termination
under the stated hypothesis gives neither a practical complexity bound nor
a proof that the eight exceptional sets are empty.

\subsection{Profiles with square index}\label{sec:C.2}

For $n=1,4$ we can decide whether $R(i)$ vanishes from the exact cusp
integral of Section~\ref{sec:B}.

\begin{lemma}\label{th:C2}
For every $K\ge2$ the real pair occurs exactly when $12\mid K$ for $n=1$
and exactly when $20\mid K$ for $n=4$.
\end{lemma}

\begin{proof}
By~\eqref{eq:B8}, $e^{-id\pi/4}R(i)$ is the product of
$2\sin(\pi K/D_n)$ and a finite, strictly positive integral, where
$D_1=12$ and $D_4=20$. Thus $R(i)=0$ precisely when $D_n\mid K$.
For $K=km$ in the first row of Table~\ref{tab:1787}, this means that
$1,2,3,4,6,12$, respectively, divide $m$ in the order shown. In the
second row the condition is $4\mid m$.
\end{proof}

\subsection{Contours for profiles with nonsquare index}\label{sec:C.3}

For the ten nonsquare profiles we evaluate the real projection of the
integral along a contour through a stationary point. In profiles $11$ and
$23$ the stationary point lies on the unit circle, so we can start the
contour there. In the remaining profiles we integrate through the
stationary point from both sides. We use the interval calculations of
Section~\ref{cert:2003} as part of the proof. All decimal constants denote
rational numbers.

We retain the constants $a,b$ of \eqref{eq:A7} and use the principal
logarithm to define
\[
 H_*(y)\coloneqq H(y,i)=L(y)+\log(y+i),\qquad
 b=2\pi/\sqrt n,\qquad a=\frac{b}{12|S|}\sum_{v\in S}v.
\]
For a stationary point $w_*$ of $H_*$ write $D\coloneqq w_*+i$ and
$P_*\coloneqq H_*(w_*)$. Let $\Gamma$ be a piecewise smooth path in the right
half-plane from a point of the open right unit semicircle to infinity,
ending in a ray whose direction has positive real part. Then
\begin{equation*}\tag{C1}\label{eq:C1}
 \tfrac12 e^{-K\Re P_*}e^{-id\pi/4}R(i)=
 \Re\int_\Gamma i\frac{\exp(K(H_*(y)-\Re P_*-i\pi/4))}{(y+i)^2}\,\mathrm dy.
\end{equation*}
Indeed, inversion and conjugation give the folded integral of
Section~\ref{sec:A.1} for a horizontal terminal ray. The factor $i$ comes
from $e^{-id\pi/4}=i e^{-iK\pi/4}$. To allow a sloping terminal ray,
join it to a horizontal one at a fixed large real part and let that real
part tend to infinity. The joining segment has at most linear growth in
length, whereas $L(y)=-ay+O(e^{-b\Re y})$ gives exponential
decay there.

\begin{lemma}\label{th:C3}
For each nonsquare profile there is a point $w_*$ with $H_*'(w_*)=0$ and
\[
 \Re w_*>.86,\qquad |w_*|<3,\qquad 1<|D|<2,\qquad |\Re P_*|<3.
\]
The following contours and bounds hold for these points.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $n=11,23$ we have $|w_*|=1$. Take $\Gamma$ to be the ray
$y=w_*(1+t)$, $t\ge0$, and set
\[
 Q_*(t)\coloneqq\frac{P_*-H_*(w_*(1+t))}{t^2},
\]
with its removable value at zero. On $[0,.1]$ we have
$.2<\Re Q_*<1$ and $|\Im Q_*|<.07$. Moreover, $\Re(P_*-H_*(y))$ exceeds
$.002$ on $[.1,.3]$ and $.015$ on $[.3,64]$.
\item For the other eight nonsquare profiles, take the segment from
$e^{-.95i}$ to $w_*$, followed by the ray $y=w_*+t$, $t\ge0$. The displacement
$\mathfrak{d}_*\coloneqq w_*-e^{-.95i}$ satisfies $.4<|\mathfrak{d}_*|<2$ and $|\arg \mathfrak{d}_*|<.20$.
On both parts of the contour at distance at least $.4$ from $w_*$, up to
$t=64$ on the ray, we have $\Re(P_*-H_*(y))>.015$. On $|z|\le.4$ the
holomorphic function
\[
 h_*(z)\coloneqq\frac{P_*-H_*(w_*+z)}{z^2},
\]
extended across zero, satisfies $\Re h_*>.12$, $|h_*|<.4$ and
$|\arg h_*|<.45$.
\item On either type of ray, $\Re(P_*-H_*(y))>.35t$ for $t\ge64$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first bound the errors in the evaluation of $H_*$ and its derivatives.
Absolute convergence of the logarithmic product expansion gives
\[
 L(y)=-ay+\sum_{j\ge1}\mathfrak a_j e^{-bjy},\qquad
 \mathfrak a_j=-\frac{2}{j|S|}\sum_{\substack{v\in S\\v\mid j}}v\sigma_1(j/v),
 \qquad |\mathfrak a_j|\le2j,
\]
where the last inequality follows from $\sigma_1(r)\le r^2$. We
check $b>1$, $a>.55$ and $bJ_{\rm last}>T_{\rm tail}$ for the
proposed truncation after $J_{\rm last}$ terms. At the two precisions we use
$(T_{\rm tail},u)=(180,.4)$ and $(550,.80)$, respectively. For $\Re y>u$ and
derivative orders $0\le l\le2$, the absolute error is at most
\[
 \frac{2T_{\rm tail}^3e^{-uT_{\rm tail}}}{1-\exp(3/T_{\rm tail}-u)}.
\]
Indeed, with $x=bj$, each omitted term has modulus at most
$2x^3e^{-ux}$. Consecutive values of $x$ differ by more than one, and
the logarithmic derivative of $x^3e^{-ux}$ is at most $3/T_{\rm tail}-u$ for
$x\ge T_{\rm tail}$. Summing the geometric majorant gives errors less than $10^{-22}$
and $10^{-175}$, respectively. For derivatives through order $17$ at the
higher precision, replacing $3$ by $18$ in both places gives a bound below
$10^{-100}$. We use these radii for both components of the rectangular
enclosures.

To locate $w_*$ we take sixteen Newton steps for $H_*'=0$, starting at
$1-.3i$ for $n=23$, at $1-.5i$ for $n=11$ and at $1/a-i$
otherwise. We use the midpoint of each enclosure as the next iterate.
Let $w_{\rm N}$ be the final approximation and take $r_*=10^{-16}$ at $125$
bits and $r_*=10^{-120}$ at $480$ bits. On the closed disk of radius
$r_*$ about $w_{\rm N}$ consider
\[
 y\longmapsto y-\frac{H_*'(y)}{H_*''(w_{\rm N})}.
\]
On the enclosing square we check that the derivative has modulus less
than $1/4$ and that the image of $w_{\rm N}$ lies within $r_*/4$ of $w_{\rm N}$.
Thus the map contracts the disk into itself, and its unique fixed point
is a zero of $H_*'$. Whenever we increase the precision we check inclusion
of the smaller disk in the original one. The stated bounds for $w_*,D,P_*$
and, where applicable, $\mathfrak{d}_*$ follow by interval evaluation.

For $n=11,23$ we can identify the modulus of $w_*$ exactly. Inversion gives
\[
 H_*(1/\bar y)=\overline{H_*(y)}+i\pi/2
\]
by continuity, with the additive constant determined at $y=1$. Thus
$1/\bar w_*$ is also stationary. The inclusion check places it in the disk
of radius $3r_*$ about $w_{\rm N}$, where the same derivative bound holds.
Uniqueness there gives $w_*=1/\bar w_*$, whence $|w_*|=1$ and $\Im P_*=\pi/4$.

We verify the bounds on compact intervals by bisection to depth at most
$24$. The two closed halves cover the parent interval at every subdivision.
Near $t=0$, Taylor's integral remainder gives
\[
 Q_*(t)=-w_*^2\int_0^1(1-v)H_*''(w_*(1+vt))\,\mathrm dv.
\]
By convexity, the rectangle for $-w_*^2H_*''(w_*(1+[0,t]))/2$ therefore
encloses $Q_*(t)$. For $h_*$ we check only $|z|=.4$. The real-part and
sector conditions are linear half-plane inequalities, so they extend
to the disk by the harmonic minimum principle. The modulus bound extends
by the maximum modulus principle.

For $t\ge64$ on either ray we have $\Re y>.86t$ and $|y+i|\le t+2$.
The exponential series in $L$ then has modulus below $.001$, so
\[
 \Re(P_*-H_*(y))>.55\cdot .86t-3-\log(t+2)-.001>.35t.
\]
The last inequality holds at $64$ and the difference increases thereafter.
\end{proof}

\begin{lemma}\label{th:C4}
For every nonsquare profile the real pair is absent for $2\le K<4096$.
For $n=11,23$ it is absent for every $K\ge2$.
\end{lemma}

\begin{proof}
For $2\le K<4096$ we evaluate the right side of~\eqref{eq:C1} by
32-node Gauss--Legendre quadrature on straight panels, truncating each
ray at $t=64$. On each panel $y=m+vx$, $-1\le x\le1$, we verify
throughout $|x|\le2$ that
\[
 \Re y>.4,\qquad \Re(H_*(y)-P_*)<10/4096.
\]
For the second inequality we expand at $m$ and bound $H_*''$ on the square
enclosing the disk of radius $2|v|$. The integrand before multiplication
by $\mathrm dy$ has modulus at most $7e^{10}$ on the disk. By Cauchy's estimates,
its Taylor polynomial in $x$ of degree $63$ has uniform error at most
$7e^{10}2^{-63}$ on $[-1,1]$.

For completeness, the quadrature is exact through degree $63$ and has
positive weights of sum $2$. By Rodrigues' formula and integration by
parts, the degree-$32$ Legendre polynomial is orthogonal to all polynomials
of degree at most $31$. It has $32$ interior sign changes, since otherwise
its product with the polynomial having just the sign changes as simple
roots would have constant sign and nonzero integral, contrary to
orthogonality. Division of a polynomial of degree at most $63$ by this
Legendre polynomial leaves a quotient of degree at most $31$ and a
remainder integrated exactly by interpolation at the nodes. Applying
exactness to the squared cardinal polynomials gives positivity of the
weights, and applying it to $1$ gives their sum. We enclose the roots
of the degree-$32$ Legendre polynomial together with the corresponding
integrals of the cardinal polynomials.

On each panel both integration and quadrature of the Taylor remainder
are bounded by the panel length times its uniform bound. The total length
is less than $66$, so the quadrature error is at most
\[
 2\cdot66\cdot7e^{10}2^{-63}<3\cdot10^{-12}.
\]
By Lemma~\ref{th:C3}(iii) and $|y+i|>1$ on the omitted ray, the remaining
tail is at most $e^{-.7\cdot64}/.7$. At each node we compute successive
powers by multiplication, evaluating the exponential afresh at every
multiple of $32$ to narrow the enclosures. If at such a weight the
weighted term has modulus below $10^{-24}$ and the multiplier has
modulus below one, omitting all subsequent terms at that
node contributes less than $10^{-24}$ to the error at each weight.
The depth limit allows at most $2\cdot2^{24}\cdot32$ nodes. Before these
errors are added, every computed projection lies outside
$[-10^{-9},10^{-9}]$. The combined error is smaller than $10^{-9}$,
which proves nonvanishing in the finite range.

For $n=11,23$ and $K\ge4096$ we prove positivity directly. Since $|w_*|=1$,
we have $iw_*/D^2=1/|D|^2$ and $\Re(w_*/D)=1/2$. Using $\Im P_*=\pi/4$,
multiply~\eqref{eq:C1} by $|D|^2\sqrt K$ and set $u=t\sqrt K$. The new
integrand is the real part of
\[
 (1+tw_*/D)^{-2}\exp(-u^2Q_*(t)).
\]
The prefactor has modulus between $(1+t)^{-2}$ and $1$, and its absolute
argument is at most $2t$ since $|w_*/D|<1$ and $\Re(w_*/D)>0$.
For $0\le u\le4$ we have $t\le.1$, so the absolute argument of the
product is at most $.07\cdot16+.2<\pi/2$. On $[0,1]$ its real part is
at least $e^{-1}\cos(.27)/1.1^2>.29$.

The integral from $4$ to $.1\sqrt K$ has modulus at most
$e^{-.2\cdot16}/1.6<.026$, by integrating the Gaussian majorant
$e^{-.2u^2}$ with the additional factor $u/4\ge1$. For the remaining
intervals of $t$ in Lemma~\ref{th:C3}, the total absolute contribution is
at most
\[
 \sqrt K\left(.2e^{-.002K}+64e^{-.015K}
       +\frac{e^{-.35\cdot64K}}{.35K}\right)<.004.
\]
Each term decreases from its value at $4096$. Thus the real projection
is strictly positive.
\end{proof}

\subsection{An arithmetic test for the other eight profiles}\label{sec:C.4}

For $n=2,3,5,6,7,8,14,15$ we estimate the phase of the integral in
\eqref{eq:C1}. Its leading term is linear in $K$. The first correction
suffices to exclude real zeros up to $K_{\rm cut}-1$, and the next two terms give
a bound on the number of possible exceptions beyond $K_{\rm cut}$.

\begin{lemma}\label{th:C5}
For any of these eight profiles, let $u=z\sqrt{h_*(z)}$, taking the square
root with positive real part, and let $z=z(u)$ be the local inverse at
zero. Define
\[
 \mathcal A(u)\coloneqq\frac{D z(u)}{D+z(u)},\qquad
 g_0\coloneqq\mathcal A'(0),\qquad
 \omega_j\coloneqq\frac{(2j+1)[u^{2j+1}]\mathcal A}{g_0}
                \frac{(2j)!}{4^j j!}.
\]
For $K\ge4096$ put
\[
 \mathcal W(K)\coloneqq\frac{\sqrt{K/\pi}}{g_0}
 \int_\Gamma\frac{D^2}{(y+i)^2}e^{K(H_*(y)-P_*)}\,\mathrm dy.
\]
Then
\begin{equation*}\tag{C2}\label{eq:C2}
 \mathcal W(K)=1+\sum_{j=1}^7\omega_j K^{-j}+\varepsilon_K,\qquad
 |\varepsilon_K|\le K^{-2}(4096/K)^2,
\end{equation*}
where
\[
 |g_0|>1,\qquad |\omega_1|<5,\qquad |\Im\omega_1|>.01,\qquad
 \sum_{j=2}^7|\omega_j|4096^{2-j}<90.
\]
\end{lemma}

\begin{proof}
We first obtain a disk on which the change of variables is invertible.
Put $R_0\coloneqq.135$ and $r_{\rm loc}\coloneqq.115$. On $|z|=.4$ we have
$|z\sqrt{h_*(z)}|\ge.4\sqrt{.12}>R_0$ by Lemma~\ref{th:C3}.
Since $h_*$ has positive real part, the map has just one zero in the
disk, of multiplicity one. By Rouch\'e's theorem every $|u|<R_0$ has
exactly one preimage there, counted with multiplicity. This preimage is
simple, so the inverse is holomorphic on $|u|<R_0$. In that disk
\[
 |\mathcal A(u)|\le\frac{|z|}{1-|z|/|D|}<.7.
\]
For the coefficient bounds we use, for $l\ge2$,
\[
 [z^l](P_*-H_*(w_*+z))=
 \frac{(-1)^l}{lD^l}-\sum_{j\ge1}\mathfrak a_j e^{-bjw_*}\frac{(-bj)^l}{l!}.
\]
The higher-precision tail estimate of Lemma~\ref{th:C3} applies through
$l=17$. Thus we can enclose the coefficients of
$h_*$ through degree $15$. Formal square root extraction and series
reversion then give the coefficients of $\mathcal A$ through degree $15$,
which suffice for all the stated inequalities.

The change of variables makes the exponent exactly $-Ku^2$ near $w_*$.
On each part of the contour from $w_*$ out to $|z|=.4$, the argument of $u$
differs from the corresponding positive or negative real direction by
at most $.20+.45/2=.425$. Thus $\Re(u^2)\ge.65|u|^2$. On each side take
the last crossing of $|u|=r_{\rm loc}$ as we move away from $w_*$. From this crossing
to $|z|=.4$ we have $\Re(P_*-H_*(w_*+z))\ge.65r_{\rm loc}^2$, and beyond that point
up to the truncation at $t=64$ the lower bound is $.015$.

Between the two crossings we deform the path to the inverse image of the
following curve in the $u$-plane. Follow $|u|=r_{\rm loc}$ in the left sector to
$-r_{\rm loc}$, traverse $[-r_{\rm loc},r_{\rm loc}]$, and follow $|u|=r_{\rm loc}$ in the right sector to the
second crossing. Uniqueness of the preimages identifies the endpoints of
the two paths in the $z$-disk. The integrand is holomorphic throughout
that disk, so the deformation is valid even if the original curve between
the crossings leaves $|u|\le r_{\rm loc}$. On the new path we have
\[
 \frac{D^2}{(y+i)^2}\,\mathrm dy=\frac{D^2z'(u)}{(D+z(u))^2}\,\mathrm du
 =\mathcal A'(u)\,\mathrm du.
\]

We bound separately the errors from the contour outside $[-r_{\rm loc},r_{\rm loc}]$, the
Taylor remainder on this interval, and the extension of the polynomial
integrals to the whole line. Put $K_0\coloneqq4096$ and $q_{\rm Tay}\coloneqq r_{\rm loc}/R_0$.
The two short arcs and the outer portions of the original path together
contribute at most
\[
 1000\sqrt{K/\pi}\,e^{-.65r_{\rm loc}^2K}
\]
to $|\mathcal W(K)|$. Indeed, the arcs have total length at most $.85r_{\rm loc}$,
and Cauchy's coefficient estimates give
$|\mathcal A'|\le.7/[R_0(1-q_{\rm Tay})^2]$ there. The original finite pieces have
total length less than $66$. Since $\Re y\ge\cos(.95)$ on them, the
amplitude is at most $4/\cos^2(.95)<12$. Before normalization, the
infinite tail is bounded by $4e^{-.35\cdot64K}/(.35K)$. Combining these
estimates and using $|g_0|>1$ gives the displayed bound, which is less
than $.001/K_0^2$ at $K=K_0$.

On $[-r_{\rm loc},r_{\rm loc}]$ we retain degrees $0$ through $15$ of $\mathcal A'$.
For $w=|u|/R_0\le q_{\rm Tay}$ the absolute tail is bounded by
\[
 \frac{.7}{R_0}\sum_{l\ge16}(l+1)w^l
 \le\frac{.7}{R_0}w^{16}
      \left(\frac{1}{(1-q_{\rm Tay})^2}+\frac{16}{1-q_{\rm Tay}}\right).
\]
Integrating the majorant against the Gaussian on the entire line and
evaluating its sixteenth moment by integration by parts gives a normalized
error at most
\[
 \frac{.7}{R_0}\left(\frac{1}{(1-q_{\rm Tay})^2}+\frac{16}{1-q_{\rm Tay}}\right)
 \frac{\prod_{j=1}^8((2j-1)/2)}{(KR_0^2)^8}.
\]
At $K_0$ this is less than $.12/K_0^2$.

To extend the polynomial integrals to the line we use
$e^{-Ku^2}\le e^{-3Kr_{\rm loc}^2/4}e^{-Ku^2/4}$ for $|u|\ge r_{\rm loc}$. Under the
probability density proportional to $e^{-Ku^2/4}$, the sixteenth moment
of $|u|/R_0$ is
\[
 \prod_{j=1}^8\frac{2(2j-1)}{KR_0^2}<1.
\]
By H\"older's inequality every moment of order $0\le l\le15$ is at most
one. Accounting for the change of Gaussian normalization, we obtain the
error bound
\[
 2\frac{.7}{R_0}\sum_{l=0}^{15}(l+1)e^{-3Kr_{\rm loc}^2/4},
\]
which is less than $.001/K_0^2$ at $K_0$.

Each of the three error bounds decreases after multiplication by $K^4$
for $K\ge K_0$. Their sum is therefore below $K_0^2/K^4$. On the whole
line the odd moments vanish, while
\[
 \sqrt{K/\pi}\int_{\mathbb R}u^{2j}e^{-Ku^2}\,\mathrm du
 =\frac{(2j)!}{4^j j!}K^{-j}.
\]
The constant term of $\mathcal A'/g_0$ is one, and its other even terms
give exactly the coefficients in~\eqref{eq:C2}.
\end{proof}

\begin{lemma}\label{th:C6}
In each of the eight profiles the real pair is absent for
$4096\le K<2^{170}$.
\end{lemma}

\begin{proof}
Define
\[
 \alpha_*\coloneqq\frac{\Im P_*}{\pi}-\frac14,\qquad
 \beta_*\coloneqq\frac{\arg g_0-2\arg D}{\pi},\qquad
 \gamma_*\coloneqq\frac{\Im\omega_1}{\pi}.
\]
By~\eqref{eq:C2} we have
\[
 |\mathcal W-1-\omega_1/K|\le91/K^2,\qquad |\mathcal W-1|<5.1/K,
\]
so $\mathcal W=\mathcal W(K)$ has a principal logarithm. On substituting
the definition of $\mathcal W$ in~\eqref{eq:C1}, we see that the real
projection is a positive multiple of
$\Re(i e^{i\pi(K\alpha_*+\beta_*)}\mathcal W)$. The initial factor $i$
turns the vanishing condition into
\[
 K\alpha_*+\beta_*+\Im\log\mathcal W/\pi\in\mathbb Z.
\]
The logarithm series gives
\[
 |\log\mathcal W-\omega_1/K|
 \le\frac{91}{K^2}+\frac{(5.1/K)^2}{2(1-5.1/K)}<\frac{150}{K^2}.
\]
Writing $\|x\|$ for the distance from $x$ to the nearest integer, we
conclude that a real pair requires both
\begin{equation*}\tag{C3}\label{eq:C3}
 \|K\alpha_*+\beta_*\|<2/K,\qquad
 |\sin\pi(K\alpha_*+\beta_*+\gamma_*/K)|\le150/K^2.
\end{equation*}
Here the first estimate uses $(5+150/K)/\pi<2$, and the second uses
$|\sin x|\le|x|$ after subtraction of an integer multiple of $\pi$.

We apply the first inequality on each dyadic interval $K_{\rm lo}\le K<2K_{\rm lo}$,
where $K_{\rm lo}=2^j$ and $12\le j<170$. From the continued fraction of a
rational approximation to $\alpha_*$ we choose integers $p_{\rm cf},q_{\rm cf}$ and check
directly that $1\le q_{\rm cf}\le K_{\rm lo}$ and $|q_{\rm cf}\alpha_*-p_{\rm cf}|<2/K_{\rm lo}$. Thus no estimate from
continued fraction theory is needed. If $l$ is a nearest integer to
$K\alpha_*+\beta_*$, then
\[
 |Kp_{\rm cf}+q_{\rm cf}\beta_*-q_{\rm cf}l|\le K|p_{\rm cf}-q_{\rm cf}\alpha_*|+q_{\rm cf}|K\alpha_*+\beta_*-l|<4+2=6.
\]
Consequently $Kp_{\rm cf}$ must be congruent modulo $q_{\rm cf}$ to
$\lfloor-q_{\rm cf}\beta_*\rfloor+v$ for some integer $-7\le v\le8$.
In each case the modular inverse of $p_{\rm cf}$ exists, so we can enumerate all
such $K$ in the interval. For every one of them the interval evaluation
in Section~\ref{cert:2003} gives a strict violation of the second
inequality in~\eqref{eq:C3}.
\end{proof}

\begin{lemma}\label{th:C7}
For the same eight profiles define
\[
 \delta_*\coloneqq\frac{\Im(\omega_2-\omega_1^2/2)}{\pi},\qquad
 \lambda_3\coloneqq\frac{\Im(\omega_3-\omega_1\omega_2+\omega_1^3/3)}{\pi},
\]
and put
\[
 \mathcal F(x)\coloneqq\alpha_* x+\beta_*+\gamma_*/x+\delta_*/x^2+\lambda_3/x^3.
\]
For $K\ge K_{\rm cut}$ a real pair is possible only if
\begin{equation*}\tag{C4}\label{eq:C4}
 \|\mathcal F(K)\|\le 10^{12}/K^4.
\end{equation*}
In each profile at most two integers in any interval $[K_{\rm lo},1.1K_{\rm lo}]$ with
$K_{\rm lo}\ge K_{\rm cut}$ satisfy~\eqref{eq:C4}. In particular there are $O(\log K_{\max})$
possible weights for a real pair up to $K_{\max}$.
\end{lemma}

\begin{proof}
We expand $\log\mathcal W$ through order $K^{-3}$. By~\eqref{eq:C2} the
remainder in $\mathcal W$ after that order is at most $91\cdot4096^2/K^4$.
For $v\coloneqq\mathcal W-1$ we also have
\[
 |v|<5.1/K,\quad |v-\omega_1/K|\le91/K^2,\quad
 |v-\omega_1/K-\omega_2/K^2|\le91\cdot4096/K^3.
\]
Expanding $v^2$ about $\omega_1/K$ and factoring the difference of
cubes therefore gives
\begin{align*}
 \left|v^2-\frac{\omega_1^2}{K^2}-\frac{2\omega_1\omega_2}{K^3}\right|
 &\le\frac{10\cdot91\cdot4096+91^2}{K^4},\\
 \left|v^3-\frac{\omega_1^3}{K^3}\right|
 &\le\frac{3\cdot5.1^2\cdot91}{K^4}.
\end{align*}
The logarithmic tail starting with $v^4$ is at most
$(5.1/K)^4/(1-5.1/K)$. Combining these bounds in $v-v^2/2+v^3/3$ and
taking imaginary parts divided by $\pi$ gives~\eqref{eq:C4} from the
integer condition in the proof of Lemma~\ref{th:C6}.

The nonzero coefficient $\gamma_*$ determines the sign of the curvature
at these weights. Lemma~\ref{th:C5} gives $.003<|\gamma_*|<1.6$,
$|\delta_*|<100$ and $|\lambda_3|<10^6$. Hence on $[K_{\rm lo},1.1K_{\rm lo}]$ the derivative
\[
 \mathcal F''(x)=2\gamma_*/x^3+6\delta_*/x^4+12\lambda_3/x^5
\]
has constant sign and satisfies $.004/K_{\rm lo}^3<|\mathcal F''(x)|<4/K_{\rm lo}^3$.
Suppose that three integer weights $K_1<K_2<K_3$ in this interval
satisfy~\eqref{eq:C4}. For each $i$ let $y_i$ be a nearest integer to
$\mathcal F(K_i)$. The second divided difference of the data $(K_i,y_i)$
\[
 \sum_{i=1}^3\frac{y_i}{\prod_{j\ne i}(K_i-K_j)}
\]
differs from that of $\mathcal F$ by at most $3\cdot10^{12}/K_{\rm lo}^4$, since
all nonzero integer spacings are at least one in absolute value. Applying
Rolle's theorem twice to $\mathcal F$ minus its quadratic interpolant
shows that the latter divided difference equals $\mathcal F''(\xi)/2$
for some $K_1<\xi<K_3$. As $K_{\rm lo}\ge K_{\rm cut}$, the displayed sum thus has absolute
value strictly between zero and $3/K_{\rm lo}^3$. Multiplication by
$\prod_{i<j}(K_j-K_i)$ gives a nonzero integer of absolute value at most
$3(.1)^3<1$, a contradiction. Covering $[K_{\rm cut},K_{\max}]$ by successive intervals
of ratio $1.1$ proves the logarithmic bound.
\end{proof}

\subsection{A terminating test for the remaining weights}\label{sec:C.5}

We decide whether the rotated period vanishes by expressing it as a
positive multiple of a difference of two volumes. The domains are
semialgebraic over $\mathbb Q$ and have ambient dimension $K$. Thus we
can apply a separation bound to the integral itself, without comparing
the transcendental quantities in the saddle-point expansion for equality.
Under the hypothesis from~\cite{G} specified in Lemma~\ref{th:C10}, we
can prescribe the necessary precision before evaluating the period, so
the test terminates even when the period is zero.

We parametrize the positive imaginary axis by a ratio of complete elliptic
integrals. For $0<t<1$ and $0<x<1$ set
\[
 \psi(t,x)\coloneqq\frac1{\sqrt{(1-x^2)(1-tx^2)}},\qquad
 A_t\coloneqq\int_0^1\psi(t,x)\,\mathrm dx,\qquad
 B_t\coloneqq A_{1-t},\qquad \tau_t\coloneqq iB_t/A_t,
\]
using positive roots. Write $\Delta=\eta^{24}$.

\begin{lemma}\label{th:C8}
For each positive integer $v$ one can construct over $\mathbb Q$ a
semialgebraic graph of the function
\[
 \mathfrak{R}_v(t)\coloneqq\frac{\Delta(v\tau_t)}{\Delta(\tau_t)}>0
\]
on $(0,1)$ outside a finite, explicitly computable set of real algebraic
points. Moreover,
\begin{equation*}\tag{C5}\label{eq:C5}
 \eta(\tau_t)^2=2^{1/3}\pi^{-1} A_t[t(1-t)]^{1/6}.
\end{equation*}
\end{lemma}

\begin{proof}
We first express $\eta(\tau_t)$ and the modular invariant $j(\tau_t)$
in terms of $t$ and $A_t$. The equation numbers for the classical
identities in this proof refer to the NIST \emph{Digital Library of
Mathematical Functions}~\cite{DLMF}. Substitution of $x=\sin\phi$
identifies $A_t,B_t$ with the complete elliptic integrals of the first
kind for modulus $\sqrt t$ and its complementary modulus. At the nome
$q_*=\exp(-\pi B_t/A_t)\in(0,1)$, the theta constants at zero satisfy
\[
 \theta_2^4=t\theta_3^4,\qquad \theta_4^4=(1-t)\theta_3^4,\qquad
 \theta_3^2=2A_t/\pi
\]
by 22.2.1--2. By 20.4.2 and 20.4.6,
$2\eta(\tau_t)^3=\theta'_1(0)=\theta_2\theta_3\theta_4$. The product is
positive, so substitution and extraction of positive roots give~\eqref{eq:C5}.

On the upper half-plane let $j=1728J$, where $J$ is Klein's invariant
of 23.15.7. By 23.18.4 it is invariant under $\mathrm{SL}_2(\mathbb Z)$.
Explicitly,
\[
 j=32\frac{(\theta_2^8+\theta_3^8+\theta_4^8)^3}{\theta_1'(0)^8},
 \qquad j(\tau_t)=256\frac{(1-t+t^2)^3}{t^2(1-t)^2}.
\]
The products at zero in 20.4.2--5 converge for $|e^{\pi i\tau}|<1$.
In particular $j$ is holomorphic on the upper half-plane and has leading
term $q^{-1}$ at infinity, where $q=e^{2\pi i\tau}$. Translation
invariance excludes nonintegral powers of $q$, and we can compute any
finite part of this Laurent expansion by rational arithmetic.

To obtain an algebraic equation for $\mathfrak{R}_v$, form the polynomial in $Z$
\begin{equation*}\tag{C6}\label{eq:C6}
 \prod_{\substack{a'e_0=v\\a',e_0>0}}\ \prod_{0\le b'<e_0}
 \left(Z-e_0^{-12}\frac{\Delta((a'\tau+b')/e_0)}{\Delta(\tau)}\right),
\end{equation*}
where $a',b',e_0$ are integers. We show that its coefficients are effectively
computable polynomials in $j$ over $\mathbb Q$. The matrices
$\left(\begin{smallmatrix}a'&b'\\0&e_0\end{smallmatrix}\right)$ represent
the left $\mathrm{SL}_2(\mathbb Z)$-classes of integral matrices of
determinant $v$. Indeed, by the Euclidean algorithm we may reduce the
first column to its positive greatest common divisor and zero. The
determinant then fixes $e_0$, and the remaining row operations reduce
$b'$ uniquely modulo $e_0$. Right multiplication by a group element
therefore permutes the classes.

For any representative $\mathsf{A}$ with lower row $(c,d')$, the corresponding
root is
\[
 (c\tau+d')^{-12}\frac{\Delta(\mathsf{A}\tau)}{\Delta(\tau)}.
\]
By the weight-twelve transformation law for $\Delta$, this expression is
unchanged by left multiplication of $\mathsf{A}$ by a group element, and replacing
$\tau$ by a group translate amounts to right multiplication of $\mathsf{A}$.
For inversion the transformation law follows by raising the eta formula
of Section~\ref{sec:A.1} to the twenty-fourth power, and for translation
it follows from the product expansion. These transformations generate
the group by Euclidean reduction. Hence the coefficients of~\eqref{eq:C6}
are invariant and holomorphic on the upper half-plane.

Each root in~\eqref{eq:C6} has an expansion in powers of $q^{1/e_0}$
of order $a'/e_0-1>-1$, computable from the product for $\Delta$.
Cyclotomic automorphisms permute $b'$ modulo each $e_0$, so the expansions
of the polynomial coefficients are rational, with integral powers of $q$
by translation invariance. If there are $h$ factors, expanding each root
through exponent $h$ suffices to compute every coefficient through its
constant term. Since $j$ has leading term $q^{-1}$, we can subtract
rational multiples of successive powers of $j$, including $j^0$, to
remove every term of order at most zero.

The resulting invariant holomorphic function tends to zero at the cusp
and hence vanishes identically. Indeed, each orbit meets the region
$|\Re\tau|\le1/2$, $|\tau|\ge1$. To see this, maximize the imaginary
part by minimizing $|c\tau+d'|$ over primitive integer pairs $(c,d')$,
then translate into the strip. Inversion would increase the imaginary
part if $|\tau|<1$. The bounded-height truncations of this region are
compact. A nonzero remainder would therefore attain a positive maximum
of its modulus in the upper half-plane, contrary to the maximum modulus
principle. This proves the asserted polynomial description.

Substituting the rational function $j(\tau_t)$ in these coefficients
gives a polynomial over $\mathbb Q(t)$ with root $\mathfrak{R}_v(t)$, corresponding
to $a'=v$, $e_0=1$. Divide by the greatest common divisor with its
$Z$-derivative to obtain the monic square-free part. Exclude from $(0,1)$
the zeros of its discriminant, of all denominators and of the leading
coefficients used in the divisions. These are finitely many computable
algebraic numbers, since the discriminant and the divisors used in the
calculation are nonzero over $\mathbb Q(t)$.

On each complementary interval, $\mathfrak{R}_v(t)$ has a fixed rank among the
distinct real roots in increasing order. Indeed, the simple roots vary
locally continuously, a nonreal root can become real only upon collision
with its conjugate, and $\mathfrak{R}_v$ is continuous. At one rational point in
each interval we isolate the real roots in disjoint open rational
intervals. Refining rational enclosures of $\mathfrak{R}_v$ eventually places it
inside just one isolating interval, since the root lies strictly inside.
For these enclosures we use
\[
 A_t=\frac{\pi}{2}\sum_{l\ge0}
       \left(\binom{2l}{l}/4^l\right)^2t^l,
\]
obtained by binomial expansion and integration of $\sin^{2l}\phi$ by
parts. The tail is at most $\pi/2$ times the corresponding geometric
tail. The same expansion applies to $B_t$, and for $0<q<1$ the absolute
logarithmic tail of the product for $\Delta$ after factor $J_{\rm prod}$ is at
most $24q^{J_{\rm prod}+1}/(1-q)^2$. These convergent bounds suffice without any
equality test on transcendental values. We specify the root of rank $j_0$
by requiring that it solve the polynomial equation and that exactly
$j_0-1$ distinct real roots be smaller.

We give the elimination argument to make both root isolation and the
construction over $\mathbb Q$ explicit. For one quantified variable $z$,
distinguish the possible degrees in $z$ of the finitely many polynomials
in the formula and set aside the zero and constant polynomials, whose
signs are independent of $z$. If there are nonconstant polynomials, take
the square-free part $P_{\rm sf}$ of their product by Euclidean division, branching
on vanishing pivots. For any polynomial $w$ the signature of the form
\[
 u\longmapsto\operatorname{Tr}_{\mathbb R[z]/(P_{\rm sf})}(wu^2)
\]
is $\sum_{P_{\rm sf}(\xi)=0,\ \xi\in\mathbb R}\operatorname{sgn}w(\xi)$.
Indeed, evaluation splits the algebra into real factors and complex
factors for conjugate pairs. A complex factor contributes either the zero
form or one square of each sign. We compute traces in the power basis
of degrees below $\deg P_{\rm sf}$ and diagonalize by rational operations and sign
tests. If all diagonal entries vanish but an off-diagonal entry is
nonzero, the sum of the corresponding basis vectors gives a nonzero
diagonal pivot.

Take for $w$ all products with exponents $0,1,2$ of the original
polynomials and their derivatives through their degrees. The resulting
sign sums determine the number of roots with each sign vector, since the
matrix of this system is a tensor product of the invertible evaluation
matrix of $1,x,x^2$ at $-1,0,1$. At each root the first nonzero derivative
determines the signs immediately to either side. Thus we can test the
formula at the roots and on every interval between or beyond them. If
there are no real roots, evaluation at $z=0$ suffices. Repetition eliminates
all quantifiers, using negation for universal quantifiers and clearing
denominators according to their signs. In particular we can count the
distinct real roots of a rational polynomial and enumerate disjoint
rational isolating intervals until all roots are accounted for. We can
also specify algebraic endpoints by isolating intervals and quantifiers
and then eliminate those quantifiers. Applied to the rank conditions,
this gives the desired semialgebraic graph over $\mathbb Q$.
\end{proof}

\begin{lemma}\label{th:C9}
For every profile and integer $K\ge2$ one can construct two semialgebraic
sets $G_+,G_-$ over $\mathbb Q$ of finite volume in $\mathbb R^K$ such that
\begin{equation*}\tag{C7}\label{eq:C7}
 e^{-id\pi/4}R(i)=c_{n,K}\big(\operatorname{vol}G_+-\operatorname{vol}G_-\big),
 \qquad c_{n,K}>2^{-2K-4}.
\end{equation*}
\end{lemma}

\begin{proof}
We first compute the Jacobian of $y=\sqrt n B_t/A_t$. The ratio of
consecutive coefficients in the series for $A_t$ in Lemma~\ref{th:C8}
is $(l+1/2)^2/(l+1)^2$. Comparing coefficients gives
$(t(1-t)A_t')'=A_t/4$, and $B_t$ satisfies the same equation by
reflection. Thus
\[
 c_{\rm ell}\coloneqq t(1-t)(A_t'B_t-A_tB_t')
\]
is constant. At $t=1/2$ we obtain
$c_{\rm ell}=A_{1/2}A'_{1/2}/2>1/8$ from the first two series terms.
Since $A_0=\pi/2$ and $A_t\uparrow\infty$ as $t\uparrow1$ by the
integral formula, the ratio $B_t/A_t$ decreases from infinity to zero,
with
\[
 \left|\frac{\mathrm dy}{\mathrm dt}\right|=\frac{\sqrt n\,c_{\rm ell}}{t(1-t)A_t^2}.
\]

By~\eqref{eq:C5} and the definition of $\mathfrak{R}_v$ we have
\[
 e^{KL(y)}=2^{K/3}\pi^{-K}A_t^K[t(1-t)]^{K/6}
             \prod_{v\in S}\mathfrak{R}_v(t)^{K/(12|S|)}.
\]
The Jacobian contributes $A_t^{-2}$ and $(y+i)^d$ contributes
$A_t^{-d}(\sqrt n B_t+iA_t)^d$. Since $K=d+2$, all powers of $A_t$
outside this last binomial cancel. We represent each of the $d$ factors
of the binomial by a separate integral on $(0,1)$.

On the open cube $(t,x_1,\ldots,x_d)\in(0,1)^{d+1}$ omit the finitely
many $t$-slices excluded in Lemma~\ref{th:C8}. With $x=(x_1,\ldots,x_d)$,
define the positive weight and the signed integrand by
\begin{align*}
 V_{\rm vol}(t)&\coloneqq[t(1-t)]^{K/6-1}\prod_{v\in S}\mathfrak{R}_v(t)^{K/(12|S|)},\\
 U_{\rm vol}(t,x)&\coloneqq V_{\rm vol}(t)\Re\left[e^{-id\pi/4}\prod_{j=1}^d
       \big(\sqrt n\,\psi(1-t,x_j)+i\psi(t,x_j)\big)\right].
\end{align*}
For $d=0$ the product is one. Define $G_\pm$ by adjoining one real
coordinate $u$ with $0<u<\pm U_{\rm vol}(t,x)$, so the ambient dimension is
$d+2=K$. We specify rational powers of positive functions by polynomial
equations and positivity. The phase involves only $i$ and $\sqrt2$,
so splitting real and imaginary parts and eliminating quantifiers as in
Lemma~\ref{th:C8} gives descriptions over $\mathbb Q$.

Replacing each complex sum in the product by the sum of the two positive
magnitudes and dropping the phase and real part gives an integrable
majorant. Indeed, by the same substitution its integral is
$R(1)/c_{n,K}$, finite by Lemma~\ref{th:C1}, where
\[
 c_{n,K}\coloneqq\sqrt n\,c_{\rm ell}2^{K/3}\pi^{-K}>2^{-2K-4}
\]
because $c_{\rm ell}>1/8$ and $\pi<4$. This proves finiteness of both volumes
and justifies all integrations. Integrating first in $u$ gives the
positive and negative parts of $U_{\rm vol}$. Their difference integrates in the
$x_j$ to $V_{\rm vol}(t)\Re[e^{-id\pi/4}(\sqrt n B_t+iA_t)^d]$. As the rotated
period is real by~\eqref{eq:C1}, integration in $t$ proves~\eqref{eq:C7}.
\end{proof}

We now state the precise separation hypothesis for the decision test.
We use the following specialization of the third preprint version of
Goel~\cite[Definitions 1.1--1.2 and Theorem 1.3(1), pp.~5--6]{G}.
Fix a discrete format $\Phi_{\rm fmt}$ specifying the tuple length and, for each
real integral, the dimension, the combined number of polynomials describing
the domain and integrand, and their maximum total degree. Prescribe the
Boolean sign table, or maximize the bound over the finitely many such
tables. Fix also an effective monomial order $\prec$ given by a finite
integer weight matrix. The hypothesis is that there is a computable
positive integer $C_{\rm sep}=C_{\rm sep}(\Phi_{\rm fmt},\prec)$ with the following property. For a
tuple $\mathbf I$ of absolutely convergent integrals of this format over
semialgebraic domains with real algebraic data, write $\mathbf p$ for the tuple
of values. For every polynomial $\mathfrak P$ with algebraic coefficients,
\[
 \mathfrak P(\mathbf p)\ne0\quad\Longrightarrow\quad
 |\mathfrak P(\mathbf p)|\ge\exp\big(-B_{\rm sep}(\mathbf I,\mathfrak P)^{C_{\rm sep}}\big),
\]
where the joint size $B_{\rm sep}(\mathbf I,\mathfrak P)$ is the maximum of $2$, $\deg \mathfrak P$,
the degree of the common coefficient field, and the absolute logarithmic
Weil heights of the coefficients of the integral data and of $\mathfrak P$.
We need only two volumes and a linear polynomial.

\begin{lemma}\label{th:C10}
Assume the separation statement just given. For any profile $n$ and
integer $K\ge2$, the following test $T_{\rm real}(n,K)$ terminates and returns $1$
exactly when the real pair occurs.

Construct $G_\pm$ by Lemmas~\ref{th:C8}--\ref{th:C9}, clear positive
integer denominators in their descriptions, and take both integrands to
be $1/1$. Use the format $\Phi_{\rm fmt}$ of these descriptions, including the
numerators and denominators, and lexicographic order with identity weight
matrix. Let $C_{\rm sep}$ be the corresponding exponent and $H_0$ the maximum of
$2$ and the absolute values of all the integer coefficients. Put
\[
 Q_{\rm sep}\coloneqq 2K+4+2H_0^{C_{\rm sep}}.
\]
Compute an integer $a_0$ within $1$ of $2^{Q_{\rm sep}+3}e^{-id\pi/4}R(i)$ by
the rational enclosures in the proof. Return $1$ if $|a_0|\le2$ and $0$
otherwise.
\end{lemma}

\begin{proof}
By Lemma~\ref{th:C9} the two volumes are finite and the domains satisfy
the stated hypotheses. Both integrands are everywhere defined. In the
indeterminates $Z_1,Z_2$ corresponding to $\operatorname{vol}G_+$ and
$\operatorname{vol}G_-$, respectively, take the linear polynomial
\[
 \mathfrak P(Z_1,Z_2)\coloneqq Z_1-Z_2.
\]
Its coefficients are $\pm1$. The common coefficient field is $\mathbb Q$,
and $B_{\rm sep}(\mathbf I,\mathfrak P)\le H_0$ since the logarithmic height of an
integer $h_0$ is $\log\max(1,|h_0|)$.
By~\eqref{eq:C7}, if the rotated period is nonzero, its modulus exceeds
\[
 2^{-2K-4}\exp(-H_0^{C_{\rm sep}})>2^{-Q_{\rm sep}},
\]
where we used $\exp(1)<4$. Thus at a zero we have $|a_0|\le1$, whereas
otherwise $|a_0|>7$. Every admissible choice of $a_0$ gives the same
answer, with no equality decision at an enclosure endpoint.

It remains to construct such an integer using rational arithmetic.
Inversion gives
\[
 e^{-id\pi/4}R(i)=2\Re\int_1^\infty e^{-id\pi/4}e^{KL(y)}(y+i)^d\,\mathrm dy.
\]
For the eight profiles under consideration $a>.55$ by
Lemma~\ref{th:C3}. In fact $a\ge\pi/6$ in every profile, since
pairing $v$ with $n/v$ in $S$ gives mean at least $\sqrt n$.
On the positive axis all product corrections decrease the amplitude.
For $y\ge16$ we also have $\log(y+1)\le y/4$, so the integrand before
the factor two has modulus at most $e^{-Ky/4}$. Truncation at
$y_{\rm tr}\coloneqq4(Q_{\rm sep}+10)$ therefore has total error at most
$4e^{-y_{\rm tr}/2}<2^{-Q_{\rm sep}-8}$.

Divide $[1,y_{\rm tr}]$ into equal panels and multiply each width by a rational
interval enclosure of the real projection on the panel, including the
factor two. Double the number of panels until the sum has width less
than $2^{-Q_{\rm sep}-6}$. At refinement $j$ take the first $j$ terms of the
series for $L$ in Lemma~\ref{th:C3}, with uniform tail bound
$2\sum_{l>j}l2^{-l}$ since $b>1$ and $y\ge1$. Enclose the elementary
constants and exponential endpoint values to absolute error at most
$2^{-j}$. For example, use the alternating arctangent series for $\pi/4$,
bisection for square roots, and the Taylor series for the exponential
with a geometric tail once the absolute term ratio is at most $1/2$.
All finite algebraic interval operations can use exact rationals.

The widths of the integrand enclosures tend uniformly to zero. For any
fixed initial segment of the exponential series this follows from uniform
continuity as the panels shrink. The remaining terms are bounded by the
corresponding geometric majorant, with at most
$2^{-j}\sum_{l\le j}2l$ additional error from the endpoint evaluations.
For fixed $K,y_{\rm tr}$ the subsequent powers and exponential are continuous on
compact input ranges. The width of the sum therefore tends to zero, so
the stopping condition is reached. After adding the tail enclosure, take the nearest
integer to the midpoint multiplied by $2^{Q_{\rm sep}+3}$. The scaled
enclosure error plus the rounding error is less than one, as required.
\end{proof}

There is also a conditional decision procedure that avoids a size
estimate. Apply~\cite[Theorem 1.2, p.~6]{G} to the two unscaled volume
integrals of Lemma~\ref{th:C9} with the same lexicographic order. The
domain and convergence checks are identical. Under this theorem one can
compute the reduced Gr\"obner basis over $\overline{\mathbb Q}$ of the
ideal of all polynomial relations between the two volumes. The coefficients
are specified by minimal polynomials and isolating boxes. Divide
$\mathfrak P(Z_1,Z_2)=Z_1-Z_2$ by this basis and return $1$ exactly when
the remainder is zero. Division terminates because the leading monomials
decrease. A nonzero remainder in the ideal would have leading monomial
divisible by a basis leading monomial, contrary to reduction. Thus the
remainder vanishes exactly when the volumes agree, without any need to
separate their values numerically.

The elementary decisions and the exclusions below $K_{\rm cut}$ follow from
Lemmas~\ref{th:C1}--\ref{th:C2}, \ref{th:C4} and~\ref{th:C6}.
Lemma~\ref{th:C7} gives the sparsity bound independently of the separation
hypothesis. For the remaining weights Lemma~\ref{th:C10} gives a termination
proof rather than a numerical evaluation at the prescribed precision.
It applies directly to the period, even at equality in~\eqref{eq:C4}.

\begin{corollary}\label{th:C11}
Assume the separation statement in Lemma~\ref{th:C10}. For every profile
and every integer $K\ge2$ there is a terminating procedure to compute the
numbers of zeros in the open upper half-plane, in the open lower
half-plane and on the real axis.
\end{corollary}

\begin{proof}
Determine $e$ from Table~\ref{tab:1787}, using Lemma~\ref{th:C10} when
required. If $d=0$, return $(0,0,0)$. Otherwise enclose $a_{\rm cut}=A(\pi/2)$ to
arbitrarily small error using the moments of Lemma~\ref{th:B3}. The finite
recursion and all the arctangents have strictly positive denominators by
Lemma~\ref{th:B2}. Whenever an enclosure fails to establish positivity,
refine the moments and the arithmetic precision. At fixed degree these
finitely many continuous operations give enclosures converging to the
exact values.

If $e=0$, then $a_{\rm cut}$ is not an integer, so we stop as soon as its interval
contains no integer. If $e=1$, we stop when the interval contains just
one integer, necessarily $a_{\rm cut}$. Both rules terminate and determine the
floor and ceiling in~\eqref{eq:B5}. Thus we obtain the three counts
without deciding a boundary equality in the floor defining $J_{\rm rank}$
in~\eqref{eq:B9}. Independently of~\cite{G}, the exact formulas, the
elementary rules and the finite exclusions remain valid, and refinement
alone gives strict separation whenever $R(i)\ne0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:II} and~\ref{th:sparse}]
For $d\ge1$ Lemma~\ref{th:B2} gives $\lceil A(\pi/2)\rceil-1$ ranks
strictly before $\pi/2$ and $\lfloor A(\pi/2)\rfloor$ ranks at or before
it. By~\eqref{eq:B3} these counts are $\ell$ and $\ell+e$, respectively.
A rank at the cut occurs exactly when $R(i)=0$, and its two corresponding
zeros are the real endpoints $\pm1/\sqrt N$. Subtracting $2\ell+2e$
from $d$ counts all the upper zeros, including the singleton when $d$ is
odd. Lemma~\ref{th:C1} covers the smallest degrees.

The elementary entries in Table~\ref{tab:34} follow from
Lemmas~\ref{th:B6}--\ref{th:B8}, and the alternative integral and sign
formulas are those of Lemmas~\ref{th:B1} and~\ref{th:B5}. In the remaining
profiles Lemmas~\ref{th:C4} and~\ref{th:C6} exclude the real pair below
$K_{\rm cut}$, while Lemma~\ref{th:C7} bounds the number of candidates in each
stated interval. Only the general termination assertion uses
Corollary~\ref{th:C11}, under its stated hypothesis.
\end{proof}

\subsection{Certificate for the contour bounds and the sieve}\label{sec:C.6}

The calculation in Section~\ref{cert:2003} verifies all the strict
comparisons for the ten nonsquare profiles. We use the lower precision
for the contour bounds and finite quadratures of Lemmas~\ref{th:C3}
and~\ref{th:C4}, and the higher precision for the series coefficients
and arithmetic exclusions of Lemmas~\ref{th:C5} and~\ref{th:C6} in the
eight applicable profiles. We accept a proposed truncation length only
after checking its defining inequality by interval arithmetic.

\section{Exact locations for powers of the discriminant}\label{sec:D}

We prove Theorem~\ref{th:III} by two contour arguments, independently of the
interval estimates. On the upper semicircle we count crossings of the real
axis by a function obtained by integrating the Fourier series. On the lower
semicircle we translate the period by one and integrate along a curve of
constant phase. The two lower bounds for the number of zeros, together with
the two real zeros, account for the full degree.

\begin{restatement}
Let $m\ge1$ be an integer, and let $\Delta$ be the normalized cusp form of
weight twelve for $\mathrm{SL}_2(\mathbb Z)$. The full period polynomial
\[
 r_{\Delta^m}(z)\coloneqq\int_0^{i\infty}\Delta(\tau)^m(\tau-z)^{12m-2}\,\mathrm d\tau
\]
has degree $12m-2$ and only simple zeros. In the open right half-plane it has
$5m-1$ zeros on $z=e^{i\alpha}$ with $0<\alpha<\pi/2$ and $m-1$ zeros on
$z=e^{-i\alpha}$ with $0<\alpha<\pi/3$. The remaining zeros are the
reflections of these zeros under $z\mapsto-\bar z$ and the two points $1$
and $-1$. Thus the open upper and lower unit semicircles contain $10m-2$
and $2m-2$ zeros, respectively. The closed arc
$\{e^{i\theta}:4\pi/3\le\theta\le5\pi/3\}$ contains none.
\end{restatement}

Throughout the proof we write
\[
 g\coloneqq\Delta^m,\qquad K\coloneqq12m,\qquad h\coloneqq6m-1,\qquad
 d\coloneqq K-2=2h,\qquad \varpi{}\coloneqq2\pi.
\]
We use the product and transformation laws
\[
 \Delta(\tau)=q\prod_{n\ge1}(1-q^n)^{24},\qquad q\coloneqq e^{2\pi i\tau},
 \qquad \Delta(-1/\tau)=\tau^{12}\Delta(\tau),\qquad
 \Delta(\tau+1)=\Delta(\tau).
\]
Indeed, in the notation of \cite[(23.17.8)]{DLMF} the nome is
$e^{\pi i\tau}$, so that
$\eta(\tau)=e^{\pi i\tau/12}\prod_{n\ge1}(1-e^{2\pi in\tau})$.
For the inversion matrix the two diagonal entries are zero, the lower left
entry is $1$, and the Dedekind sum is empty. Hence by
\cite[(23.18.5)--(23.18.7)]{DLMF} we have
$\eta(-1/\tau)=(-i\tau)^{1/2}\eta(\tau)$. The twenty-fourth power has the
stated transformation laws under both generators and is normalized and
cuspidal by the product, so it is $\Delta$. The series of logarithms of the
factors in the tail converges absolutely. In particular, $\Delta$ has no
zeros in the upper half-plane, and $\Delta(iy)>0$ for $y>0$.

\subsection{Splitting the period}\label{sec:D.1}

For $|z|=1$ we can recover the full period by reflecting the part of
the integration path from $\tau_{\rm split}$ to infinity in the unit circle.
We use the moving point $\tau_{\rm split}=z$ on the upper arc and the fixed
cusp $\tau_{\rm split}=1$ on the lower arc.

\begin{lemma}\label{th:D1}
Set
\[
 R(v)\coloneqq\int_0^\infty g(iy)(y+v)^d\,\mathrm dy.
\]
Then $r_g(z)=-iR(iz)$ has degree $d$ and satisfies
\[
 r_g(-\bar z)=-\overline{r_g(z)},\qquad r_g(\pm1)=0,\qquad r_g(\pm i)\ne0.
\]
For $|z|=1$ and $\tau_{\rm split}$ on the open upper unit semicircle or at $1$, the
incomplete period $\mathfrak{I}_{\tau_{\rm split}}$ satisfies
\begin{equation*}\tag{D1}\label{eq:D1}
 z^{-h}r_g(z)=2\Re\bigl(z^{-h}\mathfrak{I}_{\tau_{\rm split}}(z)\bigr),\qquad
 \mathfrak{I}_{\tau_{\rm split}}(z)\coloneqq\int_{\tau_{\rm split}}^{i\infty}g(\tau)(\tau-z)^d\,\mathrm d\tau.
\end{equation*}
In particular, $\mathfrak{I}_1(z)=r_g(z-1)$.
\end{lemma}

\begin{proof}
All the moments converge by exponential decay at infinity and the identity
$g(iy)=y^{-K}g(i/y)$. Substitution of $\tau=iy$ gives
$r_g(z)=i^{d+1}R(iz)=-iR(iz)$. Every coefficient of $R$ is positive and real
by the binomial expansion, which proves the degree and reflection assertions.
Also $R(\pm1)>0$ because $d$ is even and $g(iy)>0$ for $y>0$.

For $|z|=1$, reflect a path from $\tau_{\rm split}$ to infinity by $\tau\mapsto1/\bar\tau$.
The reflected path runs from $\tau_{\rm split}$ to $0$. By inversion and the reality of the
Fourier coefficients,
\[
 g(1/\bar\tau)=\bar\tau^K\overline{g(\tau)},\qquad
 1/\bar\tau-z=-z(\bar\tau-\bar z)/\bar\tau.
\]
Since $K-d-2=0$ and $d$ is even, the differential on the reflected path is
$-z^d$ times the conjugate of the original differential. Reversing the
reflected path therefore gives
\[
 r_g(z)=\mathfrak{I}_{\tau_{\rm split}}(z)+z^d\overline{\mathfrak{I}_{\tau_{\rm split}}(z)}.
\]
Multiplication by $z^{-h}$ gives \eqref{eq:D1}.

To justify the path deformation at the cusps, take vertical rays at infinity.
In the coordinate $w=-1/(\tau-j)$ at $j=0,1$ the differential becomes
\[
 g(w)\bigl((j-z)w-1\bigr)^d\,\mathrm dw.
\]
Thus in each cusp coordinate the integral along a bounded horizontal segment
tends to zero as its height tends to infinity. At $0$ the reflection of a
vertical ray at infinity is vertical in the cusp coordinate. At $1$ the
approaches $1+it$ and $1/(1-it)$ correspond to $w=i/t$ and $w=1+i/t$,
respectively. We may therefore truncate the paths, join them by these
horizontal segments, and apply Cauchy's theorem before passing to the limit.

Translation by one gives $\mathfrak{I}_1(z)=r_g(z-1)$. In particular,
$\mathfrak{I}_1(1)=r_g(0)=-iR(0)$ is purely imaginary, so \eqref{eq:D1} gives $r_g(1)=0$.
Reflection across the imaginary axis now gives $r_g(-1)=0$.
\end{proof}

\subsection{Winding in the upper right quadrant}\label{sec:D.2}

On the upper arc we can integrate the Fourier series vertically from $z$.
As $z$ traverses the quadrant, its image under $z\mapsto e^{2\pi iz}$
makes one clockwise turn about the origin. The order of vanishing of the
integrated series at the origin then gives a lower bound for the number of
zeros on the arc.

\begin{lemma}\label{th:D2}
For each $m\ge1$, the polynomial $r_g$ has at least $5m-1$ distinct zeros on
$z=e^{i\alpha}$ with $0<\alpha<\pi/2$.
\end{lemma}

\begin{proof}
Write $g(\tau)=\sum_{n\ge m}a_n(\Delta^m)q^n$, where $a_m(\Delta^m)=1$, and define
\[
 \Phi(q)\coloneqq\sum_{n\ge m}\frac{a_n(\Delta^m)}{n^{d+1}}q^n.
\]
We first check absolute convergence up to $|q|=1$. The function
$(\Im\tau)^{K/2}|g(\tau)|$ is invariant under the modular group and bounded.
Indeed, choose a shortest nonzero vector $c\tau+d'$ of the lattice
$\mathbb Z\tau+\mathbb Z$. Its coefficients are relatively prime, so they
form the bottom row of a modular matrix. The image $\tau'$ has maximal
height in the orbit, since its height is $\Im\tau/|c\tau+d'|^2$.
After translation we have $|\Re\tau'|\le1/2$, and maximality of the height
under inversion implies $|\tau'|\ge1$. Thus $\Im\tau'\ge\sqrt3/2$.
Boundedness on this region follows from continuity and exponential decay.
Extracting the $n$th coefficient at height $1/n$ gives
$|a_n(\Delta^m)|\ll_m n^{K/2}$. Since $K/2-d-1=1-K/2\le-5$, we have
$\sum_{n\ge m}|a_n(\Delta^m)|/n^{d+1}<\infty$.

In particular, $\Phi$ is continuous on the closed disk. On writing
$\tau=z+it$, we may integrate term by term, since
$\int_0^\infty e^{-\varpi{}nt}t^d\,\mathrm dt=d!/(\varpi{}n)^{d+1}$. We obtain
\[
 \mathfrak{I}_z(z)=-i\frac{d!}{\varpi{}^{d+1}}\Phi(e^{2\pi iz})\qquad(\Im z>0).
\]
The same absolute convergence justifies the formula at $z=0$. For $z=iy$
with $y\ge0$, the integral divided by $-i$ is strictly positive, so
$\Phi(u)>0$ for $0<u\le1$.

For $0\le\alpha\le\pi/2$ put
\[
 \zeta_{\rm arc}(\alpha)\coloneqq\exp(i\varpi{} e^{i\alpha}),\qquad
 \Phi_{\rm rot}(\alpha)\coloneqq e^{-ih\alpha}\Phi(\zeta_{\rm arc}(\alpha)).
\]
By \eqref{eq:D1}, in the open quadrant the zeros of $r_g$ occur precisely
where $\Im \Phi_{\rm rot}=0$. We have $\Phi_{\rm rot}(0)>0$, while $\Phi_{\rm rot}(\pi/2)$ is nonzero and purely
imaginary because $h$ is odd.

For $0<\rho<1$ close the arc $\rho \zeta_{\rm arc}(\alpha)$ by the positive real segment
from $\rho e^{-\varpi{}}$ to $\rho$. The polar angle on the arc decreases strictly
from $2\pi$ to $0$, so the interior of the arc misses the segment and the
resulting simple loop has index $-1$ about zero. We can choose a sequence
$\rho\uparrow1$ for which $\Phi$ has no zeros on the loop. Indeed, the
segment is zero-free, and the polar angle determines at most one forbidden
$\rho$ for each of the countably many nonzero zeros of $\Phi$ in the disk.
The argument of $\Phi$ is constant on the segment. Since $\Phi$ vanishes
to order $m$ at zero, the argument principle gives
\begin{equation*}\tag{D2}\label{eq:D2}
 \Delta\arg\bigl(e^{-ih\alpha}\Phi(\rho \zeta_{\rm arc}(\alpha))\bigr)
 \le -2\pi m-h\pi/2=-(5m-1/2)\pi.
\end{equation*}

We must account for zeros on the limiting arc when passing to
$\rho=1$. The function $\Phi_{\rm rot}$ has only finitely many zeros, since it is
analytic in the interior and continuous and nonzero at the endpoints.
Let $\Delta_{\rm arg}$ denote the sum of the changes of continuous argument over all the
intervals complementary to its zeros, including the two end intervals.
If there are no zeros, take the change on the whole interval. The one-sided
limits of the arguments exist by local analytic factorization.

Suppose $\alpha_j$ is a zero of $\Phi_{\rm rot}$ of order $e_j$. Since
$\zeta_{\rm arc}'(\alpha)/\zeta_{\rm arc}(\alpha)=-\varpi{}e^{i\alpha}$, the equation
$\rho \zeta_{\rm arc}(s_j(\rho))=\zeta_{\rm arc}(\alpha_j)$ has a local solution
\[
 s_j(\rho)=\alpha_j-\frac{1-\rho}{\varpi{}}e^{-i\alpha_j}+O((1-\rho)^2).
\]
In particular $\Im s_j(\rho)>0$ for $\rho<1$ sufficiently close to $1$.
Factoring $\Phi$ at $\zeta_{\rm arc}(\alpha_j)$ and using local invertibility of $\zeta_{\rm arc}$, we
can write $e^{-ih\alpha}\Phi(\rho \zeta_{\rm arc}(\alpha))$ as
$(\alpha-s_j(\rho))^{e_j}$ times a nonvanishing factor holomorphic in
$\alpha$ and continuous in $\rho$. On a small fixed interval about
$\alpha_j$, the linear factor passes below the origin from left to right.
Its argument change tends to $+\pi$, whereas at $\rho=1$ its argument is
constant on either side of $\alpha_j$. The change for the nonvanishing
factor converges by uniform convergence. The same holds on the remaining
compact intervals, including those meeting the endpoints, by continuity
of $\Phi$ on the closed disk. Thus the left side of \eqref{eq:D2} tends to
$\Delta_{\rm arg}+\pi\sum_j e_j$.

Let $\nu$ count the distinct interior points where $\Im \Phi_{\rm rot}=0$. This number
is finite by Lemma~\ref{th:D1} and \eqref{eq:D1}. Subdividing at all
these points leaves $\Delta_{\rm arg}$ unchanged, since a continuous argument exists
locally at each nonzero real value. Each of the $\nu+1$ open intervals maps
into one of the two open half-planes bounded by the real axis. Its argument
change is therefore at least $-\pi$, and on the last interval it is at
least $-\pi/2$ because the terminal value is purely imaginary. Consequently
\[
 -(\nu+1/2)\pi\le \Delta_{\rm arg}\le \Delta_{\rm arg}+\pi\sum_j e_j\le -(5m-1/2)\pi,
\]
which gives $\nu\ge5m-1$.
\end{proof}

\subsection{A phase function for the translated lower arc}\label{sec:D.3}

On the lower arc we use $\mathfrak{I}_1(z)=-iR(i(z-1))$ in \eqref{eq:D1}.
For $z=e^{-i\alpha}$ with $0<\alpha<\pi/3$, write the translated point as
\[
 v\coloneqq i(z-1)=y_{\rm arc}-ix_{\rm arc},\qquad
 x_{\rm arc}\coloneqq1-\cos\alpha,\qquad y_{\rm arc}\coloneqq\sin\alpha.
\]
Put $y_{\diamond}\coloneqq\sqrt3/2$. Then $0<x_{\rm arc}<1/2$,
$0<y_{\rm arc}<y_{\diamond}$ and $x_{\rm arc}/y_{\rm arc}=\tan(\alpha/2)$.
In the right half-plane write $t=y+ix$ and set
\begin{align*}
 L_\Delta(t)&\coloneqq-\varpi{}t-24\sum_{n\ge1}\frac{\sigma_1(n)}n e^{-\varpi{}nt},
 &\sigma_1(n)&\coloneqq\sum_{j\mid n}j,\\
 \mathcal L_v(t)&\coloneqq L_\Delta(t)+12\log(t+v)
 =V(y,x)+iU(y,x).
\end{align*}
All logarithms of numbers in the right half-plane are principal.
Expanding the product gives $e^{L_\Delta(t)}=\Delta(it)$. Inversion gives
\[
 L_\Delta(t)=L_\Delta(1/t)-12\log t,
\]
with no additive ambiguity, since the two sides agree on the positive real
axis. In the integral for $R(v)$ the differential is now
$e^{m\mathcal L_v(t)}\,\mathrm dt/(t+v)^2$. We seek a path on which $U$ is constant.

The point $(x_{\rm arc},y_{\rm arc})$ lies on the circle
$(1-x)^2+y^2=1$. We work in the region above the corresponding arc,
\[
 0<x\le x_{\rm arc},\qquad y\ge\varphi(x)\coloneqq\sqrt{2x-x^2}.
\]
Write $\xi_0\coloneqq\Re(1/t)=y/(y^2+x^2)>0$. On the lower boundary
$y^2+x^2=2x$, so $1/t=\xi_0-i/2$.
All the exponential terms in $L_\Delta(1/t)$ are real there, whence
$\Im L_\Delta(1/t)=\pi$. Moreover,
\[
 1+v/t=1-x_{\rm arc}/2+y_{\rm arc}\xi_0-i(y_{\rm arc}/2+x_{\rm arc}\xi_0).
\]
The ratio $(y_{\rm arc}/2+x_{\rm arc}\xi_0)/(1-x_{\rm arc}/2+y_{\rm arc}\xi_0)$ equals $x_{\rm arc}/y_{\rm arc}$ because $y_{\rm arc}^2=2x_{\rm arc}-x_{\rm arc}^2$.
Thus $\arg(1+v/t)=-\alpha/2$, which equals the actual difference
$\arg(t+v)-\arg t$ since that difference lies in $(-\pi,0)$.
By inversion on this boundary and the Fourier series at infinity,
\begin{equation*}\tag{D3}\label{eq:D3}
 U(\varphi(x),x)=P_\alpha\coloneqq\pi-6\alpha,\qquad
 \lim_{y\to\infty}U(y,x)=-\varpi{}x.
\end{equation*}
The convergence at infinity is uniform for $0\le x\le x_{\rm arc}$.

To study the variation of $U$ between these boundaries, write
\[
 \mathcal K(y,x)\coloneqq-\Im L_\Delta'(y+ix),\qquad
 \mathcal D_v(y,x)\coloneqq(y+y_{\rm arc})^2+(x_{\rm arc}-x)^2.
\]
Differentiation gives
\begin{equation*}\tag{D4}\label{eq:D4}
 U_y=\frac{12(x_{\rm arc}-x)}{\mathcal D_v(y,x)}-\mathcal K(y,x),\qquad
 U_x=\Re L_\Delta'(y+ix)+\frac{12(y+y_{\rm arc})}{\mathcal D_v(y,x)}.
\end{equation*}
We shall use $3.14<\pi<3.15$ and the elementary estimates
\[
 e^{3.45}>31,\qquad e^{5.4}>200,\qquad e^{5.5}<250,\qquad e^{10}>20000.
\]
For the bounds on $\pi$, the tangent addition formula gives
$\pi/4=4\arctan(1/5)-\arctan(1/239)$. In each alternating series we
retain terms through degree five and bound the error by the next term.
For the exponential estimates we use the Taylor polynomial
$P_{\exp,30}(u)\coloneqq\sum_{j=0}^{30}u^j/j!$. Rational arithmetic gives
\[
 \begin{gathered}
 P_{\exp,30}(3.45)>31,\qquad P_{\exp,30}(5.4)>200,\qquad P_{\exp,30}(10)>20000,\\
 P_{\exp,30}(5.5)+\frac{5.5^{31}}{31!(1-5.5/32)}<250.
 \end{gathered}
\]
In the last inequality the ratio of successive terms in the omitted tail is
at most $5.5/32$.

\begin{lemma}\label{th:D3}
For $0<x<1/2$ and $y\ge\varphi(x)$ we have
\[
 \mathcal K(y,x)>0,\qquad \partial_y\bigl(y^2\mathcal K(y,x)\bigr)<0.
\]
\end{lemma}

\begin{proof}
For $y\ge0.55$ the first Fourier term suffices to determine both signs.
Put $\xi_{\Delta}\coloneqq \varpi{}y>3.45$ and $q_0\coloneqq e^{-\xi_{\Delta}}<1/31$. Then
\[
 \mathcal K(y,x)=24\varpi{}\sum_{n\ge1}\sigma_1(n)q_0^n\sin(\varpi{}nx).
\]
In the corresponding series for $-\partial_y(y^2\mathcal K)$ the $n$th
term has the additional factor $y(\xi_{\Delta}n-2)$. The sine addition formula gives
$|\sin(nu)|\le n\sin u$ for $0<u<\pi$. Hence for either series the ratio
of the absolute tail to the positive first term is at most
\[
 \sum_{n\ge2}n\sigma_1(n)\frac{\xi_{\Delta}n-2}{\xi_{\Delta}-2}q_0^{n-1}
 \le \frac{6\cdot3.4}{31}+\frac{2.4\cdot3^4}{31^2(1-(4/3)^4/31)}<1.
\]
Indeed, $(\xi_{\Delta}n-2)/(\xi_{\Delta}-2)$ is at most $3.4$ for $n=2$ and at most $2.4n$
in general. We used $\sigma_1(2)=3$ for the first term of the tail and
$\sigma_1(n)\le n^2$ thereafter, with successive ratios in the majorant
bounded by $(4/3)^4/31$ from $n=3$ onwards.

For $y\le0.55$ we instead use the Fourier series at $1/t$. Put
$\lambda_{\rm arc}\coloneqq x/y$. Since $y^2\ge2x-x^2$ and
$x<1/2$, we have $x\le1-\sqrt{1-y^2}$, so
\[
 0<\lambda_{\rm arc}\le\frac{y}{1+\sqrt{1-y^2}}<0.3,\qquad
 \xi_0=\frac1{y(1+\lambda_{\rm arc}^2)}>1.6.
\]
Write
\[
 E_\Delta(w)\coloneqq L_\Delta'(w)+\varpi{}=24\varpi{}\sum_{n\ge1}\sigma_1(n)e^{-\varpi{}nw}.
\]
Differentiating the inversion identity yields
\[
 y^2\mathcal K=\frac{2\varpi{}xy^3}{(y^2+x^2)^2}-\frac{12xy^2}{y^2+x^2}
 +\Im\left(\frac{y^2}{t^2}E_\Delta(1/t)\right).
\]
At fixed $x$, the contribution of the first two terms to
$y\partial_y(y^2\mathcal K)$ is
\[
 -\frac{2\varpi{}\lambda_{\rm arc}(1-3\lambda_{\rm arc}^2)}{(1+\lambda_{\rm arc}^2)^3}-\frac{24x^3y^2}{(y^2+x^2)^2}<-6\lambda_{\rm arc}.
\]
For the last term we must bound the imaginary part of
\[
 2\frac{y^2}{t^2}(1-y/t)E_\Delta(1/t)-\frac{y^3}{t^4}E_\Delta'(1/t).
\]
We have $|1-y/t|\le \lambda_{\rm arc}$ and $|y^3/t^4|\le \xi_0$. Since
$\arg t=\arctan \lambda_{\rm arc}$ and $1/t=\xi_0(1-i\lambda_{\rm arc})$, we also have
\[
 |\Im(y^3/t^4)|\le4\lambda_{\rm arc}\xi_0,\qquad
 |\Im e^{-\varpi{}n/t}|\le \varpi{}n\xi_0\lambda_{\rm arc} e^{-\varpi{}n\xi_0}.
\]
Thus the absolute value of the imaginary part is at most
\[
 24\varpi{}\lambda_{\rm arc}\sum_{n\ge1}\sigma_1(n)e^{-\varpi{}n\xi_0}
 \bigl(2+4\varpi{}n\xi_0+(\varpi{}n\xi_0)^2\bigr)<3\lambda_{\rm arc}.
\]
To check the last inequality, use $\sigma_1(n)\le n^2$ and
$\sum_{n\ge1} n^4e^{-\varpi{}n\xi_0}\le2e^{-\varpi{}\xi_0}$, since the successive ratios
are at most $16/20000$. Each $\xi_0^j e^{-\varpi{}\xi_0}$ for $0\le j\le2$ decreases
on $\xi_0\ge1.6$. The coefficient of $\lambda_{\rm arc}$ is consequently at most
\[
 \frac{2\cdot152}{20000}\bigl(2+4\cdot6.3\cdot1.6+(6.3\cdot1.6)^2\bigr)<3.
\]
Combining the two contributions gives the strict derivative inequality
also for $y\le0.55$. For each fixed $x$, the strictly decreasing function
$y^2\mathcal K(y,x)$ tends to zero at infinity and hence is positive.
\end{proof}

\begin{lemma}\label{th:D4}
Fix $0<\alpha<\pi/3$. For each $y\ge y_{\diamond}$, as $x$ increases from $0$ to $x_{\rm arc}$,
$U_y(y,x)$ changes sign exactly once, from positive to negative at a point
$x_0(y)\in(0,x_{\rm arc})$. Moreover, $U_x(y_{\diamond},x)>0$ for $0\le x\le x_{\rm arc}$.
\end{lemma}

\begin{proof}
We compare the two terms of $U_y$ in \eqref{eq:D4} as functions of $x$.
For $y\ge y_{\diamond}$ we have $q_0=e^{-\varpi{}y}<1/200$, so
\[
 \sum_{n\ge2}n^5q_0^{n-1}\le\frac{32/200}{1-(3/2)^5/200}<1/5.
\]
By the sine estimate in the proof of Lemma~\ref{th:D3}, this bounds the
relative tails of both $\mathcal K$ and $-\mathcal K_{xx}$, since two
$x$-derivatives introduce a factor $-\varpi{}^2n^2$. Thus for $0<x<x_{\rm arc}$,
\[
 -\frac{\mathcal K_{xx}}{\mathcal K}
 \ge \varpi{}^2\frac{1-1/5}{1+1/5}>8.
\]
For $\mathcal G(y,x)\coloneqq12(x_{\rm arc}-x)/\mathcal D_v(y,x)$ we have
\[
 -\frac{\mathcal G_{xx}}{\mathcal G}=\frac{6(y+y_{\rm arc})^2-2(x_{\rm arc}-x)^2}{\mathcal D_v(y,x)^2}
 \le\frac6{y_{\diamond}^2}=8.
\]
Consequently $(\mathcal K_x\mathcal G-\mathcal K\mathcal G_x)_x=\mathcal K_{xx}\mathcal G-\mathcal K\mathcal G_{xx}<0$.
At $x=x_{\rm arc}$ the quantity $\mathcal K_x\mathcal G-\mathcal K\mathcal G_x$ is positive, because
$\mathcal G(y,x_{\rm arc})=0$, $\mathcal G_x(y,x_{\rm arc})<0$, and $\mathcal K(y,x_{\rm arc})>0$. It is therefore
positive throughout the interval. Hence $\mathcal K/\mathcal G$ increases strictly
from zero to infinity, and $U_y=\mathcal G-\mathcal K$ has the stated sign change.

For the estimate on $U_x$ we compare $L_\Delta'$ at $y_{\diamond}+ix$ with its value
at $t_{\diamond}\coloneqq y_{\diamond}+i/2$. Since $1/t_{\diamond}=t_{\diamond}-i$ and $L_\Delta'$ is
$i$-periodic, differentiation of inversion gives
\[
 L_\Delta'(t_{\diamond})=-\frac{12t_{\diamond}}{1+t_{\diamond}^2}=-\frac{12}{\sqrt3}.
\]
Put $u\coloneqq1/2-x>0$ and $q_{\diamond}\coloneqq e^{-\varpi{}y_{\diamond}}\in(1/250,1/200)$,
where we used $5.4<\varpi{}y_{\diamond}<5.5$. In the Fourier series for the difference of
the real parts, the $n$th cosine difference is
$(-1)^n(\cos(n\varpi{}u)-1)$. By $|1-\cos(n\varpi{}u)|\le n^2(1-\cos(\varpi{}u))$ and the
same tail bound as before,
\[
 \Re L_\Delta'(y_{\diamond}+ix)-L_\Delta'(t_{\diamond})
 \ge24\varpi{}q_{\diamond}(1-1/5)(1-\cos(\varpi{}u))>3u^2.
\]
Here $1-\cos(\varpi{}u)=2\sin^2(\pi u)\ge8u^2$ by concavity of sine for
$0\le\pi u\le\pi/2$. The function $C/(C^2+w^2)$ decreases in each
variable for $C>w\ge0$. Since $y_{\diamond}+y_{\rm arc}\le\sqrt3$ and
$0\le x_{\rm arc}-x\le u\le1/2<y_{\diamond}$, it follows that
\[
 \frac{12(y_{\diamond}+y_{\rm arc})}{\mathcal D_v(y_{\diamond},x)}\ge\frac{12\sqrt3}{3+u^2}
 \ge\frac{12}{\sqrt3}-\frac4{\sqrt3}u^2.
\]
Adding the estimates in \eqref{eq:D4} gives
$U_x(y_{\diamond},x)>(3-4/\sqrt3)u^2>0$.
\end{proof}

\subsection{The two ordered branches}\label{sec:D.4}

We choose the phase by minimizing $U$ in $y$ and then maximizing the minimum
in $x$. At the resulting stationary point two branches of the same level
curve meet. Their order in both coordinates will allow us to bound the
argument of the integral by pairing points with equal values of $V$.

\begin{lemma}\label{th:D5}
For $0<\alpha<\pi/3$ there are a phase $p_{\rm tr}=p_{\rm tr}(\alpha)$ and a stationary point
$t_s=y_s+ix_s$ of $\mathcal L_v$, depending continuously on $\alpha$, such that
\begin{equation*}\tag{D5}\label{eq:D5}
 -\varpi{}x_{\rm arc}<p_{\rm tr}<\min(-\varpi{}x_s,P_\alpha),\qquad 0<x_s<x_\infty\coloneqq-p_{\rm tr}/\varpi{}<x_{\rm arc}.
\end{equation*}
In $y\ge\varphi(x)$ there is a contour of constant phase $U=p_{\rm tr}$ from $0$ through
$t_s$ to infinity, parametrized by increasing $x$ from $0$ to $x_\infty$.
On the first branch $y<y_s$ and $V$ increases strictly from $-\infty$ to
$V_s\coloneqq V(y_s,x_s)$. On the second branch $y>y_s$ and $V$ decreases
strictly from $V_s$ to $-\infty$.
\end{lemma}

\begin{proof}
For fixed $0<x<x_{\rm arc}$, the product $\mathcal D_v(y,x)\mathcal K(y,x)$ has strictly
negative $y$-derivative on $y\ge\varphi(x)$ and tends to zero at infinity.
Indeed, by Lemma~\ref{th:D3} the factor $y^2\mathcal K$ is positive with
strictly negative derivative, and the other factor
\[
 \frac{\mathcal D_v(y,x)}{y^2}=1+\frac{2y_{\rm arc}}{y}+\frac{y_{\rm arc}^2+(x_{\rm arc}-x)^2}{y^2}
\]
is positive and decreasing. Thus by \eqref{eq:D4},
$\mathcal D_v U_y=12(x_{\rm arc}-x)-\mathcal D_v\mathcal K$ increases to $12(x_{\rm arc}-x)>0$.
In the interior either $U_y$ is positive throughout or it changes sign
once from negative to positive. At any zero of $U_y$ we have
$\mathcal D_v U_{yy}=\partial_y(\mathcal D_v U_y)>0$.

Let $x_{\diamond}\coloneqq x_0(y_{\diamond})$ be the point where
$U_y(y_{\diamond},x)$ changes sign in Lemma~\ref{th:D4}.
For $x_{\diamond}\le x<x_{\rm arc}$ we have
$U_y(y_{\diamond},x)\le0$, so $U(\cdot,x)$ has a unique minimum at some
$y_*(x)\ge y_{\diamond}$, with $y_*(x_{\diamond})=y_{\diamond}$. The function $y_*$ is smooth by the
implicit function theorem and $U_{yy}>0$ at the minimum. It is also
strictly increasing. Indeed, if $x<x'<x_{\rm arc}$, then $x=x_0(y_*(x))$, so
Lemma~\ref{th:D4} gives $U_y(y_*(x),x')<0$ and hence $y_*(x')>y_*(x)$.
As $x\uparrow x_{\rm arc}$ we have $y_*(x)\to\infty$, since a finite limit $y$ would
give $\mathcal K(y,x_{\rm arc})=0$ by \eqref{eq:D4}, contrary to Lemma~\ref{th:D3}.

The minimum $U_{\min}(x)\coloneqq U(y_*(x),x)$ is strictly concave. In fact,
differentiating $U_y(y_*(x),x)=0$ gives $y_*'=-U_{xy}/U_{yy}$, so by
harmonicity of $U$ we have, on this graph,
\[
 U_{\min}'=U_x,\qquad U_{\min}''=U_{xx}-\frac{U_{xy}^2}{U_{yy}}
 =-U_{yy}-\frac{U_{xy}^2}{U_{yy}}<0.
\]
By Lemma~\ref{th:D4}, $U_{\min}'(x_{\diamond})>0$, whereas $U_{\min}'(x_{\rm arc}-)=-\varpi{}$ by \eqref{eq:D4}
and the Fourier series. Thus $U_{\min}$ has a unique maximum at an interior point
$x_s$. Put $y_s\coloneqq y_*(x_s)$ and $p_{\rm tr}\coloneqq U_{\min}(x_s)$. Both partial
derivatives of $U$ vanish at $(y_s,x_s)$, so $\mathcal L_v'(t_s)=0$. The implicit
function theorem applies first to $U_y=0$ since $U_{yy}>0$, and then to
$U_{\min}'=0$ since $U_{\min}''<0$. Uniqueness makes these local choices of $t_s$ and $p_{\rm tr}$
continuous throughout $0<\alpha<\pi/3$.

By the uniform limit in \eqref{eq:D3}, $p_{\rm tr}>U_{\min}(x_{\rm arc}-)=-\varpi{}x_{\rm arc}$. At $x=x_s$ the
phase increases strictly from its minimum to the limit $-\varpi{}x_s$, so
$p_{\rm tr}<-\varpi{}x_s$. We also have
\[
 p_{\rm tr}<U(y_{\diamond},x_s)<U(y_{\diamond},x_{\rm arc})<P_\alpha.
\]
The first inequality follows from $y_s>y_{\diamond}$, the second from
Lemma~\ref{th:D4}, and the third from $\varphi(x_{\rm arc})=y_{\rm arc}<y_{\diamond}$ and
$U_y(y,x_{\rm arc})=-\mathcal K(y,x_{\rm arc})<0$. This proves \eqref{eq:D5}.

For $0<x<x_s$ we choose the solution $y_-(x)$ of $U(y,x)=p_{\rm tr}$ on the
decreasing part of $U(\cdot,x)$. To see that it exists, start at the
boundary value $P_\alpha>p_{\rm tr}$. If $x\le x_{\diamond}$, Lemma~\ref{th:D4} gives
$U(y_{\diamond},x)\le U(y_{\diamond},x_{\diamond})=U_{\min}(x_{\diamond})<p_{\rm tr}$, so $y_-(x)<y_{\diamond}$. If $x_{\diamond}<x<x_s$, then $U_{\min}(x)<p_{\rm tr}$,
so $y_-(x)<y_*(x)<y_s$. In each case the solution on the decreasing part
is unique. As $x\downarrow0$ we have $y_-(x)\to0$, for any positive
subsequential limit $y\le y_{\diamond}$ would satisfy
\[
 p_{\rm tr}=U(y,0)=-12\arctan\!\left(\frac{x_{\rm arc}}{y+y_{\rm arc}}\right)\le U(y_{\diamond},0)<p_{\rm tr}.
\]

For $x_s<x<x_\infty$ we have $U_{\min}(x)<p_{\rm tr}<-\varpi{}x$. There is now a unique solution
$y_+(x)>y_*(x)>y_s$ on the increasing part. As $x\uparrow x_\infty$,
$y_+(x)\to\infty$, since at $x_\infty$ the increasing part tends to $p_{\rm tr}$
without attaining it at any finite $y$. As $x\to x_s$ both branches tend
to $y_s$. Indeed, every finite subsequential limit must be the unique
minimum at $x_s$, and uniform convergence in \eqref{eq:D3} excludes escape
to infinity because $-\varpi{}x_s>p_{\rm tr}$.

Both branches are smooth away from $t_s$ because $U_y\ne0$. At $t_s$ we
have $\mathcal L_v''(t_s)\ne0$, since $\Im \mathcal L_v''(t_s)=U_{yy}(y_s,x_s)>0$. Taking a
holomorphic square root of the nonvanishing factor in
$(\mathcal L_v(t)-\mathcal L_v(t_s))/(t-t_s)^2$, we obtain a local conformal coordinate in which
$\mathcal L_v-\mathcal L_v(t_s)$ is a square. The level arcs are therefore rectifiable near the
join. Along either open branch we have $\mathrm dy/\mathrm dx=-U_x/U_y$, so the
Cauchy--Riemann equations give
\[
 \frac{\mathrm dV}{\mathrm dx}=V_x-V_y\frac{U_x}{U_y}=-\frac{U_x^2+U_y^2}{U_y}.
\]
Thus $V$ increases on the first branch and decreases on the second.
At infinity the Fourier series gives $V\to-\infty$. Near zero we have
$x=O(y^2)$ by $y\ge\varphi(x)$, so $\Re(1/t)\sim1/y$. In the inversion
formula the term $-\varpi{}\Re(1/t)$ dominates the logarithmic terms, and again
$V\to-\infty$.
\end{proof}

\begin{lemma}\label{th:D6}
For $0<\alpha<\pi/3$ and every integer $m\ge1$ we have $R(v)\ne0$. The
principal argument after rotation satisfies
\begin{equation*}\tag{D6}\label{eq:D6}
 0<\beta_\Delta(\alpha)\coloneqq\arg\bigl(e^{-imp_{\rm tr}}R(v)\bigr)<\pi/2+\alpha.
\end{equation*}
\end{lemma}

\begin{proof}
The differential $e^{m\mathcal L_v(t)}\,\mathrm dt/(t+v)^2$ defining $R(v)$ is holomorphic
throughout $\Re t>0$. To deform the positive real axis to the contour of
Lemma~\ref{th:D5}, truncate both branches at $V=-T_{\rm br}$ for large $T_{\rm br}$. Join
each endpoint $y+ix$ to $y$ along the segment $y+ix'$ with $0\le x'\le x$.
At the large endpoint the integral over this segment is $o(1)$ by
exponential decay and boundedness of $x$. At the small endpoint we have
$x'\le x=O(y^2)$, so $\Re(1/(y+ix'))\ge1/(2y)$ for all sufficiently small
$y$. By inversion the integrand is then bounded by a constant times
$y^{-12m}e^{-\pi m/y}$. Both connecting integrals tend to zero, so Cauchy's
theorem on the truncated paths justifies the deformation in the limit.

For $u<V_s$ let $t_-(u)$ and $t_+(u)$ denote the points with $V=u$ on the
first and second branches, respectively. Put $w(t)\coloneqq1/(t+v)$.
Since $U=p_{\rm tr}$ and $\mathrm dt/(t+v)^2=-\mathrm dw$, integration by parts on the two
truncated branches gives, on letting $T_{\rm br}\to\infty$,
\begin{equation*}\tag{D7}\label{eq:D7}
 e^{-imp_{\rm tr}}R(v)=m\int_{-\infty}^{V_s}e^{mu}
 \bigl(w(t_-(u))-w(t_+(u))\bigr)\,\mathrm du.
\end{equation*}
Indeed, the two boundary terms at $t_s$ cancel, and $u$ decreases on the
second branch, accounting for the minus sign. The bound $|w|\le1/y_{\rm arc}$
gives both the vanishing of the terms at $u=-T_{\rm br}$ and absolute convergence
on the right of \eqref{eq:D7}, without a length estimate at either cusp.

The difference in \eqref{eq:D7} equals
\[
 \frac{t_+(u)-t_-(u)}{(t_-(u)+v)(t_+(u)+v)}.
\]
Both the real and imaginary parts of the numerator are strictly positive
by Lemma~\ref{th:D5}. Each denominator factor has argument in
$(-\alpha/2,0)$, since $0<x<x_{\rm arc}$, $y>0$, and
$(x_{\rm arc}-x)/(y+y_{\rm arc})<x_{\rm arc}/y_{\rm arc}=\tan(\alpha/2)$. The difference thus has argument in
$(0,\pi/2+\alpha)$, an interval of width less than $\pi$. Equivalently,
for this difference $\zeta$ we have $\Im\zeta>0$ and
$\Im(e^{-i(\pi/2+\alpha)}\zeta)<0$. Both strict inequalities persist
under integration with the positive weight $me^{mu}$, proving nonvanishing
and \eqref{eq:D6}.
\end{proof}

\subsection{Counting and endpoints}\label{sec:D.5}

The phase bounds at the two ends of the lower arc suffice to count zeros
there. We need only continuity of the phase, not monotonicity.

\begin{lemma}\label{th:D7}
For every integer $m\ge1$, the polynomial $r_g$ has at least $m-1$ distinct
zeros on $z=e^{-i\alpha}$ with $0<\alpha<\pi/3$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{th:D5} and \ref{th:D6}, the rotated value $e^{-imp_{\rm tr}}R(v)$
varies continuously in the open upper half-plane. Thus its principal
argument $\beta_\Delta$ in \eqref{eq:D6} is continuous. Taking $\tau_{\rm split}=1$ in
\eqref{eq:D1} and using $\mathfrak{I}_1(z)=r_g(z-1)=-iR(v)$ gives
\[
 z^{-h}r_g(z)=2|R(v)|\sin\bigl(h\alpha+mp_{\rm tr}(\alpha)+\beta_\Delta(\alpha)\bigr).
\]
As $\alpha\downarrow0$ we have $-\varpi{}x_{\rm arc}<p_{\rm tr}<0$ by \eqref{eq:D5}, so $p_{\rm tr}\to0$.
Also $R(v)\to R(0)>0$, whence $\beta_\Delta\to0$. At the other endpoint both
bounds in $-\varpi{}x_{\rm arc}<p_{\rm tr}<\pi-6\alpha$ tend to $-\pi$ as $\alpha\uparrow\pi/3$.
Since $\beta_\Delta>0$, the lower limit of the phase in the sine is at least
\[
 h\pi/3-m\pi=(m-1/3)\pi>(m-1)\pi.
\]
By continuity the phase attains each value $j\pi$, $1\le j\le m-1$, at
an interior point. These points are distinct since the values are distinct.
For $m=1$ the list is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:III}]
By Lemma~\ref{th:D1} the reflections across the imaginary axis of the zeros
in Lemmas~\ref{th:D2} and \ref{th:D7} are also zeros. The four open arcs
are disjoint, and $\pm1$ are two further zeros. Thus we have at least
\[
 2(5m-1)+2(m-1)+2=12m-2=d
\]
distinct zeros. Since $\deg r_g=d$ by Lemma~\ref{th:D1}, equality holds in
every count and every zero is simple, including both real zeros. In
particular there are no zeros off the unit circle, at $\pm i$, or on the
closed lower arc from $-e^{i\pi/3}$ through $-i$ to $e^{-i\pi/3}$.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dilations}]
Let $f$ be a base of
level $N$ in profile $1$ and let $K$ be the weight of $f^m$. All its eta
arguments have multiplier $1$ after division by $\sqrt N$. Thus for
$12\mid K$ we have
\[
 f(\tau)^m=\eta(\sqrt N\tau)^{2K}=\Delta(\sqrt N\tau)^{K/12}.
\]
Substituting $u=\sqrt N\tau$ gives
\[
 r_{f^m}(z)=N^{-(K-1)/2}r_{\Delta^{K/12}}(\sqrt N z).
\]
The radius becomes $N^{-1/2}$, while the angles and multiplicities are
unchanged.
\end{proof}

For comparison with the numerical examples, we express the counts for
$g=\Delta^m$ in terms of a real polynomial of degree $h$. Splitting each
moment at $1$ and inverting on $(0,1)$ gives
\[
 C_j\coloneqq[X^j]R(X)=\binom{2h}{j}\int_1^\infty
 g(iy)\bigl(y^j+y^{2h-j}\bigr)\,\mathrm dy=C_{2h-j}.
\]
Thus $[z^0]r_g=-iC_0$ and $[z^{2h}]r_g=iC_0$, since $h$ is odd. Define
$S_0(T)\coloneqq2$, $S_1(T)\coloneqq T$, and
$S_{j+1}(T)\coloneqq TS_j(T)-S_{j-1}(T)$ for $j\ge1$. By induction,
$S_j(X+X^{-1})=X^j+X^{-j}$. Pairing reciprocal terms gives
\[
 R(X)=X^h\mathcal Q(X+X^{-1})\quad(X\ne0),\qquad
 \mathcal Q(T)\coloneqq C_h+\sum_{j=1}^h C_{h+j}S_j(T).
\]
For $X=iz$ on the unit circle, $T=X+X^{-1}=-2\Im z$. Each reflected
pair therefore corresponds to a single $T$, with the two preimages
\[
 z=\pm\frac{\sqrt{4-T^2}}2-\frac{iT}2.
\]
The upper pairs give $5m-1$ distinct roots of $\mathcal Q$ in $(-2,0)$, the real
pair gives a root at $0$, and the lower pairs give $m-1$ distinct roots
in $(0,\sqrt3)$. These are $h$ distinct roots of a polynomial of degree
$h$, so all are simple and none of $-2$, $2$, or $\sqrt3$ is a root.

\section{Examples and finite surveys of products and quotients}\label{sec:E}

We compute the full period polynomials of the first ten powers of the
modular discriminant and compare their zeros with those of higher-level
examples. For a form $f$ of weight $k$ and level $N$, we take the ordinary
power $g=f^m$, not a symmetric power. We put $K\coloneqq km$ and, for
$K\ge2$, use the integral normalization
\[
 r_g(z)=\int_0^{i\infty}g(\tau)(\tau-z)^d\,\mathrm d\tau,
 \qquad d\coloneqq K-2.
\]
Thus the displayed polynomials retain both parity parts and their original
leading coefficients. We use $X=i\sqrt N z$ for the calculations, but plot
and count zeros in the $z$-plane. In the tables $(\mathrm U,\mathrm L,\mathrm R)$ denotes
the numbers of zeros on the open upper semicircle, on the open lower
semicircle and on the real axis, respectively, for the circle
$|z|=1/\sqrt N$.

The distinction between the two coordinates is especially useful for
certifying the counts. On $|X|=1$ the trace is
\[
 T=X+X^{-1}=2\Re X=-2\sqrt N\Im z.
\]
A negative trace therefore corresponds to an upper zero. We use numerical
roots to propose intervals for the traces, then prove the existence and
uniqueness of a trace in each interval by real sign tests and a degree
count.

\subsection{Published examples and powers of the discriminant}\label{sec:E.1}

Jin, Ma, Ono and Soundararajan give two examples at $m=1$
\cite[p.~2603, Examples 1--2; integral (1.2), completed-value expansion (1.3) in arXiv:1601.03114v3]{JMOS}.
They display the degree-ten polynomial for $\Delta$ and state that its
zeros lie on the unit circle, without listing their coordinates. For the
form $f_{4,8}\coloneqq\eta(2\tau)^4\eta(4\tau)^4$ of weight four and level eight,
they give both the polynomial and its two zeros:
\[
 \begin{aligned}
 r_{f_{4,8}}(z)&\approx 0.0564205361\,i z^2+0.0349573870\,z-0.00705256701815496\,i,\\
 z&\approx\pm0.17037672+0.30979311\,i.
 \end{aligned}
\]
For the distinction between these newform examples and ordinary powers
with $m>1$, see the discussion of the first Fourier coefficient in the
Introduction.

For $\Delta=\eta^{24}$ we obtain the following first two polynomials.
We group terms of complementary degrees, retaining their complex phases,
and take the approximations coefficientwise:
\[
\begin{aligned}
r_\Delta(z)\approx{}&-0.00595896498958\,i(1-z^{10})+0.0370771046495(z+z^9)\\
&+0.114379022439\,i(z^2-z^8)-0.231731904059(z^3+z^7)\\
&-0.343137067317\,i(z^4-z^6)+0.389309598820z^5,
\end{aligned}
\]
\[
\begin{aligned}
r_{\Delta^2}(z)\approx{}&-0.0000584965616324\,i(1-z^{22})+0.000733596044697(z+z^{21})\\
&+0.00459548564248\,i(z^2-z^{20})-0.0191645259158(z^3+z^{19})\\
&-0.0598179862673\,i(z^4-z^{18})+0.148925362847(z^5+z^{17})\\
&+0.307673075305\,i(z^6-z^{16})-0.541595030101(z^7+z^{15})\\
&-0.827289423953\,i(z^8-z^{14})+1.11049298908(z^9+z^{13})\\
&+1.32086942842\,i(z^{10}-z^{12})-1.39878478391z^{11}.
\end{aligned}
\]
Section~\ref{sec:E.6} gives the other eight coefficient vectors. For all
ten powers we compute each coefficient component to 80 decimal places.
We find the numerical zeros from the midpoints of the original coefficient
intervals, before rounding for display.

Table~\ref{tab:2403} gives the exact counts certified in
\S\ref{sec:E.4} and two measures of numerical accuracy. For a finite
nonempty list $\mathcal Z$ put
\[
 \mathfrak{e}(\mathcal Z)\coloneqq\max_{w\in \mathcal Z}\bigl|\,|w|-1\,\bigr|.
\]
We write $\mathfrak{e}_{\rm mid}$ for $\mathfrak{e}$ evaluated on the complex root
midpoints without projection onto the circle, and $\mathfrak{e}_{60}$ for its
value after rounding each coordinate to 60
decimal places. We compute the moments with fixed-point unit $10^{-280}$
and Fourier cutoff $150$. For the roots we use 220 decimal digits, a
tolerance of $10^{-80}$ and a precision limit of 2048 bits. We evaluate
the radial errors and separations at $4096$ bits. In the tables and
coefficient lists the suffix $\mathrm{e}{-}n$ denotes multiplication by
$10^{-n}$, and $\mathrm{e}{+}n$ denotes multiplication by $10^n$.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Exact counts and numerical radial errors for $\Delta^m$}\label{tab:2403}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lrrrrrr@{}}\toprule
$m$ & $d$ & $\mathrm U$ & $\mathrm L$ & $\mathrm R$ & $\mathfrak{e}_{\rm mid}$ & $\mathfrak{e}_{60}$ \\\midrule
1 & 10 & 8 & 0 & 2 & 4.5665021e-152 & 3.6397605e-61 \\
2 & 22 & 18 & 2 & 2 & 9.3264473e-147 & 5.0808169e-61 \\
3 & 34 & 28 & 4 & 2 & 7.4549637e-142 & 4.8331599e-61 \\
4 & 46 & 38 & 6 & 2 & 2.3194044e-136 & 6.8884955e-61 \\
5 & 58 & 48 & 8 & 2 & 2.8185835e-131 & 5.0473176e-61 \\
6 & 70 & 58 & 10 & 2 & 1.1369894e-125 & 5.0471799e-61 \\
7 & 82 & 68 & 12 & 2 & 1.9226324e-120 & 5.6920857e-61 \\
8 & 94 & 78 & 14 & 2 & 3.6219207e-115 & 5.8196571e-61 \\
9 & 106 & 88 & 16 & 2 & 1.2430796e-109 & 6.1772641e-61 \\
10 & 118 & 98 & 18 & 2 & 5.9310514e-104 & 5.2387131e-61 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

The true radial deviation is zero in every row. Neither numerical column
is an uncertainty bound. The difference in scale between the columns
comes from rounding the coordinates to 60 places. The minimum distance
between two distinct midpoints in the same row is about $0.27803418$
for $m=1$ and $0.025785961$ for $m=10$. In each of the ten rows the counts
are $(10m-2,2m-2,2)$, with real zeros $\pm1$. The proof for arbitrary $m$
in Section~\ref{sec:D} is independent of these finite calculations.

\subsection{Higher levels}\label{sec:E.2}

We compare $f_{4,8}$ with the two level-four forms
\[
 f_{5,4}\coloneqq\eta(\tau)^4\eta(2\tau)^2\eta(4\tau)^4,
 \qquad f_{6,4}\coloneqq\eta(2\tau)^{12}.
\]
The pairs $(k,N)$ for $f_{4,8}$, $f_{5,4}$ and $f_{6,4}$ are $(4,8)$, $(5,4)$ and $(6,4)$,
respectively \cite[Table~1]{K}. The level matters for the radius. For
example, the least common multiple of the eta arguments of $f_{4,8}$ is four,
whereas its level is eight.

In Table~\ref{tab:2422}, $J_{\rm abs}$ is the largest absolute Fourier index retained
in the 800-bit calculation. We measure the radial deviation by
\[
 \mathfrak{e}_X\coloneqq\max\bigl|\,|X|-1\,\bigr|
 =\sqrt N\max\bigl|\,|z|-1/\sqrt N\,\bigr|,
\]
using the unconstrained numerical midpoints before lifting the traces to
the circle.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{3pt}
\caption{Higher-level examples in the original variable}\label{tab:2422}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l r l r l >{\raggedright\arraybackslash}p{.42\linewidth}@{}}\toprule
$g$ & $d$ & $(\mathrm U,\mathrm L,\mathrm R)$ & $J_{\rm abs}$ & $\mathfrak{e}_X$ & Zeros in $z$ (rounded unless marked exact) \\\midrule
$f_{4,8}$ & 2 & $(2,0,0)$ & 513 & $6.17\cdot10^{-155}$ & $\pm0.170376720591+0.309793113352i$ \\
$f_{4,8}^2$ & 6 & $(6,0,0)$ & 514 & $1.90\cdot10^{-153}$ & $\pm0.074421256998+0.345631995780i$, $\pm0.217161473703+0.278999810644i$, $\pm0.332282887603+0.120781135141i$ \\
$f_{5,4}$ & 3 & $(3,0,0)$ & 353 & $1.55\cdot10^{-154}$ & $\pm0.330718913883+0.375000000000i$, $i/2$ (exact) \\
$f_{6,4}^{10}$ & 58 & $(48,8,2)$ & 394 & $1.58\cdot10^{-131}$ & Each zero for $\Delta^5$ divided by two, including $\pm1/2$ (exact) \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

All six zeros for $f_{4,8}^2$ lie above the real axis, whereas $\Delta^2$ has
two lower and two real zeros. In each of the first three rows of
Table~\ref{tab:2422} the trace intervals lie strictly below zero. Since
$r_{f_{5,4}}$ has odd degree, it also has the unpaired zero $i/2$.

For the last row we can recover the entire zero set by scaling. Indeed,
$f_{6,4}^{10}=\Delta(2\tau)^5$, so the substitution $u=2\tau$ gives
\[
 r_{f_{6,4}^{10}}(z)=2^{-59}r_{\Delta^5}(2z).
\]
Thus the radius is $1/2$ and all three counts agree with those for
$\Delta^5$, including the two real zeros now at $\pm1/2$.

The form $f=\eta(\tau)\eta(23\tau)$ of weight one and level $23$
illustrates the boundary at $K=2$. For $m=1$ there is no classical period
polynomial. By Lemma~\ref{th:E1}, for $m=2$ the polynomial is a nonzero
constant, and for $m=3$ it is linear with sole zero $i/\sqrt{23}$.

\subsection{A finite survey of products and proper quotients}\label{sec:E.3}

We also examine the powers $1\le m\le10$ of 27 strict eta-products other
than $\Delta$ and of 15 proper eta-quotients. A quotient is proper if at
least one exponent is negative after combining equal arguments. We use
only integral-weight bases. For the strict products we enumerate the
partitions of $24$ satisfying Koike's criterion in the proof of
Lemma~\ref{th:A1} and omit the partition for $\Delta$
\cite[theorem and Table~1, pp.~85--86]{K}. Section~\ref{cert:2919} gives
the enumeration and the checks on the exponents. For the proper quotients
we use the additional cuspidal rows of
\cite[Corollaire~1 and table, pp.~308--310]{M1}, listed separately with
the weight-two entry of level $48$ as in \cite[Theorem~1]{MO}, namely
\[
 \frac{\eta(4\tau)^4\eta(12\tau)^4}
 {\eta(2\tau)\eta(6\tau)\eta(8\tau)\eta(24\tau)}.
\]
We take these lists and levels as inputs. The finite tests concern the
zeros for these inputs, independently of classification and minimality
of the levels.

Table~\ref{tab:2435} separates the cases of undefined polynomials ($K=1$)
and nonzero constants ($K=2$) from those of positive degree. Each bracket
isolates one trace and accounts for two zeros. Each singleton is the
unpaired upper zero in odd degree.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{3pt}
\caption{Finite survey of products and proper quotients}\label{tab:2435}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Inputs & Bases & $K=1$ & $K=2$ & $K>2$ & Brackets & Singletons & Roots & $J_{\rm abs}$ (800 bits) \\\midrule
Nonnegative, excluding $\Delta$ & 27 & 7 & 15 & 248 & 1797 & 53 & 3647 & 257--2314 \\
Proper quotients & 15 & 5 & 9 & 136 & 850 & 40 & 1740 & 737--4810 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

In total the certificates account for all $5387$ zeros, each simple and
on the specified circle. Among the products the largest observed $\mathfrak{e}_X$
at 800 bits was approximately $2.20\cdot10^{-120}$ at
$(k,N,m)=(8,2,10)$. Among the proper quotients it was approximately
$8.86\cdot10^{-144}$ at $(4,16,10)$.

Two proper quotients, those with $(k,N)=(5,64)$ and $(6,16)$, have
particularly small numerical traces. For each of the ten powers of each
quotient, one bracket center $u$ satisfied $|u|<2^{-190}$ and exactly
$m-1$ centers satisfied $u>2^{-190}$. The first inequality does not
establish that the trace is zero. The conclusions for proper quotients
are confined to the powers tested.

\subsection{Exact finite certificates}\label{sec:E.4}

We certify the zeros by enclosing the coefficients of a real reciprocal
polynomial and testing signs in the trace variable. The first step uses
only the symmetry of the eta exponents, so the same argument applies to
the products and the proper quotients.

\begin{lemma}\label{th:E1}
Let $N$ be a positive integer and let
\[
 f(\tau)=\prod_{\delta\mid N}\eta(\delta\tau)^{r_\delta},
 \qquad r_\delta\in\mathbb Z,\qquad r_\delta=r_{N/\delta}.
\]
Suppose that $k,m\in\mathbb Z_{>0}$, $K=km\ge2$ and
\[
 \sum_{\delta\mid N}r_\delta=2k,\qquad
 \sum_{\delta\mid N}\delta r_\delta=24.
\]
Put $d\coloneqq K-2$, $F(t)\coloneqq f(it/\sqrt N)^m$ and
\[
 R(X)\coloneqq\int_0^\infty F(t)(t+X)^d\,\mathrm dt.
\]
Then $r_{f^m}(z)=i^{K-1}N^{-(K-1)/2}R(i\sqrt N z)$, and for $0\le j\le d$
we have
\[
 C_j\coloneqq[X^j]R
 =\binom dj\int_1^\infty F(t)(t^j+t^{d-j})\,\mathrm dt=C_{d-j}>0.
\]
The point $X=-1$, corresponding to $z=i/\sqrt N$, is a simple zero of
$R$ for odd $d$ and is not a zero for even $d$. The point $X=1$ is never
a zero.
\end{lemma}

\begin{proof}
By the product and inversion formulas for the eta-function
\cite[(23.17.8), (23.18.5)--(23.18.7), inversion matrix with bottom row $(1,0)$]{DLMF},
for $u>0$ we have
\[
 \eta(i/u)=\sqrt u\,\eta(iu)>0.
\]
Indeed, after we remove the leading exponential, the logarithm of the
product converges absolutely on the positive imaginary axis. Thus all
the factors defining $F(t)$ are positive and nonzero, even when some
exponents are negative. With $u=t\sqrt N/\delta$, inversion gives
\[
 \eta\left(\frac{i\delta}{t\sqrt N}\right)
 =t^{1/2}\left(\frac{\sqrt N}{\delta}\right)^{1/2}
 \eta\left(\frac{i(N/\delta)t}{\sqrt N}\right).
\]
In the product the constant factors $(\sqrt N/\delta)^{r_\delta/2}$
cancel in pairs under $\delta\mapsto N/\delta$. The sum of the exponents
therefore gives $F(1/t)=t^K F(t)$. The weighted sum of the exponents
gives the leading term $q^m$ of $f^m$, hence exponential decay at
infinity. By inversion all the required moments converge at zero as well.

Substituting $\tau=it/\sqrt N$ in the period integral gives the asserted
relation between $r_{f^m}$ and $R$. On expanding $(t+X)^d$, we obtain
the moment of order $d-j$ for the coefficient of $X^j$, apart from the
binomial factor. In the part below $1$ we substitute $t=1/u$ to get
\[
 \int_0^1 F(t)t^{d-j}\,\mathrm dt
 =\int_1^\infty F(u)u^{K-(d-j)-2}\,\mathrm du
 =\int_1^\infty F(u)u^j\,\mathrm du.
\]
This proves the formula for $C_j$, including positivity and reciprocity.

Positivity gives $R(1)>0$. For even $d$ the integrand of $R(-1)$ is
positive away from $t=1$, so $R(-1)>0$. For odd $d$ reciprocity gives
$R(-1)=-R(-1)$, and the zero is simple because
\[
 R'(-1)=d\int_0^\infty F(t)(t-1)^{d-1}\,\mathrm dt>0.\qedhere
\]
\end{proof}

For each higher-level input we verify the divisor pairing and the two
exponent sums of Lemma~\ref{th:E1} in Section~\ref{cert:2919}.
For $\Delta$ these conditions hold with $N=1$ and $r_1=24$.
To see the identification directly, translation and
inversion give the weight-twelve transformation law of level one for
$\eta^{24}$. Its product starts at $q$, so it is the unique normalized
cusp form of that weight and level.

\begin{lemma}\label{th:E2}
Under the hypotheses of Lemma~\ref{th:E1}, put
\[
 c_{\rm F}\coloneqq\frac{2\pi}{\sqrt N},\qquad \xi_{\rm F}\coloneqq\frac{c_{\rm F}}2,\qquad
 g_\eta\coloneqq\gcd\{\delta:r_\delta\ne0\}.
\]
The Fourier expansion $f^m=q^m\sum_{j\ge0}\mathfrak f_j(q^{g_\eta})^j$ has integer
coefficients satisfying $\mathfrak f_0=1$ and, for $j\ge1$,
\[
 j\mathfrak f_j=\sum_{i=1}^j L_i \mathfrak f_{j-i},\qquad
 L_i\coloneqq-m\sum_{\delta\mid N}r_\delta
 \sum_{\substack{\nu\mid i\\(\delta/g_\eta)\mid \nu}}\nu,
\]
where we omit the terms with $r_\delta=0$. If the absolute Fourier
cutoff $J_{\rm abs}\ge m$ satisfies $c_{\rm F}(J_{\rm abs}+1)>d$, then truncating after $q^{J_{\rm abs}}$ incurs
an error of at most
\[
 B_{\rm mom}(J_{\rm abs})\coloneqq\frac{M_{\rm F} e^{-\xi_{\rm F}(J_{\rm abs}+1)}}{(1-e^{-\xi_{\rm F}})(c_{\rm F}(J_{\rm abs}+1)-d)},\qquad
 M_{\rm F}\coloneqq\exp\left(-\xi_{\rm F} m+\frac{2m}{\xi_{\rm F}}
              \sum_{\delta\mid N}\frac{|r_\delta|}{\delta}\right)
\]
in each moment $\int_1^\infty F(t)t^\ell\,\mathrm dt$ of order $0\le\ell\le d$.
\end{lemma}

\begin{proof}
In the variable $v=q^{g_\eta}$, the product left after removing $q^m$ has
factors $(1-v^\nu)^{mr_\delta}$ with $\nu$ running over the positive multiples
of $\delta/g_\eta$. The geometric series gives integral coefficients also for
negative exponents. For each factor $1-v^\nu$ the logarithmic derivative
multiplied by $v$ is
\[
 -\frac{\nu v^\nu}{1-v^\nu}=-\nu\sum_{j\ge1}v^{\nu j}.
\]
Thus $L_i$ is the coefficient of $v^i$ in the logarithmic derivative
of the product multiplied by $v$. Multiplying back by the product and
comparing coefficients gives the recurrence.

On $|q|=e^{-\xi_{\rm F}}$ the absolute sum of the logarithmic series after removal
of $q^m$ is at most
\[
 m\sum_{\delta\mid N}|r_\delta|
 \sum_{j\ge1}\frac{1}{j(e^{\xi_{\rm F}\delta j}-1)}
 \le\frac{2m}{\xi_{\rm F}}\sum_{\delta\mid N}\frac{|r_\delta|}{\delta},
\]
since $e^x-1\ge x$ for $x>0$ and $\sum_{j\ge1}j^{-2}\le2$. This bound
also gives normal convergence on smaller disks. Restoring $q^m$ gives
$|f^m|\le M_{\rm F}$ on the circle, so Cauchy's estimate gives
$|[q^n]f^m|\le M_{\rm F}e^{\xi_{\rm F} n}$. For $t\ge1$ we have $t^\ell\le e^{d(t-1)}$.
Consequently, for $n>J_{\rm abs}$,
\[
 \bigl|[q^n]f^m\bigr|\int_1^\infty t^\ell e^{-c_{\rm F}nt}\,\mathrm dt
 \le M_{\rm F}e^{\xi_{\rm F} n}\frac{e^{-c_{\rm F}n}}{c_{\rm F}n-d}
 =\frac{M_{\rm F}e^{-\xi_{\rm F} n}}{c_{\rm F}n-d}.
\]
Replacing the denominator by $c_{\rm F}(J_{\rm abs}+1)-d$ and summing the geometric series
proves the bound and justifies termwise integration.
\end{proof}

For the retained terms we use the exponential moments of \eqref{eq:A37},
\[
 I_\ell(x)=\int_1^\infty t^\ell e^{-xt}\,\mathrm dt,
 \qquad x=c_{\rm F}(m+g_\eta j).
\]
Integration by parts gives
\[
 I_0(x)=\frac{e^{-x}}x,\qquad
 I_\ell(x)=\frac{e^{-x}+\ell I_{\ell-1}(x)}x\quad(\ell\ge1).
\]
For the control sums we use the equivalent formula
$I_\ell(x)=\Gamma(\ell+1,x)/x^{\ell+1}$, obtained by substituting $u=xt$.
At each precision $p_{\rm bits}=640,800$ bits we start at $J_{\rm abs}=m$ and increase $J_{\rm abs}$
in steps of $16g_\eta$ until $c_{\rm F}(J_{\rm abs}+1)>d$ and $B_{\rm mom}(J_{\rm abs})<2^{-p_{\rm bits}}$. Each $C_j$ involves
two moments, so we add a ball centered at zero of radius at least $2B_{\rm mom}(J_{\rm abs})$
to their sum before multiplying by $\binom dj$. All divisions in the
Fourier recurrence are exact. For the moment sums and sign tests we use
ball arithmetic with outward rounding.

\begin{lemma}\label{th:E3}
For $f=\Delta$ and $1\le m\le10$, the fixed-point calculation in
Section~\ref{cert:2767}, detailed in the proof below, encloses every
$10^{280}C_j$ in an interval with integer endpoints. These intervals
certify each reported coefficient component to $80$ decimal places.
\end{lemma}

\begin{proof}
For $\Delta$ the recurrence of Lemma~\ref{th:E2} has
$L_i=-24m\sigma_1(i)$, where $\sigma_1(i)=\sum_{\nu\mid i}\nu$.
On $|q|=1/20$ the inequality $|1-q^n|\le e^{|q|^n}$ gives
\[
 |\Delta^m|\le\left(\frac{e^{24/19}}{20}\right)^m<1,
 \qquad \bigl|[q^n]\Delta^m\bigr|\le20^n
\]
by Cauchy's estimate. Here $d\le118$, $2\pi>6$ and $e^{-2\pi}<1/400$.
By the integral estimate in Lemma~\ref{th:E2}, each term of index $n>150$
in the sum of the two moments, before binomial scaling, has modulus at
most $2\cdot20^{-n}/(6n-118)$. Thus the total omitted contribution has
modulus at most
\[
 \frac{40}{19\cdot20^{151}(6\cdot151-118)}<10^{-198}.
\]

For the fixed-point bounds we use the identity
\[
 2\pi=32\arctan(1/5)-8\arctan(1/239).
\]
Indeed, $\tan(4\arctan(1/5))=120/119$, so subtracting $\pi/4$ from the
angle gives tangent $1/239$. The difference lies on the principal branch
since $0<4\arctan(1/5)<4/5$. For each arctangent the alternating sums
through indices $221$ and $220$, starting at index zero, give lower and
upper bounds respectively. Combining them with the indicated signs
encloses $2\pi$ between $6$ and $7$. For $e^{-2\pi}$ the exponential
series through indices $301$ and $300$ gives lower and upper bounds,
respectively, since the omitted terms alternate and decrease in modulus.
We check the numerical inequalities by integer comparisons.

For positive intervals we multiply corresponding endpoints and divide
by opposite endpoints. After scaling by $10^{280}$ we take the floor of
the lower endpoint and the ceiling of the upper endpoint. Iteration therefore preserves
inclusion for $e^{-2\pi n}$ and for every $I_\ell(2\pi n)$. We reverse
the endpoints when multiplying by a negative Fourier coefficient and
enlarge the sum on both sides by the tail bound before binomial scaling.
If $[l_j,u_j]$ is the resulting interval for $10^{280}C_j$ and
$\mathfrak m_j/10^{80}$ is the reported magnitude, we check
\[
 (2\mathfrak m_j-1)10^{280}<2\cdot10^{80}l_j
 \le 2\cdot10^{80}u_j<(2\mathfrak m_j+1)10^{280}.
\]
Thus the whole interval lies strictly inside a single rounding cell.
The phase $(-i)i^j$ from Lemma~\ref{th:E1} determines the two components
of the coefficient of $z^j$.
\end{proof}

We now pass from the coefficient intervals to the zeros. Removing the
possible unpaired zero leaves a reciprocal polynomial of even degree,
whose zeros we can count in pairs by a polynomial of half the degree.

\begin{lemma}\label{th:E4}
Under the hypotheses of Lemma~\ref{th:E1}, put
\[
 h\coloneqq\lfloor d/2\rfloor,\qquad
 \mathcal P(X)\coloneqq\frac{R(X)}{(1+X)^{d\bmod 2}},\qquad \mathcal P_j\coloneqq[X^j]\mathcal P.
\]
Define the trace polynomial by
\[
 \begin{aligned}
 \mathcal Q(T)&\coloneqq \mathcal P_h+\sum_{j=1}^h \mathcal P_{h+j}S_j(T),\\
 S_0(T)&\coloneqq2,\qquad S_1(T)\coloneqq T,\qquad
 S_{j+1}(T)\coloneqq TS_j(T)-S_{j-1}(T)\quad(j\ge1).
 \end{aligned}
\]
Suppose that there are $h$ pairwise disjoint closed intervals in $(-2,2)$
such that $\mathcal Q$ has strictly opposite signs at the two endpoints of each
interval. Then all $d$ zeros of $r_{f^m}$ are simple and lie on
$|z|=1/\sqrt N$.
\end{lemma}

\begin{proof}
For odd $d$, Lemma~\ref{th:E1} gives exact divisibility by $1+X$.
Comparing coefficients in $R=(1+X)\mathcal P$ gives $\mathcal P_0=C_0$ and
$\mathcal P_j=C_j-\mathcal P_{j-1}$ for $1\le j\le d-1$. In either parity $\mathcal P$ is reciprocal
of degree $2h$ with positive leading coefficient. By induction,
$S_j(X+X^{-1})=X^j+X^{-j}$. Pairing the terms of $\mathcal P$ equidistant from
its middle term therefore gives
\[
 X^{-h}\mathcal P(X)=\mathcal P_h+\sum_{j=1}^h \mathcal P_{h+j}(X^j+X^{-j})=\mathcal Q(X+X^{-1}).
\]
Each $S_j$ with $j\ge1$ is monic of degree $j$, so $\mathcal Q$ has degree $h$.
The sign changes yield at least one root in each interval. These $h$
distinct roots exhaust the degree of $\mathcal Q$ and hence are simple.

For each such root $T$ the equation $X^2-TX+1=0$ gives two distinct
points of $|X|=1$, corresponding to
\[
 z=\frac{\pm\sqrt{4-T^2}-iT}{2\sqrt N}.
\]
The pair lies above the real axis for $T<0$, below it for $T>0$ and on
it for $T=0$. Distinct traces give disjoint pairs, and none contains
$X=-1$ since $T>-2$. In odd degree we add the simple upper zero
$i/\sqrt N$ from Lemma~\ref{th:E1}. This accounts for $d$ distinct zeros
on the stated circle, also when $h=0$.
\end{proof}

For the discriminant we identify the zero trace exactly by evaluating
the period at the two real endpoints.

\begin{lemma}\label{th:E5}
For every positive integer $m$, $r_{\Delta^m}(1)=r_{\Delta^m}(-1)=0$.
\end{lemma}

\begin{proof}
Put $g\coloneqq\Delta^m$ and $K\coloneqq12m$. Since $g$ has no constant
Fourier term, dividing its term of index $n$ by $2\pi i n$ gives a
locally uniformly convergent series for a periodic primitive $\mathcal J$.
The limit $\mathcal J_0\coloneqq\lim_{t\to\infty}\mathcal J(i/t)$ is finite
because $g$ is integrable at zero along the imaginary axis. To compare
two approaches to this cusp, differentiate $\mathcal J(-1/v)$ using
inversion. Its derivative is $v^{K-2}g(v)$, so for either translation
sign $\sigma_{\rm tr}\in\{-1,1\}$ we have
\[
 \mathcal J\left(-\frac{1}{it+\sigma_{\rm tr}}\right)-\mathcal J(i/t)
 =\int_{it}^{it+\sigma_{\rm tr}}v^{K-2}g(v)\,\mathrm dv\longrightarrow0
 \qquad(t\to\infty)
\]
by uniform exponential decay of $g$ on these horizontal segments.

Now put $w=-1/(\tau-1)$. Translation and inversion give
$g(w)=(\tau-1)^K g(\tau)$, so
\[
 g(\tau)(\tau-1)^{K-2}\,\mathrm d\tau=g(w)\,\mathrm dw.
\]
Along $\tau=iy$ we have
\[
 w=-\frac{1}{iy-1},\qquad w-1=-\frac{1}{i/y+1}.
\]
In the first identity take $t=y$ and $\sigma_{\rm tr}=-1$ in the estimate
to obtain $\mathcal J(w)\to\mathcal J_0$ as $y\to\infty$. In the second
take $t=1/y$ and $\sigma_{\rm tr}=1$. Periodicity then gives
$\mathcal J(w)=\mathcal J(w-1)\to\mathcal J_0$ as $y\to0^+$.
Thus $r_g(1)$ is the difference of two equal limits and vanishes.
Finally, by Lemma~\ref{th:E1}, $r_g(z)=-iR(iz)$ with
$R$ real, whence $r_g(-\bar z)=-\overline{r_g(z)}$. This gives the
identity at $-1$.
\end{proof}

For the first ten powers of $\Delta$ we obtain candidate zeros by solving
the full midpoint polynomial in $X$ after making it monic. We multiply
the solutions by $-i$ to return to $z$. Put $G_{\rm dec}\coloneqq10^{68}$ and
let $u$ be the nearest integer to $-2G_{\rm dec}\Im z$ for a proposed zero.
The two members of a pair give the same candidate bracket
\[
 \left[\frac{u-1}{G_{\rm dec}},\frac{u+1}{G_{\rm dec}}\right].
\]
At either endpoint $T=v/G_{\rm dec}$, with $v=u\pm1$, we clear denominators in
the trace recurrence by setting $\widehat S_j\coloneqq G_{\rm dec}^jS_j(v/G_{\rm dec})$.
The resulting recurrence uses only integers:
\[
 \widehat S_0=2,\qquad \widehat S_1=v,\qquad
 \widehat S_{j+1}=v\widehat S_j-G_{\rm dec}^2\widehat S_{j-1}\quad(j\ge1).
\]
Starting with the interval for $\mathcal P_h$,
we multiply the running interval by $G_{\rm dec}$ at step $j$ and add the
interval for $\mathcal P_{h+j}$ times $\widehat S_j$. After $h$ steps this encloses
$G_{\rm dec}^h\mathcal Q(v/G_{\rm dec})$ with the same positive coefficient scaling as in
Lemma~\ref{th:E3}. Thus integer comparisons suffice for the endpoint signs.

All $320$ brackets satisfy the conditions of Lemma~\ref{th:E4}. For each
$m$ there are $5m-1$ strictly negative brackets, $m-1$ strictly positive
brackets and one centered at zero. By Lemma~\ref{th:E5} the last bracket
contains the trace of $\pm1$, so its unique trace is exactly zero.
Doubling the three counts gives the entries of Table~\ref{tab:2403}.

We also certify the coordinates rounded to 60 decimal places. Throughout
each bracket we check that $-T/2$ lies in the proposed rounding cell for
the imaginary part. For the positive real part we use
\[
 \max(0,|u|-1)\le G_{\rm dec}|T|\le |u|+1,
 \qquad (\Re z)^2=1-T^2/4.
\]
The resulting bounds lie strictly between the squares of the two positive
rounding thresholds. Reflection gives the other real coordinate. The
coordinate certificates therefore do not depend on the accuracy of the
numerical root approximations.

For the remaining bases we solve the full midpoint polynomial at each
precision $p_{\rm bits}\in\{640,800\}$ with tolerance $2^{-300}$ and precision limit
$2p_{\rm bits}$ bits. We evaluate the radial errors and signs at $4p_{\rm bits}$ bits, retaining
the original uncertainty of the coefficient balls. We compute the radial
errors before lifting the traces. To propose brackets we select midpoints
with $\Im X>2^{-100}$. This selects the right half of the $z$-plane,
not the upper half, and avoids a spurious candidate from a small imaginary
part at $X=-1$. We center each bracket at $2\Re X$ with half-width
$2^{-200}$.

For certification we require exactly $h$ brackets, strictly ordered and
disjoint inside $(-2,2)$, with opposite strict signs at their endpoints.
We then lift them to pairs of enclosures and include the singleton when
$d$ is odd. We check that these enclosures match the proposed zeros
bijectively within $2^{-184}$ in normalized coordinates. Thus the initial
selection of midpoints is used only to propose intervals. The proof of
the circle property rests on the sign tests and the degree count of
Lemma~\ref{th:E4}, with agreement between precisions as a separate check.

\subsection{Zero plots}\label{sec:E.5}

Figures~\ref{fig:delta} and~\ref{fig:level} show the complete zero sets
in the original variable $z$, with the imaginary axis directed upwards.
The first lower pair for powers of the discriminant occurs at $m=2$.
For $f_{5,4}$ the top point of the circle is the odd-degree singleton.

\begin{figure}[htbp]\centering
\zeropanel{.46\linewidth}{1.12}{1}{$\Delta$}{1}{
(-1.000000000000,0.000000000000)
(1.000000000000,0.000000000000)
(-0.885121768792,0.465359489439)
(0.885121768792,0.465359489439)
(-0.667933013721,0.744221397960)
(0.667933013721,0.744221397960)
(-0.412042233067,0.911164748094)
(0.412042233067,0.911164748094)
(-0.139017092329,0.990289981793)
(0.139017092329,0.990289981793)
}\hfill
\zeropanel{.46\linewidth}{1.12}{1}{$\Delta^2$}{1}{
(-0.937161195659,-0.348896680052)
(0.937161195659,-0.348896680052)
(-1.000000000000,0.000000000000)
(1.000000000000,0.000000000000)
(-0.968892989132,0.247480050934)
(0.968892989132,0.247480050934)
(-0.898264844194,0.439454513784)
(0.898264844194,0.439454513784)
(-0.805382341103,0.592755670272)
(0.805382341103,0.592755670272)
(-0.698314325349,0.715791242621)
(0.698314325349,0.715791242621)
(-0.581635154304,0.813449781657)
(0.581635154304,0.813449781657)
(-0.458280502194,0.888807617716)
(0.458280502194,0.888807617716)
(-0.330319983677,0.943869010183)
(0.330319983677,0.943869010183)
(-0.199335348623,0.979931333711)
(0.199335348623,0.979931333711)
(-0.066631226947,0.997777670423)
(0.066631226947,0.997777670423)
}
\caption{The ten zeros for $\Delta$ and the twenty-two zeros for
$\Delta^2$ in the $z$-plane. The gray curves are $|z|=1$. Both
polynomials vanish at $\pm1$, but only the square has a pair below the
real axis. The coordinates are rounded to 12 decimal places. The sign
tests and the real-pair identity certify the locations and simplicity
of the zeros.}\label{fig:delta}
\end{figure}
\begin{figure}[htbp]\centering
\zeropanel{.325\linewidth}{0.4}{0.3}{$f_{4,8}$}{1/sqrt(8)}{
(-0.170376720591,0.309793113352)
(0.170376720591,0.309793113352)
}\hfill
\zeropanel{.325\linewidth}{0.4}{0.3}{$f_{4,8}^2$}{1/sqrt(8)}{
(-0.074421256998,0.345631995780)
(0.074421256998,0.345631995780)
(-0.217161473703,0.278999810644)
(0.217161473703,0.278999810644)
(-0.332282887603,0.120781135141)
(0.332282887603,0.120781135141)
}\hfill
\zeropanel{.325\linewidth}{0.56}{0.5}{$f_{5,4}$}{1/2}{
(-0.330718913883,0.375000000000)
(0.330718913883,0.375000000000)
(0.000000000000,0.500000000000)
}
\caption{The zeros for $f_{4,8}=\eta(2\tau)^4\eta(4\tau)^4$ and $f_{4,8}^2$ lie on
circles of radius $1/\sqrt8$ (two and six points, respectively). The
three zeros for $f_{5,4}=\eta(\tau)^4\eta(2\tau)^2\eta(4\tau)^4$ lie on the
circle of radius $1/2$. Coordinates in $z$ are rounded to 12 decimal
places. The trace certificates establish the radii and simplicity, and
odd degree accounts for the zero $i/2$ of the polynomial for $f_{5,4}$.}\label{fig:level}
\end{figure}

\subsection{Coefficient supplement}\label{sec:E.6}

For each $3\le m\le10$ we list the independent magnitudes
$C_0,\ldots,C_{6m-1}$ in order of increasing index, rounded to 12
significant digits from the certified intervals. By Lemma~\ref{th:E1},
with $d=12m-2$ the full coefficient vector is given by
\[
 [z^j]r_{\Delta^m}=(-i)i^j C_{\min(j,d-j)},\qquad 0\le j\le d.
\]
Thus we reflect the magnitudes about the central term, counting that
term once, before applying the phase at each index. Together with the
two polynomials in \S\ref{sec:E.1}, these lists represent all
$\sum_{m=1}^{10}(12m-1)=650$ coefficients.

\begin{coefficients}
m = 3
6.81265015105e-7 1.28287906206e-5 1.20749290966e-4 7.57367029642e-4
3.56077642076e-3 1.33829352345e-2 4.18750533822e-2 1.12166253473e-1
2.62458767307e-1 5.44728287432e-1 1.01471875452e+0 1.71232397150e+0
2.63684216854e+0 3.72689054011e+0 4.85639211330e+0 5.85374424311e+0
6.54201460621e+0 6.78795448711e+0
m = 4
8.47505638607e-9 2.12860963571e-7 2.67269125781e-6 2.23677560611e-5
1.40361530043e-4 7.04414324690e-4 2.94482102055e-3 1.05471387316e-2
3.30339917816e-2 9.19003579609e-2 2.29892307715e-1 5.22225227841e-1
1.08595720161e+0 2.08105704340e+0 3.69565091559e+0 6.11034511164e+0
9.44316258134e+0 1.36860766310e+1 1.86526820773e+1 2.39595704695e+1
2.90582115175e+1 3.33198465060e+1 3.61574918746e+1 3.71537497001e+1
m = 5
1.09200596707e-10 3.42890261678e-9 5.38284361345e-8 5.63280909656e-7
4.42015279313e-6 2.77437441882e-5 1.45085055491e-4 6.50170598353e-4
2.54866857373e-3 8.87760667406e-3 2.78189761620e-2 7.92099597651e-2
2.06621586466e-1 4.97173313858e-1 1.10993543844e+0 2.31047537725e+0
4.50377306423e+0 8.25151084828e+0 1.42552066613e+1 2.32872604116e+1
3.60606325708e+1 5.30450506344e+1 7.42599696559e+1 9.90948245885e+1
1.26216474389e+2 1.53615029853e+2 1.78810844164e+2 1.99203171026e+2
2.12497209459e+2 2.17115844186e+2
m = 6
1.43812356742e-12 5.41931992052e-11 1.02101749065e-9 1.28231627548e-8
1.20775115815e-7 9.09917735941e-7 5.71202560991e-6 3.07303099093e-5
1.44636161963e-4 6.04988736540e-4 2.27697955406e-3 7.78862826464e-3
2.44139571835e-2 7.06147658453e-2 1.89576913981e-1 4.74788998835e-1
1.11414710898e+0 2.45908152513e+0 5.12216593096e+0 1.00989768666e+1
1.88969612741e+1 3.36371926663e+1 5.70785526061e+1 9.25052338796e+1
1.43425728415e+2 2.13060655055e+2 3.03647958186e+2 4.15658569558e+2
5.47076428122e+2 6.92931971391e+2 8.45268398061e+2 9.93656127659e+2
1.12626019072e+3 1.23133205389e+3 1.29887740164e+3 1.32218131771e+3
m = 7
1.92239473586e-14 8.45203565849e-13 1.85792200634e-11 2.72255454212e-10
2.99197208325e-9 2.63023712540e-8 1.92669396215e-7 1.20959538040e-6
6.64394121300e-6 3.24341252840e-5 1.42480840867e-4 5.68911140182e-4
2.08190070836e-3 7.03101564672e-3 2.20436179999e-2 6.44853436626e-2
1.76795061700e-1 4.56027381585e-1 1.11047090775e+0 2.56057248217e+0
5.60606126298e+0 1.16822276054e+1 2.32215757665e+1 4.41179256523e+1
8.02553153333e+1 1.40014639205e+2 2.34614372930e+2 3.78093378263e+2
5.86725350475e+2 8.77688804471e+2 1.26691925781e+3 1.76624070005e+3
2.38008769154e+3 3.10234025607e+3 3.91393881018e+3 4.78196479068e+3
5.66072541300e+3 6.49506900355e+3 7.22572963531e+3 7.79604729740e+3
8.15904441557e+3 8.28366339647e+3
m = 8
2.59770911249e-16 1.30532042928e-14 3.27941173057e-13 5.49241674498e-12
6.89874025219e-11 6.93171702403e-10 5.80366355793e-9 4.16471189534e-8
2.61480888790e-7 1.45915767627e-6 7.32760218054e-6 3.34486207474e-5
1.39942348758e-4 5.40373755836e-4 1.93723880782e-3 6.48080105661e-3
2.03214948228e-2 5.99588102286e-2 1.67037518072e-1 4.40725035763e-1
1.10434241775e+0 2.63446522385e+0 5.99654554709e+0 1.30499018241e+1
2.72025424126e+1 5.44047660278e+1 1.04557852648e+2 1.93366003932e+2
3.44563075233e+2 5.92295436747e+2 9.83248765993e+2 1.57790165024e+3
2.45012776833e+3 3.68432310783e+3 5.36937777754e+3 7.58919264139e+3
1.04100584673e+4 1.38659990373e+4 1.79439858134e+4 2.25715624286e+4
2.76096633855e+4 3.28531107724e+4 3.80403684204e+4 4.28727117118e+4
4.70412679561e+4 5.02587404278e+4 5.22914248713e+4 5.29866738737e+4
m = 9
3.53922213757e-18 2.00077587842e-16 5.65515478909e-15 1.06557277300e-13
1.50579219142e-12 1.70222522905e-11 1.60348772613e-10 1.29462181596e-9
9.14536448898e-9 5.74217437448e-8 3.24459670601e-7 1.66653793527e-6
7.84584802766e-6 3.40923355721e-5 1.37542923178e-4 5.17845664402e-4
1.82755923151e-3 6.06938473155e-3 1.90334666062e-2 5.65360455336e-2
1.59500817933e-1 4.28457210714e-1 1.09833277609e+0 2.69233103993e+0
6.32265323072e+0 1.42490713684e+1 3.08652123125e+1 6.43535611915e+1
1.29322199298e+2 2.50786164297e+2 4.69847809811e+2 8.51316375975e+2
1.49323726392e+3 2.53783941020e+3 4.18275274476e+3 6.69055332952e+3
1.03938930467e+4 1.56928712585e+4 2.30411667953e+4 3.29180270954e+4
4.57846854183e+4 6.20261610842e+4 8.18824748179e+4 1.05376611572e+5
1.32249409228e+5 1.61913177610e+5 1.93435581729e+5 2.25562764958e+5
2.56785899411e+5 2.85448911904e+5 3.09888096116e+5 3.28588025105e+5
3.40333969482e+5 3.44339940640e+5
m = 10
4.85319220409e-20 3.04848630455e-18 9.57411743633e-17 2.00451134113e-15
3.14749274287e-14 3.95361763978e-13 4.13833323062e-12 3.71269952563e-11
2.91434255828e-10 2.03336403661e-9 1.27675072509e-8 7.28745289917e-8
3.81263637903e-7 1.84110414944e-6 8.25484079707e-6 3.45409410758e-5
1.35483115292e-4 5.00100221614e-4 1.74321216323e-3 5.75574978884e-3
1.80513986984e-2 5.39085660616e-2 1.53646106571e-1 4.18786570504e-1
1.09366595304e+0 2.74121348623e+0 6.60469329256e+0 1.53195518253e+1
3.42536841750e+1 7.39226670308e+1 1.54155704785e+2 3.10971495546e+2
6.07429549177e+2 1.14998358084e+3 2.11196575965e+3 3.76561478000e+3
6.52333907396e+3 1.09875007887e+4 1.80058096174e+4 2.87264710517e+4
4.46438114518e+4 6.76217512126e+4 9.98800372453e+4 1.43927576422e+5
2.02429524274e+5 2.78000695837e+5 3.72927525234e+5 4.88833533297e+5
6.26317458304e+5 7.84606415239e+5 9.61275733830e+5 1.15208962110e+6
1.35101040340e+6 1.55040815250e+6 1.74147818060e+6 1.91484432467e+6
2.06129580639e+6 2.17258017218e+6 2.24215947318e+6 2.26583506535e+6
\end{coefficients}

\subsection{Independent checks of the survey}\label{sec:E.7}

The sign tests in Section~\ref{sec:E.4} certify the finite survey
independently of the theorems for arbitrary powers. We use the full
intervals to certify rounding for $\Delta$ and compare two working
precisions for the higher-level forms
(Sections~\ref{cert:2753}--\ref{cert:2919}). The separate checks on the
reported coefficients, counts and plots are in Section~\ref{cert:3087}.

\section{Semicircle counts for the other 27 newforms}\label{sec:F}

We count the zeros of the full period polynomials for ordinary powers of
all 27 newforms other than $\Delta$ in Table~\ref{tab:88}.  For each base
$f$ of weight $k$ and exact level $N$, we write $K\coloneqq km$ for the
weight of $f^m$ and $d\coloneqq K-2$ for the degree when $K\ge2$.
We count zeros in the original $z$-plane, separately for each base and
power.  For $1\le m\le10$ we find $3{,}375$ zeros in the open upper
half-plane, $246$ in the open lower half-plane and $26$ on the real axis.
In the larger range of Section~\ref{sec:F.2} the corresponding totals are
$384{,}257$, $31{,}456$ and $236$.  In both ranges we certify the location
of every pair by interval calculations and exact tests for real zeros.

The bases are precisely the entries other than $\Delta$ in
Table~\ref{tab:88}, with no proper quotients or bases of half-integral
weight.  For a profile $n$ with multiset $S$, form the multiset of
arguments $\delta$ by taking $2k/|S|$ copies of each $\nu\sqrt{N/n}$,
$\nu\in S$, counting multiplicities.  Then
\[
 f(\tau)=\prod_{\delta}\eta(\delta\tau),\qquad
 \sqrt{N/n}=\frac{12|S|}{k\sum_{\nu\in S}\nu}.
\]
In particular, for $n=4$ we take two copies of $(1,1,2,4,4)$.
In every case $\sum_{\delta}\delta=24$, so the leading term of $f^m$
is $q^m$.  From this description alone we can certify the finite counts
without appealing to the classification of the bases or to the circle
theorem for all powers.

\subsection{The first ten powers}\label{sec:F.1}

Table~\ref{tab:3159} gives the counts for $1\le m\le10$.
We write $\mathrm{U}/\mathrm{L}/\mathrm{R}$ for the numbers of zeros
above, below and on the real axis, respectively.  Of the $270$ entries,
seven are undefined ($K=1$, marked by a dash), fifteen are nonzero
constants ($K=2$) and $248$ are nonconstant.  The $1{,}797$ conjugate
pairs in the rotated variable $X\coloneqq i\sqrt N z$ and the $53$
unpaired upper zeros account for all $3{,}647$ degrees.

All the zeros are simple.  The point $i/\sqrt N$ is a zero exactly when
$K$ is odd and is the only zero when $K=3$.  The point $-i/\sqrt N$
is never a zero.  An entry with $\mathrm{R}=2$ records the pair
$\pm1/\sqrt N$.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{3pt}
\caption{Counts for the first ten powers of the other 27 bases}\label{tab:3159}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
$k$ & $N$ & $n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\\midrule
1 & 23 & 23 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 44 & 11 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 63 & 7 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 80 & 5 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 108 & 3 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 128 & 2 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
1 & 144 & 1 & --- & 0/0/0 & 1/0/0 & 2/0/0 & 3/0/0 & 4/0/0 & 5/0/0 & 6/0/0 & 7/0/0 & 8/0/0 \\
2 & 11 & 11 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 16/0/0 & 18/0/0 \\
2 & 14 & 14 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 16/0/0 & 18/0/0 \\
2 & 15 & 15 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 16/0/0 & 18/0/0 \\
2 & 20 & 5 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 16/0/0 & 18/0/0 \\
2 & 24 & 6 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 16/0/0 & 18/0/0 \\
2 & 27 & 3 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 12/0/0 & 14/0/0 & 14/2/0 & 16/2/0 \\
2 & 32 & 2 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 10/0/0 & 10/2/0 & 12/2/0 & 14/2/0 & 16/2/0 \\
2 & 36 & 1 & 0/0/0 & 2/0/0 & 4/0/0 & 6/0/0 & 8/0/0 & 8/0/2 & 10/2/0 & 12/2/0 & 14/2/0 & 16/2/0 \\
3 & 7 & 7 & 1/0/0 & 4/0/0 & 7/0/0 & 10/0/0 & 13/0/0 & 16/0/0 & 19/0/0 & 22/0/0 & 25/0/0 & 28/0/0 \\
3 & 8 & 8 & 1/0/0 & 4/0/0 & 7/0/0 & 10/0/0 & 13/0/0 & 16/0/0 & 19/0/0 & 22/0/0 & 25/0/0 & 28/0/0 \\
3 & 12 & 3 & 1/0/0 & 4/0/0 & 7/0/0 & 10/0/0 & 13/0/0 & 14/2/0 & 17/2/0 & 20/2/0 & 23/2/0 & 26/2/0 \\
3 & 16 & 1 & 1/0/0 & 4/0/0 & 7/0/0 & 8/0/2 & 11/2/0 & 14/2/0 & 17/2/0 & 18/2/2 & 21/4/0 & 24/4/0 \\
4 & 5 & 5 & 2/0/0 & 6/0/0 & 10/0/0 & 14/0/0 & 18/0/0 & 22/0/0 & 26/0/0 & 30/0/0 & 32/2/0 & 36/2/0 \\
4 & 6 & 6 & 2/0/0 & 6/0/0 & 10/0/0 & 14/0/0 & 18/0/0 & 20/2/0 & 24/2/0 & 28/2/0 & 32/2/0 & 36/2/0 \\
4 & 8 & 2 & 2/0/0 & 6/0/0 & 10/0/0 & 12/2/0 & 16/2/0 & 20/2/0 & 22/4/0 & 26/4/0 & 30/4/0 & 34/4/0 \\
4 & 9 & 1 & 2/0/0 & 6/0/0 & 8/0/2 & 12/2/0 & 16/2/0 & 18/2/2 & 22/4/0 & 26/4/0 & 28/4/2 & 32/6/0 \\
5 & 4 & 4 & 3/0/0 & 8/0/0 & 13/0/0 & 16/0/2 & 21/2/0 & 26/2/0 & 31/2/0 & 34/2/2 & 39/4/0 & 44/4/0 \\
6 & 3 & 3 & 4/0/0 & 10/0/0 & 14/2/0 & 20/2/0 & 26/2/0 & 30/4/0 & 36/4/0 & 42/4/0 & 46/6/0 & 52/6/0 \\
6 & 4 & 1 & 4/0/0 & 8/0/2 & 14/2/0 & 18/2/2 & 24/4/0 & 28/4/2 & 34/6/0 & 38/6/2 & 44/8/0 & 48/8/2 \\
8 & 2 & 2 & 6/0/0 & 12/2/0 & 20/2/0 & 26/4/0 & 34/4/0 & 40/6/0 & 46/8/0 & 54/8/0 & 60/10/0 & 68/10/0 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

For example, at $(k,N,m)=(4,8,1)$ the zeros, rounded as displayed, are
\[
 z\approx\pm0.170376720591406+0.309793113352311i.
\]
At $(5,4,1)$ they are $i/2$ and
$z\approx\pm0.330718913883074+0.375i$.  At $(6,4,10)$ the counts are
$48/8/2$, with real zeros $\pm1/2$.  For $(k,N)=(8,2)$ the numbers of
lower pairs in order of increasing $m$ are
\[
 0,1,1,2,2,3,4,4,5,5.
\]
Thus the law $m-1$ for the number of lower pairs of $\Delta^m$ does not
hold for all bases.

\subsection{Counts at higher weights}\label{sec:F.2}

For each base we tested every multiple $K$ of $k$ in $2\le K\le240$,
as well as $K=256$ and $300$ whenever $k\mid K$.  For $n=11,23$ we
also tested $K=320,384,512$.  This range includes the first ten powers
and, more generally, every defined power with $m\le30$ for every base.

The $3{,}406$ admissible choices of base and power have total degree
$415{,}949$.  The normalized polynomial depends only on $(n,K)$, as
we show in Lemma~\ref{th:F1}.  Counting each such pair once leaves
$2{,}189$ polynomials of total degree $265{,}807$, with $132{,}455$
intervals isolating individual traces $T=X+1/X$ and $897$ unpaired
zeros.  The first ten powers alone give $188$ distinct admissible
pairs $(n,K)$.

Table~\ref{tab:3202} determines all the counts in this range.  Within a
profile, order the weights attained by at least one of its bases.  At
the least weight the number $\ell$ of lower pairs is zero.  For each
successive weight through $240$ we verified that $\ell$ stays constant
or increases by one.  We list the weights at which it increases.  Thus
for $K\le240$ one counts all listed weights at most $K$, including those
not divisible by the weight $k$ of the particular base under consideration.
For $K=256,300$ we give $\ell$ directly, with a dash when the weight is
inadmissible for the profile.  At $K=320,384,512$ both profiles tested
have $\ell=0$.  In the entire range the indicator $e$ of a real pair and
the three counts are
\[
 e=\ind_{n=1,\ 12\mid K}+\ind_{n=4,\ 20\mid K},\qquad
 (\mathrm{U},\mathrm{L},\mathrm{R})=(K-2-2\ell-2e,\ 2\ell,\ 2e).
\]

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Jumps through weight 240 and lower-pair counts at 256 and 300}\label{tab:3202}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}r >{\raggedright\arraybackslash}p{.66\linewidth} r r@{}}\toprule
$n$ & Jump weights through 240 & 256 & 300 \\\midrule
1 & $13+12j$, $0\le j\le18$ & 21 & 24 \\
2 & 14, 28, 42, 55, 69, 83, 96, 110, 124, 137, 151, 165, 178, 192, 206, 219, 233 & 18 & 21 \\
3 & 18, 36, 53, 71, 88, 106, 123, 141, 158, 176, 193, 211, 228 & 14 & 17 \\
4 & $25+20j$, $0\le j\le10$ & --- & 14 \\
5 & 34, 69, 103, 138, 173, 207 & 7 & 8 \\
6 & 22, 42, 64, 84, 106, 126, 148, 168, 190, 212, 232 & 12 & 14 \\
7 & 78, 164 & 3 & 3 \\
8 & 42, 84, 129, 171, 216 & --- & 7 \\
11 & none & 0 & 0 \\
14 & 132 & 1 & 2 \\
15 & 66, 134, 204 & 3 & 4 \\
23 & none & 0 & 0 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

For several bases all zeros lie above the real axis in the first ten
powers, but a pair lies below it at a later power.  The first such
power is $m=26$ for $(k,N)=(3,7)$ and $m=66$ for $(2,14)$.  It is
$m=33$ for $(2,15)$ and $m=14$ for $(3,8)$.  For the first three bases
we can see the transition directly in the traces nearest zero at the
two successive powers, independently of the phase approximation in
Section~\ref{sec:F.5}.  A negative trace corresponds to an upper pair
and a positive trace to a lower pair, since $T=-2\sqrt N\Im z$ on the
circle.  The nearest traces are
\[
\begin{array}{c r r r}
 (k,N)& m & \text{at power }m-1 & \text{at power }m \\
 \hline
 (3,7)  &26&-0.0081099356851&+0.0002051715795\\
 (2,14) &66&-0.0000532502130&+0.0020738980176\\
 (2,15) &33&-0.0004637553415&+0.0073894333032
\end{array}
\]
For three further pairs $(n,K)$ the nearest traces and counts are
\[
\begin{array}{c r c}
 (n,K)&\text{nearest trace}&\mathrm{U}/\mathrm{L}/\mathrm{R}\\
 \hline
 (5,68)&-0.0013217261684&64/2/0\\
 (6,84)&+0.0014778168409&74/8/0\\
 (2,96)&+0.0019491697999&80/14/0
\end{array}
\]
The error in every trace in these two displays is less than $10^{-12}$.

\subsection{Real zeros, extreme angles and interlacing}\label{sec:F.3}

The only real zeros in the entire survey occur in profiles $1$ and $4$.
For these profiles we prove the exact criterion at $\pm1/\sqrt N$ for
every admissible weight in Lemma~\ref{th:F2}.  Among the first ten powers
the exponents giving a real pair are
\[
\begin{array}{c|ccccc}
 (k,N)&(2,36)&(3,16)&(4,9)&(5,4)&(6,4)\\
 \hline
 m&6&4,8&3,6,9&4,8&2,4,6,8,10
\end{array}
\]

For every nonzero trace in the survey we verified the strict inequality
$|T|>0.00005325$ by interval comparison.  The closest pair to the real
axis in normalized coordinates occurs at $(n,K)=(14,130)$, that is,
$(k,N,m)=(2,14,65)$.  It lies above the axis.  The zero on the right
has argument $0.00002662510648549$ radians, with error less than
$10^{-16}$.  We count a trace as zero only when we have an exact
identity, never on the sole evidence that an interval contains zero.

Table~\ref{tab:3227} gives the nonzero traces closest to zero on each
side for every profile.  An entry $K:T$ specifies the weight and trace.
For the pair of rank $j$, Theorem~\ref{th:angles} gives the signed
argument of the right-hand zero as
\[
 \Theta=\arg z_j^+=\theta_j-\pi/2=-\arcsin(T_j/2)
 \in(-\pi/2,\pi/2).
\]
In particular, $\Theta=-\alpha$ for a lower right zero $e^{-i\alpha}/\sqrt N$.
The other member of the pair has argument $\pi-\Theta$ modulo $2\pi$.
We treat the unpaired zero at odd weights separately. The minimum
$\Theta_{\min}$ over the pairs surveyed in each profile occurs at $K=300$
except for $n=11,23$, where it occurs at $K=512$.
The displayed finite extrema have rounding
error less than $10^{-9}$, with angles in radians.  For comparison the
last column gives the numerical initial saddle angle minus $\pi/2$,
computed as in Section~\ref{sec:F.5}.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Traces closest to zero and minimum signed arguments of right-hand zeros}\label{tab:3227}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lrrrr@{}}\toprule
$n$ & closest $T<0$ & closest $T>0$ & $\Theta_{\min}$ & candidate edge \\\midrule
1 & 239: \ensuremath{-}.0044134101 & 229: +.0046188341 & \ensuremath{-}.9051946180 & \ensuremath{-}1.047198 \\
2 & 205: \ensuremath{-}.0009196925 & 219: +.0005070452 & \ensuremath{-}.6942625204 & \ensuremath{-}.785398 \\
3 & 210: \ensuremath{-}.0005327557 & 228: +.0010925426 & \ensuremath{-}.4663421741 & \ensuremath{-}.523599 \\
4 & 235: \ensuremath{-}.0134242030 & 225: +.0141533773 & \ensuremath{-}.4278964244 & \ensuremath{-}.510718 \\
5 & 172: \ensuremath{-}.0005703204 & 207: +.0001362627 & \ensuremath{-}.2318833183 & \ensuremath{-}.297693 \\
6 & 210: \ensuremath{-}.0001502427 & 168: +.0001191705 & \ensuremath{-}.4299999604 & \ensuremath{-}.517658 \\
7 & 163: \ensuremath{-}.0003284626 & 78: +.0002051716 & \ensuremath{-}.0912168089 & \ensuremath{-}.150606 \\
8 & 213: \ensuremath{-}.0000657528 & 84: +.0005945153 & \ensuremath{-}.1941368079 & \ensuremath{-}.258656 \\
11 & 512: \ensuremath{-}.1366106865 & --- & +.0683585695 & +.032735 \\
14 & 130: \ensuremath{-}.0000532502 & 132: +.0020738980 & \ensuremath{-}.0441911246 & \ensuremath{-}.100417 \\
15 & 64: \ensuremath{-}.0004637553 & 134: +.0001629887 & \ensuremath{-}.1223364095 & \ensuremath{-}.187309 \\
23 & 512: \ensuremath{-}.6332829646 & --- & +.3221866813 & +.293847 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

The traces also satisfy strict inequalities across weights.  Write
$T_1(K)>\cdots>T_{\lfloor (K-2)/2\rfloor}(K)$ for the traces in one
profile. We consider two choices for the weight increment $\Delta K$,
namely $2$ and the smallest base weight $k$ in the profile. Whenever
both $K$ and $K+\Delta K$ were tested, we verified
\[
 T_j(K+\Delta K)>T_j(K)>T_{j+\lceil \Delta K/2\rceil}(K+\Delta K),
\]
where each inequality applies separately whenever its two indices exist.
Every such difference exceeds $2.6\cdot10^{-7}$.  For $\Delta K=2$ the traces
therefore interlace strictly.  At a fixed rank the argument
$-\arcsin(T_j(K)/2)$ decreases, a stronger conclusion than monotonicity
of the number of lower pairs.  The smallest observed second gap for
$\Delta K=2$ is about $2.645\cdot10^{-7}$, in profile $23$.  The numerical
bound on the gaps is specific to the finite range tested.

\subsection{Certification of the counts}\label{sec:F.4}

We reduce the count to the isolation of real roots of a polynomial in
$T$.  To distinguish a real pair from a pair close to the axis, we test for $T=0$ by an exact identity.

\begin{lemma}\label{th:F1}
For every base specified above and every $K=km\ge2$, set
$F(y)\coloneqq f(iy/\sqrt N)^m$ and $X\coloneqq i\sqrt N z$.  Then
\[
 r_{f^m}(z)=(i/\sqrt N)^{d+1}R(X),\qquad
 R(X)\coloneqq\int_0^\infty F(y)(y+X)^d\,\mathrm dy.
\]
The coefficients of $R$ are positive and reciprocal.  For
$h\coloneqq\lfloor d/2\rfloor$ there is a real polynomial $\mathcal Q$ of degree
$h$ such that
\[
 R(X)=(1+X)^{d-2h}X^h \mathcal Q(X+1/X).
\]
If $\mathcal Q$ has opposite strict signs at the endpoints of each of $h$
disjoint open intervals in $(-2,2)$, then all zeros of $r_{f^m}$ are
simple and lie on $|z|=1/\sqrt N$.  Each interval contains a unique
trace, whose sign determines whether the associated pair is upper,
lower or real.
\end{lemma}

\begin{proof}
Substitution of $\tau=iy/\sqrt N$ in
$\int_0^{i\infty}f(\tau)^m(\tau-z)^d\,\mathrm d\tau$ gives the asserted
integral.  In the right half-plane we have
\[
 F(y)=\prod_{\nu\in S}\eta(i\nu y/\sqrt n)^{2K/|S|},
\]
so $F$ and $R$ depend only on $(n,K)$.  All eta arguments lie in the
upper half-plane.  For an integral matrix
$\gamma=\left(\begin{smallmatrix}a'&b'\\c&d_0\end{smallmatrix}\right)$ of
determinant one with $c>0$, the transformation formula is
\[
 \eta(\gamma\tau)=\varepsilon_\gamma\bigl(-i(c\tau+d_0)\bigr)^{1/2}
 \eta(\tau),\qquad |\varepsilon_\gamma|=1,
\]
with $\varepsilon_\gamma=1$ for inversion
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
\cite[(23.18.5)--(23.18.7)]{DLMF}.  Apply inversion for positive $y$
and pair $\nu$ with $n/\nu$ in $S$.  The factors involving $\nu/\sqrt n$
cancel in the product, leaving $F(1/y)=y^K F(y)$.  This identity extends
by holomorphy to $\Re y>0$, where the Euler product also gives
$F(\bar y)=\overline{F(y)}$.

On the positive axis $F$ is strictly positive and decays exponentially
at infinity.  By inversion it decays exponentially in $1/y$ up to a
power of $y$ at zero.  We may therefore split the integral at $1$ and
substitute $y\mapsto1/y$ in the first part.  Since $K-d-2=0$, the
coefficients are
\[
 C_j\coloneqq[X^j]R=\binom dj\int_1^\infty
 F(y)\bigl(y^j+y^{d-j}\bigr)\,\mathrm dy=C_{d-j}>0.
\]
In particular $R(1)>0$.  For even $d$ the integral at $X=-1$ is
strictly positive.  For odd $d$ reciprocity gives $R(-1)=0$, and
\[
 R'(-1)=d\int_0^\infty F(y)(y-1)^{d-1}\,\mathrm dy>0.
\]
Thus the only zero at $X=\pm1$ is the simple zero at $-1$ for odd $d$,
which corresponds to $z=i/\sqrt N$.

Write $\mathcal P(X)\coloneqq R(X)/(1+X)^{d-2h}$ and
$\mathcal P_j\coloneqq[X^j]\mathcal P$.  This polynomial is reciprocal
of degree $2h$.  Pairing its coefficients equidistant from the middle
gives $\mathcal P(X)=X^h \mathcal Q(X+1/X)$, where
\[
 \mathcal Q(T)\coloneqq\mathcal P_h+\sum_{j=1}^h\mathcal P_{h+j}S_j(T),
 \qquad S_0=2,\quad S_1=T,\quad S_{j+1}=TS_j-S_{j-1}.
\]
Indeed $S_j(X+1/X)=X^j+X^{-j}$.  Since $\mathcal P_{2h}\ne0$, we have
$\deg \mathcal Q=h$.  By continuity each sign change accounts for at least one
root.  The $h$ disjoint intervals thus account for the entire degree,
with exactly one simple root in each.

For $-2<T<2$, solving $X^2-TX+1=0$ and returning to $z$ gives
\[
 \sqrt N z=\frac{\pm\sqrt{4-T^2}-iT}{2},\qquad
 \Theta=\arg z_{\rm right}=-\arcsin(T/2).
\]
These two distinct zeros lie on $|z|=1/\sqrt N$.  Both are upper for
$T<0$, both lower for $T>0$, and both real for $T=0$.  Together with
the possible unpaired zero they exhaust degree $d$, also when $h=0$.
\end{proof}

\begin{lemma}\label{th:F2}
For every admissible power in profile $1$, $R(i)=0$ if and only if
$12\mid K$.  In profile $4$, $R(i)=0$ if and only if $4\mid m$.
The same criteria hold for $R(-i)=0$.
\end{lemma}

\begin{proof}
We evaluate the rotated value $P(\pi/2)\coloneqq e^{-id\pi/4}R(i)$
by moving the path of integration to the ray $y=t-i$, $t>0$.  For the
one-form
\[
 \omega_{\rm cut}\coloneqq e^{-id\pi/4}F(y)(y+i)^d\,\mathrm dy
\]
the pullback under $y\mapsto1/\bar y$ is $-\overline{\omega_{\rm cut}}$. Indeed,
$F(1/\bar y)=\bar y^K\overline{F(y)}$ and
$1/\bar y+i=i(\bar y-i)/\bar y$, so the powers of $\bar y$ cancel
against the differential because $d=K-2$.  On the positive axis the
involution reverses orientation, and hence
\[
 P(\pi/2)=2\Re\int_1^\infty\omega_{\rm cut}.
\]
On the right unit arc from $1$ towards $-i$ it fixes every point, so
the integral along any truncated part of the arc has zero real part.

To justify the deformation at $-i$, truncate the arc at real part
$t>0$ and join $t-i\sqrt{1-t^2}$ vertically to $t-i$.  On this segment
and near the start of the ray, each argument
$\tau=i\delta y/\sqrt N$ approaches the rational number
$\delta/\sqrt N=p_{\rm cusp}/q_{\rm cusp}$ in lowest terms, with $q_{\rm cusp}>0$.  Its height is
comparable to $t$ and its real displacement from $p_{\rm cusp}/q_{\rm cusp}$ is $O(t^2)$.
By B\'ezout's identity we can choose an integral matrix $\gamma$ of
determinant one with bottom row $(q_{\rm cusp},-p_{\rm cusp})$.  Then
\[
 \Im(\gamma\tau)=\frac{\Im\tau}{|q_{\rm cusp}\tau-p_{\rm cusp}|^2}\gg\frac1t.
\]
By the eta transformation in the proof of Lemma~\ref{th:F1} and the
convergent product at this height,
$|\eta(\tau)|\ll t^{-1/2}e^{-c_{\rm cusp}/t}$ for some $c_{\rm cusp}>0$. Thus the integral
on the short segment tends to zero and the integral along the ray
converges at its initial endpoint.  At the other end the vertical segment
has bounded length and its integral tends to zero by exponential decay.
Holomorphy in the right half-plane now justifies the change of path.

For $n=1,4$ we have $\delta/\sqrt N=\nu/\sqrt n\in\tfrac12\mathbb Z$.
On the ray each Euler factor
\[
 1-e^{2\pi i j\delta/\sqrt N}e^{-2\pi j\delta t/\sqrt N}
\]
is therefore positive.  Only the leading term $q^m$ contributes to the
phase of $F(t-i)$, and $y+i=t$.  We obtain
\[
 P(\pi/2)=2\cos\left(\frac{2\pi m}{\sqrt N}-\frac{d\pi}{4}\right)
 \int_0^\infty |F(t-i)|t^d\,\mathrm dt.
\]
The integral is strictly positive.  For $n=1$ we have $k\sqrt N=12$,
so the cosine equals $\sin(\pi K/12)$.  For $n=4$ we have $k=5$ and
$N=4$, so it equals $\sin(\pi m/4)$.  The two criteria at $i$ follow,
and conjugation gives the criteria at $-i$.
\end{proof}

The preceding test determines whether the two specified points are
zeros.  To count the other zeros on either side of the axis, we enclose
the coefficients of $\mathcal Q$ using the half-moments
\[
 \mathcal M_\ell\coloneqq\int_1^\infty F(y)y^\ell\,\mathrm dy,\qquad 0\le\ell\le d.
\]

\begin{lemma}\label{th:F3}
Let $a,b$ be as in \eqref{eq:A7} and write $\mu_K\coloneqq2K/|S|$ for
the common exponent of the eta factors indexed by $S$. Then
\[
 Ka=\frac{b\mu_K}{24}\sum_{\nu\in S}\nu,\qquad
 F(y)=e^{-Kay}\sum_{j\ge0}c_j e^{-bjy}.
\]
Let $J_{\rm omit}$ be the first omitted Fourier index. If
$Ka+bJ_{\rm omit}>d$, retaining precisely the terms with $0\le j<J_{\rm omit}$
changes each $\mathcal M_\ell$, $0\le\ell\le d$, by at most
\[
 B_{J_{\rm omit}}\coloneqq
 \frac{\exp\{\sum_{\nu\in S}\mu_K/(e^{b\nu/2}-1)-Ka-bJ_{\rm omit}/2\}}
 {(1-e^{-b/2})(Ka+bJ_{\rm omit}-d)}.
\]
\end{lemma}

\begin{proof}
On $|q|=e^{-b/2}$, the inequality $1+x\le e^x$ gives
\[
 \left|\prod_{\nu\in S}\prod_{v\ge1}(1-q^{\nu v})^{\mu_K}\right|
 \le\exp\left(\sum_{\nu\in S}\sum_{v\ge1}\mu_K e^{-b\nu v/2}\right)
 =\exp\left(\sum_{\nu\in S}\frac{\mu_K}{e^{b\nu/2}-1}\right).
\]
By Cauchy's coefficient estimate, $|c_j|$ is bounded by the right-hand
side times $e^{bj/2}$.  Since $y^\ell\le e^{d(y-1)}$ for $y\ge1$, the
contribution from each $j\ge J_{\rm omit}$ is at most
\[
 |c_j|\int_1^\infty e^{-(Ka+bj)y+d(y-1)}\,\mathrm dy
 =\frac{|c_j|e^{-Ka-bj}}{Ka+bj-d}.
\]
Replacing the denominator by $Ka+bJ_{\rm omit}-d$ and using the coefficient bound
leaves a geometric series of ratio $e^{-b/2}$, with sum $B_{J_{\rm omit}}$.

For the retained terms we use Euler's pentagonal identity
\cite[(27.14.2), (27.14.4)--(27.14.5)]{DLMF}, valid for $|q|<1$,
\[
 \prod_{v\ge1}(1-q^{\nu v})=1+\sum_{j\ge1}(-1)^j
 \bigl(q^{\nu j(3j-1)/2}+q^{\nu j(3j+1)/2}\bigr).
\]
The exponent $\mu_K$ and each $\nu\in S$ are positive integers.
Since $j(3j-1)/2\ge j^2$,
terms with $j^2\ge J_{\rm omit}$ make no contribution modulo $q^{J_{\rm omit}}$.  Thus finite
multiplication modulo $q^{J_{\rm omit}}$ gives the retained coefficients exactly.
For $0\le j<J_{\rm omit}$ put $\lambda_{\rm F,j}\coloneqq Ka+bj$. As in
Section~\ref{sec:A.5.2}, we include $c_j$ in the recurrence
\eqref{eq:A37}. Integration by parts gives
\[
 \begin{aligned}
 I^*_{j,\ell}&=c_j I_\ell(\lambda_{\rm F,j})
 =c_j\int_1^\infty y^\ell e^{-\lambda_{\rm F,j}y}\,\mathrm dy\\
 &=\frac{c_je^{-\lambda_{\rm F,j}}+\ell I^*_{j,\ell-1}}{\lambda_{\rm F,j}},
 \qquad I^*_{j,-1}\coloneqq0.
 \end{aligned}
\]
After summing these terms, we allow a truncation error of $2B_{J_{\rm omit}}$ in
$\mathcal M_\ell+\mathcal M_{d-\ell}$ before multiplying by $\binom d\ell$ to enclose $C_\ell$.
\end{proof}

We use a discrete Fourier transform of the symmetric coefficient vector
to locate candidate sign changes on the grid
\[
 2\cos(t\pi/J_{\rm grid}),\qquad 0\le t\le J_{\rm grid},\quad
 t\in\mathbb Z,\qquad J_{\rm grid}\coloneqq4K.
\]
Bisection and Newton iteration provide only
candidate centers.  For each center we evaluate $\mathcal Q$ with its interval
coefficients at both ends of an interval of radius $2^{-70}$.  We require
strictly opposite signs, exactly $h$ intervals, and strict separation and
ordering of all endpoints inside $(-2,2)$.

We also test the constant coefficient $\mathcal Q(0)$ separately.  Its enclosure
must contain zero exactly in the cases specified by Lemma~\ref{th:F2}.
Only in those cases do we accept an interval containing zero, and then
zero must lie strictly between its endpoints.  We check that the number
of exact zero traces agrees with the criterion.  If any test fails at
the working precision, we recompute at higher precision.  Thus neither
approximate roots nor rounded phases enter the certified counts.

\subsection{Exact laws and numerical predictions}\label{sec:F.5}

For four profiles the counts are known at every admissible weight,
independently of the survey.  By Sections~\ref{sec:B.3}--\ref{sec:B.5},
\[
 \ell=\left\lfloor\frac{K-1}{12}\right\rfloor\quad(n=1),\qquad
 \ell=\left\lfloor\frac{K-1}{20}\right\rfloor
     =\left\lfloor\frac{m-1}{4}\right\rfloor\quad(n=4),
\]
and all zeros for $n=11,23$ lie in the open upper semicircle.  In the finite survey we found
no real pair in any profile with nonsquare index.  For the eight remaining profiles
it remains to decide whether this absence persists at all weights.
The interlacing in Section~\ref{sec:F.3} suggests studying monotonicity
in weight rather than seeking a short period for the jumps.

For these eight profiles we compare the certified number $\ell$ with a
numerical prediction from the phase at the real axis.  Write
\[
 L(y)\coloneqq K^{-1}\log F(y),\qquad H_*(y)\coloneqq L(y)+\log(y+i),
\]
where $L$ is real on the positive axis and $\log(y+i)$ is principal.
At the numerically determined stationary point $H_*'(y)=0$ with $|y|>1$,
put
\[
 D_\star\coloneqq y+i,\qquad \Lambda_\star\coloneqq-H_*''(y),\qquad
 u\coloneqq H_*'''(y),\qquad v\coloneqq H_*''''(y).
\]
We use principal arguments.  The prediction is
\[
 \max\left\{0,\left\lfloor Ka_*+b_*+\frac{c_*}{K}
                                  +\frac{d_*}{K^2}\right\rfloor\right\}.
\]
The first two terms come from the corrected phase of
Section~\ref{sec:A.4} at the boundary, with
\[
 a_*\coloneqq\frac14-\frac{\Im H_*(y)}{\pi},\qquad
 b_*\coloneqq\frac{\tfrac12\arg \Lambda_\star+2\arg D_\star}{\pi}.
\]

We define the two corrections by a formal expansion at the stationary
point.  With $t=K^{-1/2}$, the displacement $xt$ from $y$ changes the
amplitude $(y+i)^{-2}$ by a factor $(1+xt/D_\star)^{-2}$.  After removing the
constant and quadratic terms of the exponent, the expression to expand
through order $t^4$ is
\[
 (1+xt/D_\star)^{-2}\exp\left(\sum_{j=3}^6
 \frac{H_*^{(j)}(y)}{j!}x^j t^{j-2}\right).
\]
To model the centered Gaussian integral, retain the constant in $x$,
replace $x^{2j}$ by $(2j-1)!!/\Lambda_\star^j$ for $j\ge1$, and set odd powers to
zero.  Denote the resulting coefficients of $t^2$ and $t^4$ by
$\chi_1$ and $\chi_2$.  Collecting terms gives
\[
 \chi_1=\frac{3}{\Lambda_\star D_\star^2}-\frac{u}{D_\star\Lambda_\star^2}
              +\frac{v}{8\Lambda_\star^2}+\frac{5u^2}{24\Lambda_\star^3}.
\]
We compute $\chi_2$ by the same finite expansion. Since
\[
 \log(1+\chi_1t^2+\chi_2t^4)
 =\chi_1t^2+(\chi_2-\chi_1^2/2)t^4+O(t^6),
\]
the imaginary part of this formal logarithm, multiplied by $-1/\pi$,
gives the two phase corrections
\[
 c_*\coloneqq-\frac{\Im\chi_1}{\pi},\qquad
 d_*\coloneqq-\frac{\Im(\chi_2-\chi_1^2/2)}{\pi}.
\]
Table~\ref{tab:3311} gives their numerical values along with $a_*$ and
$b_*$.  This comparison requires neither an error estimate for the
formal expansion nor a proof identifying the exact branch of stationary
points.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{5pt}
\caption{Numerical coefficients of the phase predictor}\label{tab:3311}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}lrrrr@{}}\toprule
$n$ & $a_*$ & $b_*$ & $c_*$ & $d_*$ \\\midrule
2 & .0731198491 & \ensuremath{-}.00416432 & \ensuremath{-}.063195 & \ensuremath{-}.415974 \\
3 & .0571522397 & \ensuremath{-}.01038290 & \ensuremath{-}.104269 & \ensuremath{-}.450828 \\
5 & .0288388647 & .03231403 & .035735 & \ensuremath{-}1.780827 \\
6 & .0475247733 & .01742328 & \ensuremath{-}.005528 & \ensuremath{-}.671523 \\
7 & .0116863801 & .09416442 & \ensuremath{-}.309223 & \ensuremath{-}7.409176 \\
8 & .0232134223 & .05525357 & \ensuremath{-}.131354 & \ensuremath{-}2.263171 \\
14 & .0068496341 & .11447025 & \ensuremath{-}.592175 & \ensuremath{-}19.207608 \\
15 & .0142875020 & .08894318 & \ensuremath{-}.264046 & \ensuremath{-}5.078021 \\
\bottomrule\end{tabular}\end{adjustbox}\end{table}

Without either correction the prediction differs from $\ell$ at just
two tested pairs, $(n,K)=(14,130)$ and $(15,64)$.  In both cases it
predicts one lower pair instead of zero.  Including $c_*/K$ leaves only
$(14,130)$, where the argument of the floor is about $1.00036750$.
Including $d_*/K^2$ as well changes this value to $0.99923095$ and gives
agreement throughout the wider survey for all eight profiles.  These are
floating-point comparisons.  Even with an asymptotic phase error bound,
a proof of a floor identity would require a separate comparison with
the distance to the nearest integer.  For $n=11,23$ the numerical
initial angles already exceed $\pi/2$, so we do not use a boundary
stationary point there.

We also compare the smallest observed angle in each profile with the
candidate edge in Table~\ref{tab:3227}.  For $n\le3$ we use
$\arcsin(\sqrt n/2)-\pi/2$.  For the other profiles we seek a stationary
value of $\arg Z(w)$ along $w=e^{-it}$, where
\[
 Z(w)\coloneqq-\frac1{L'(w)}-w,\qquad
 \frac{\mathrm d}{\mathrm dt}\arg Z(e^{-it})=
 \Re\left[-\frac{w}{Z(w)}\left(\frac{L''(w)}{L'(w)^2}-1\right)\right].
\]
Near the initial approximations of Lemma~\ref{th:A5}, we locate a sign
change of this derivative by bisection and use the corresponding
$\arg Z(w)-\pi/2$ as the candidate edge.  Every finite minimum lies
above its candidate edge, including the two positive edges.  The first
interval of sign change in the general argument need not by itself
imply this lower bound.  For $n\le3$, by changing its initial point as
in Section~\ref{sec:B.5}, we obtain the bound at every weight.

\subsection{Accuracy of the survey}\label{sec:F.6}

Sections~\ref{cert:3332} through~\ref{cert:3490} give, in order, the
isolation of the traces, the comparisons of counts and the numerical
phase calculations.  Only the last calculation is heuristic.  The
intervals in the first calculation enclose every individual trace and
angle, so one can recover their values as well as their ordering.

\clearpage

\section{Computational certificates}\label{sec:G}

We give the interval tests for the uniform estimates and the finite
surveys. For the continuous parameters we check inequalities on whole
cells. For individual weights we locate zeros between points with
opposite strict signs. The final comparison of approximate phases
with certified counts is heuristic. The accompanying computational
supplement contains the details for reproducing the calculations.

\subsection{Parameters and conventions for the circle test}\label{cert:1229}

In the two tests of Section~\ref{sec:A.5} we work with the profile
index $n$, independently of the level $N$ of a particular base form.
We enclose real quantities by closed intervals with outward rounding.
For complex quantities we take the hull of the real and imaginary parts
separately. Table~\ref{tab:mesh} in Section~\ref{sec:A.5.1} lists the
mesh denominators $m_0$ and the expected cell counts for all twelve
profiles. We test every cell whose left endpoint is at most the upper
bound for $p_*$. For instance, the branch for $n=3$ requires $2087$ cells of length
$1/1800$. The strict bounds in Section~\ref{sec:A.5.1} hold even on
the portions of the final cells beyond the terminal parameter. The
individual sign tests succeed for all twelve profiles.

\subsection{Continuous parameter test}\label{cert:1276}

We follow the stationary point from $p=0$ to $p=p_*$ at a precision of
$150$ bits. We enclose the Fourier summands at each Taylor order by
the recurrence in Section~\ref{sec:A.5.1}. After division by $t^{r-2}$
we obtain the retained part of $P_0$ and hence that of $J_0$. We use
the remainder in \eqref{eq:A16} for both series.

On each parameter cell the contraction test gives a solution in $C$
unique in $C'$. The inclusion of the new $C$ in the interior of the
preceding $C'$ identifies the solutions at their common endpoint. For
the unbounded ray we check convexity on the bounded range required by
Lemma~\ref{th:A10}. On the finite pieces we use \eqref{eq:A32} with
the values $U_j^*,M_j^*$ at the left endpoint. In particular, the
increment of $M_j^*$ uses $U_j^*$ rather than $U_{j+1}^*$.

\subsection{Individual weights}\label{cert:1465}

We count sign changes for each $2\le K\le63$ at a precision of $850$
bits. We retain $0\le j\le J_{\rm last}$ with $bJ_{\rm last}>1040$.
For each $\lambda_{\rm F,j}=Ka+bj$ we enclose $c_j e^{-\lambda_{\rm F,j}}$ once and use the same
enclosure at every order of \eqref{eq:A37} to obtain $I^*_{j,\ell}=c_j I_\ell(\lambda_{\rm F,j})$.
We include the truncation error in each moment before forming the coefficients
of $R$. At the angles $t\pi/256$ for $0\le t\le256$, we retain the sign
in \eqref{eq:A38} only when the enclosure excludes zero.  We then count
changes between consecutive retained signs, as in
Section~\ref{sec:A.5.2}.

\subsection{Intervals containing the real-axis cut}\label{cert:1661}

Certificate~I locates the cut $\theta=\pi/2$ relative to the branch of
stationary points.  Together with Certificate~II it gives the interval
checks for Lemmas~\ref{th:B5}--\ref{th:B7}.  Certificate~III treats the
finite range of weights independently. We enclose nonintegral decimal
constants directly as rational numbers. Whenever we choose a cell index
or truncation length by approximation, we verify the defining inequalities
strictly by interval arithmetic. As in Section~\ref{sec:A.5.1}, we
enclose $Y$ and $\theta_0$ and evaluate $L^{(j)}(y)$ only for
$\Re y>1/4$ and $0\le j\le3$.

For $n=11,23$ we check $\theta_0>\pi/2$ directly.  In each other
profile we locate $p_c\coloneqq(\pi/2-\theta_0)^{1/(r-1)}$ strictly
inside a mesh cell.  Starting at the initial cell, we continue the
solution up to and including this cell. On each whole cell we obtain
the outer rectangle of uniqueness and the inner enclosure of the solution.
We use the last inner enclosure to evaluate
$y$ at $p_c$.  For $n=1,4$ we also check that the reflected point
$\bar y-2i$, expressed in the $c$ coordinate, lies in the last outer
rectangle.

\subsection{Estimates on radial rays}\label{cert:1684}

Certificate~II verifies the radial estimates of Lemma~\ref{th:B7} for
$n=11,23$.  We enclose the initial point of the ray by $75$ bisections,
retaining opposite signs at the endpoints.  On $0\le t\le1$ we bound
$Q_{\rm rad}(t)$ by integrating the curvature.  In the first $64$ cells we use
half the hull of the curvatures from $0$ through the current cell to
avoid division by an interval containing zero.  On $1\le t\le3$ we
bound the real part of $H_{\rm rad}(t)-H_{\rm rad}(0)$ directly. In the
coordinate $\xi=\sqrt K\,t$ the exponential is $e^{-\xi^2Q_{\rm rad}(t)}$.
The final sum gives a lower bound greater than $0.42$ for the scaled
real integral over $0\le\xi\le8$.

More precisely, on cells of length $1/1024$ in $[0,1]$ we obtain
$.15<\Re Q_{\rm rad}<.95$ and $|\Im Q_{\rm rad}|<.16$. On cells of the same length in
$[1,3]$ we obtain $\Re(H_{\rm rad}(t)-H_{\rm rad}(0))<-.14$. In the last sum we use
the $128$ intervals $[j/16,(j+1)/16]$ in $\xi$, for $0\le j<128$,
with each contribution rounded downward as in Section~\ref{sec:B.5}.

\subsection{Short arcs and counts}\label{cert:1722}

Certificate~III retains the mesh indices in the individual weight
calculation.  In the notation of Lemma~\ref{th:B8}, a sign change at
successive retained indices $u,v$ places a zero strictly between
$u\pi/256$ and $v\pi/256$.  Thus $v\le128$ places the zero before the
cut, whereas $u<128<v$ identifies a bracket containing the cut.  For
$n=1,2,3$ we also check $12u\ge256(n+1)$, which places the zero
strictly beyond $(n+1)\pi/12$. Counting the brackets with $v\le128$
gives the weights of increase in Section~\ref{sec:B.1}. Counting those
with $u<128<v$ gives exactly the multiples of $12$ in profile $1$ and
of $20$ in profile $4$, and none elsewhere, in the range $2\le K\le63$.
The additional tests beginning at $K=64$ use the precision and error
bounds following Lemma~\ref{th:B8}.

\subsection{Contour and arithmetic tests}\label{cert:2003}

We verify the contour bounds and the finite weight tests of
Lemmas~\ref{th:C3} and~\ref{th:C4} at $125$ bits on the ten nonsquare
profiles.  For the eight profiles other than $11,23$ we also use $480$
bits for the series estimates and the arithmetic test of
Lemmas~\ref{th:C5} and~\ref{th:C6}.  Before applying the arithmetic
test, we check that the refined stationary point lies in the original
rectangle of uniqueness.

For $n=11,23$ we subdivide $[0,.1]$, $[.1,.3]$ and $[.3,64]$
separately. On the first interval we use the integral enclosure for
$Q_*$ whenever the lower endpoint of the current subinterval is at most
$.002$ and direct division otherwise. On the other two intervals we
obtain $\Re(P_*-H_*(y))>.002$ and $>.015$, respectively. For the other
eight profiles we subdivide the angular interval $[0,2\pi]$ of the
circle $|y-w_*|=.4$ and the two distance intervals $[.4,|\mathfrak{d}_*|]$ and
$[.4,64]$ along the straight portions. All the strict inequalities
of Lemma~\ref{th:C3} hold after at most $24$ levels of bisection.

For the quadrature we start with the segment, when present, and the
truncated ray as separate panels. For a panel with midpoint $m$ and
half-step $v$ we put $\rho_{\rm pan}=2|v|$ and take the square $\mathcal S_v$
of half-width $\rho_{\rm pan}$ about $m$. We require $\Re\mathcal S_v>.4$ and
\[
 \Re(H_*(m)-P_*)+\rho_{\rm pan}|H_*'(m)|+
 \tfrac12 \rho_{\rm pan}^2\sup_{y\in\mathcal S_v}|H_*''(y)|<10/4096.
\]
If necessary we bisect the panel. All final panels have depth less than
$24$. The absolute values of the finite projections exceed $10^{-9}$
before the error allowance in Lemma~\ref{th:C4}.

For the arithmetic test we enclose the Taylor coefficients through order
$17$ with the error of Section~\ref{sec:C.3}. At each dyadic lower
endpoint $2^j$, $12\le j\le169$, we take the last convergent of
$10^{-110}\lfloor10^{110}\alpha_*\rfloor$ with denominator at most
$2^j$. We verify the approximation inequality of Lemma~\ref{th:C6}
against $\alpha_*$ itself and use all sixteen offsets from $-7$ to $8$.
Every candidate in the resulting residue
classes fails the necessary sine inequality. Thus the finite exclusions
hold for $n=2,3,5,6,7,8,11,14,15,23$.

\subsection{Scope of the numerical examples}\label{cert:2753}

We compute the examples of Section~\ref{sec:E} independently of the
proofs for arbitrary powers. The first ten powers of the discriminant
contribute $650$ coefficients and $640$ zeros. The higher-level examples
contribute $5387$ zeros. We distinguish bounds on the rounded coordinates
from diagnostics evaluated at approximate roots. The latter can vary
with the choice of midpoint.

\subsection{Discriminant moments and zeros}\label{cert:2767}

For $1\le m\le10$ we evaluate the discriminant moments with fixed-point
unit $10^{-280}$ and Fourier cutoff $150$. The integer bounds in the
proof of Lemma~\ref{th:E3} certify rounding to $80$ decimal places on
each entire coefficient interval. The roots of the midpoint polynomial
supply candidate trace brackets. We certify opposite signs of
$\mathcal Q$ at the endpoints by integer interval arithmetic as in
Section~\ref{sec:E.4}. We then check rounding of the two coordinates
to $60$ decimal places throughout each bracket.

For each power we check the numbers of zeros and traces against the
degree, retain the endpoint and central magnitudes $C_0,C_h$, and
measure the minimum distance between distinct root midpoints. The two
radial deviations in Table~\ref{tab:2403} distinguish the midpoints
from the coordinates rounded to $60$ decimal places.

\subsection{Products and proper quotients}\label{cert:2919}

We enumerate the partitions $\delta_1\ge\cdots\ge \delta_\mu\ge1$ of $24$ by
choosing each part no larger than its predecessor. As in the proof of
Lemma~\ref{th:A1}, we retain a partition precisely when $\mu$ is even
and, for every $j$,
\[
 \delta_j\mid \delta_1,\qquad \delta_j \delta_{\mu+1-j}=\delta_1\delta_\mu.
\]
The pairs $(k,N)=(\mu/2,\delta_1\delta_\mu)$ are distinct. Removing the partition
of $24$ into ones, which gives $\Delta$, leaves $27$ products. For
these products and the $15$ proper quotients in Section~\ref{sec:E.3},
we check that every argument divides $N$. Taking $r_\delta=0$ for
absent divisors, we verify
\[
 r_\delta=r_{N/\delta}\quad(\delta\mid N),\qquad
 \sum_{\delta\mid N}r_\delta=2k,\qquad
 \sum_{\delta\mid N}\delta r_\delta=24.
\]
Thus Lemma~\ref{th:E1} applies to each listed input with $1\le m\le10$
and $K=km\ge2$.

For each such power we compare the calculations at $640$ and $800$ bits.
We check the degree, the number of paired traces and the parity of the
degree. At each precision we retain the Fourier cutoff, the maximum
radial deviation $\mathfrak{e}_X$ and, when there are at least two roots, the
minimum normalized gap. For every row at both precisions we record two
counts of trace bracket centers $u$, in the order
\[
 \#\{u:u>2^{-190}\},\qquad \#\{u:|u|<2^{-190}\}.
\]

We sum the numbers of constant polynomials, roots, pair brackets and
singletons separately in each family, restricting the sums to $K\ge2$.
For each root we enclose both $\sqrt N z$ and $z$. We use the trace
bracket for a pair and the exact normalized position for a singleton.

\subsection{Coefficient and plot data}\label{cert:3087}

For $\Delta$ the independent check uses the rounded coefficient and zero
records from Section~\ref{cert:2767}. We check the coefficient phases
and the symmetry of the magnitudes. We also check that the $12m-2$
recorded zeros are distinct and that their counts above, below and on
the real axis are $10m-2$, $2m-2$ and $2$, respectively. We use these
records for the compact coefficient vectors and the first two plots.
For the other three plots we check that each coordinate enclosure lies
strictly inside a single rounding cell at $12$ decimal places.

For the two proper quotients with $(k,N)=(5,64)$ and $(6,16)$ we check
that the two counts recorded in Section~\ref{cert:2919} at $800$ bits
are $m-1$ and $1$, respectively, for every $1\le m\le10$. This last
comparison concerns the bracket centers, not the exact vanishing of a
trace.

\subsection{Trace isolation}\label{cert:3332}

We isolate the individual traces and angles for the counts in
Section~\ref{sec:F}. For each $(n,K)$ we try precisions $p_{\rm bits}=160+uK$
bits with $u=3,5,8,12$ in this order, stopping at the first successful
test. After removal of the factor $e^{-Kay}$, we take as first
omitted Fourier index the least positive multiple $J_{\rm omit}$ of $16$ for which
$Ka+bJ_{\rm omit}>d$ and $B_{J_{\rm omit}}<2^{-p_{\rm bits}}$ in Lemma~\ref{th:F3}. We order the triples
$(\operatorname{sgn}T,T,\Theta)$ by decreasing trace, using outward
decimal enclosures for both $T$ and $\Theta$.

For the first ten powers the successful precisions ranged from $166$ to
$400$ bits and the indices $J_{\rm omit}$ from $48$ to $192$.  For the wider sample
the corresponding ranges were $166$ to $2720$ bits and $48$ to $2688$.
At each precision we use the approximate roots only to choose centers.
We accept the brackets after checking strict separation, containment in
$(-2,2)$ and opposite signs of $\mathcal Q$ at the two endpoints of each bracket.

To choose the centers we sample at angles $j\pi/(4K)$ for
$0\le j\le4K$ and require $h$ changes between successive strict
signs. In the trace variable we use up to six bisections and nine
Newton steps. We stop the latter when the displacement is below
$2^{-70}/8$. The sign tests use radius $2^{-70}$ about each proposed
center. If a bracket contains zero, we check the exact criterion of
Lemma~\ref{th:F2} and strict containment of zero before taking $T=0$.
We require a radius below $2^{-55}$ for $-\arcsin(T/2)$ before decimal
conversion.

\subsection{Count tables and interlacing}\label{cert:3436}

At $120$ bits we verify from the decimal enclosures that every trace
radius is less than $2^{-60}$ and every angle radius less than
$2^{-54}$.  A negative trace contributes two upper zeros, a positive
trace two lower zeros and a zero trace two real zeros.  For odd $K$ we
also count the singleton in the upper semicircle.  We tabulate the
counts both with multiplicity over the bases and once for each distinct
$(n,K)$.

For each profile we compare weights differing by $\Delta K=2$ and by the
smallest base weight $\Delta K=\min k$ in that profile.  For each applicable
pair of indices we bound the differences
\[
 T_j(K+\Delta K)-T_j(K),\qquad T_j(K)-T_{j+\lceil \Delta K/2\rceil}(K+\Delta K)
\]
from below by interval subtraction.  We check each difference separately
against the strict lower bound $2.6\cdot10^{-7}$ before rounding the
numerical minima.

\subsection{Numerical phase comparison}\label{cert:3490}

We compare the certified lower-pair counts with three successive
approximations to the phase in Section~\ref{sec:F}.  Only this comparison
is heuristic. We use complex arithmetic with $53$ significant binary
digits and retain $120$
Fourier indices in the logarithm.  For $n>3$ we use $40$ bisections to
estimate the initial angle.  We omit the boundary calculation for
$n=11,23$ and use $25$ Newton iterations for the stationary point in
each remaining profile.

We start the iteration at $1/a-i$, where $a$ is the coefficient of $-y$
in \eqref{eq:A7}. We check numerically that $|H_*'(y)|<10^{-12}$,
$|y|>1$ and $\Re\Lambda_\star>0$. For the eight
profiles other than $1,4,11,23$ we compare the counts first with the
prediction from $K a_*+b_*$, then with the correction $c_*/K$ and
finally with both $c_*/K$ and $d_*/K^2$.  In each case we report the
disagreements and the smallest distance of the argument of the floor
to an integer.

\begingroup
\pdfcompresslevel=0
\immediate\pdfobj stream attr {/Type /EmbeddedFile /Filter /ASCIIHexDecode} {%
...
>}
\edef\suppstream{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Filespec /F (period-supplement.zip)
 /Desc (Computational supplement) /EF << /F \suppstream >> >>}
\edef\suppspec{\the\pdflastobj\space 0 R}
\pdfnames{/EmbeddedFiles << /Names [(period-supplement.zip) \suppspec] >>}
\endgroup
\end{document}